\documentclass[11pt,a4paper]{article}
\usepackage{microtype}
\usepackage{mathrsfs,booktabs,array}
\usepackage{enumitem}
\usepackage[margin=26mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{claim}[theorem]{Claim}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\title{Bounds for Connectivity Partitions in Graphs}
\author{Yumeng Jian}
\date{}
\numberwithin{equation}{section}
\allowdisplaybreaks[2]

\begin{document}
\maketitle
\begin{abstract}
Thomassen [J. Graph Theory 7 (1983), 165--167] conjectured that every
$(s+t+1)$-connected graph admits a partition of its vertex set into
two parts inducing an $s$-connected subgraph and a $t$-connected
subgraph, respectively. In this paper, we refute this conjecture.
Let $f(s,t)$ denote the least integer $m$ such that every
$m$-connected graph admits such a partition. We prove that
$f(s,t)>s+t+10^{-9}s$ for all integers $1\le s\le t$.
In particular, there is no absolute constant $C$ such that
$f(s,t)\le s+t+C$ for all positive integers $s$ and $t$.
We also construct a $43$-connected graph whose vertex set cannot
be partitioned into two parts each inducing a $21$-connected
subgraph. In the other direction, we prove that, for every fixed
$\xi>0$, $f(s,t)\le t+2s$ whenever $s$ is sufficiently large and
$t\ge s^{(2+\xi)s}$. Our lower bounds are obtained from constructions
based on cyclically arranged layers, while the upper bound is
established by combining structural reductions with probabilistic
arguments.
\end{abstract}
\section{Introduction}
All graphs in this paper are finite, simple and undirected.
A graph is \textbf{\boldmath $k$-connected} if it has more than $k$ vertices and remains connected after deletion of fewer than $k$ vertices. For positive integers $s,t$, an \textbf{\boldmath $(s,t)$-partition} of a graph $G$ is a partition $V(G)=A\mathbin{\dot\cup}B$ such that $G[A]$ is $s$-connected and $G[B]$ is $t$-connected. Let $\boldsymbol{f(s,t)}$ denote the least integer $m$ such that every $m$-connected graph admits an $(s,t)$-partition.

Thomassen~\cite{Thomassen} proved that $f(s,t)$ is finite.
The fact that the complete graph $K_{s+t+1}$ admits no
$(s,t)$-partition implies that
\begin{equation}\label{eq:trivial-lower}
f(s,t)\ge s+t+1.
\end{equation}
Thomassen proposed the following conjecture, also recorded by Kriesell~\cite[Conjecture 8.2]{Kriesell}.
\begin{conjecture}[Thomassen]\label{conj:old}
For all positive integers $s,t$, every $(s+t+1)$-connected graph admits an $(s,t)$-partition.
\end{conjecture}
By symmetry, it suffices to consider $1\le s\le t$. Clearly, $f(1,t)=t+2$, since deleting the ends of any edge from a $(t+2)$-connected graph leaves a $t$-connected graph. Thomassen~\cite{Thomassen1981} proved that every $(t+3)$-connected graph $G$ contains a cycle $C$ such that $G-V(C)$ is $t$-connected, implying that $f(2,t)=t+3$.

For integers $s,t\ge3$, Hajnal~\cite{Hajnal} proved that $f(s,t)\le4s+4t-13$. Liu and Xu~\cite{LiuXu} subsequently established the bound
$f(s,t)\le\left\lceil19(s-1)/6\right\rceil+\left\lceil19(t-1)/6\right\rceil+1.$
For $s,t\ge2$, the decomposition corollary of Krone~\cite[part~(i)]{Krone} gives
$f(s,t)\le3s+3t-7$. Indeed, with $k_1=s-1$ and $k_2=t-1$, connectivity $3s+3t-7$ implies both connectivity at least $k_1+k_2+1$ and minimum degree at least $3(k_1+k_2)-1$.

One approach is to find a highly connected subgraph whose deletion preserves much of the connectivity of the original graph. Fujita and Kawarabayashi~\cite{FujitaKawarabayashi} proved that every $k$-connected graph $G$ with $k\ge4$ contains either a $3$-connected subgraph on at most five vertices or an induced cycle $C$ such that $G-V(C)$ is $(k-2)$-connected.

Another direction concerns connectivity partitions with
prescribed adjacency properties between the two parts.
K\"uhn and Osthus~\cite[proof of Theorem~2]{KuhnOsthus} proved that every
$2^{16}\ell^2$-connected graph admits an
$(\ell,\ell)$-partition $(S,T)$ such that every vertex of
$S$ has at least $\ell$ neighbours in $T$.
Zhou, Yan and Gao~\cite{Zhou} subsequently improved the
connectivity bound to $641\ell$.
These results impose an additional requirement on the
edges between the two parts, beyond the connectivity
requirements in an ordinary $(\ell,\ell)$-partition.

In this paper, we refute Conjecture~\ref{conj:old} by
establishing the following linear lower bound on $f(s,t)$.

\begin{theorem}\label{thm:main}
For all integers $1\le s\le t$, $f(s,t)>s+t+10^{-9}s$.
\end{theorem}
In particular, no absolute constant $C$ satisfies $f(s,t)\le s+t+C$ for all positive integers $s,t$. On the diagonal we obtain the following explicit bound.

\begin{theorem}\label{thm:diagonal}
For every integer $k\ge13$,
\[
f(k,k)\ge1+\left\lfloor\frac{17k-13}{8}\right\rfloor.
\]
In particular, there exists a $43$-connected graph
with no $(21,21)$-partition.
\end{theorem}

Our next result gives an upper bound on $f(s,t)$ when $t$ is sufficiently large relative to $s$.
\begin{theorem}\label{thm:upper}
For every fixed $\xi>0$, there exists an integer $s_0=s_0(\xi)$ such that for all integers $s\ge s_0$ and $t\ge s^{(2+\xi)s}$,
\[
f(s,t)\le t+2s.
\]
\end{theorem}
Together, Theorems~\ref{thm:main} and~\ref{thm:upper} show that $f(s,t)-t=\Theta(s)$ for every fixed $\xi>0$, uniformly for $t\ge s^{(2+\xi)s}$ as $s\to\infty$. This suggests the following general upper bound.
\begin{conjecture}\label{conj:upper}
For all integers $1\le s\le t$, $f(s,t)\le t+2s$.
\end{conjecture}
Since $f(1,t)=t+2$, the case $s=1$ shows that the coefficient $2$ in Conjecture~\ref{conj:upper} is best possible.

\medskip
\noindent\textbf{Organisation of the paper.}
Section~\ref{sec:prelim} introduces notation and preliminary
lemmas. Section~\ref{sec:diagonal} proves
Theorem~\ref{thm:diagonal}.
Sections~\ref{sec:diagonal}--\ref{sec:sparse} establish
Theorem~\ref{thm:main} using three cyclic layer constructions.
Sections~\ref{sec:upper}--\ref{sec:finish} are devoted to
the proof of Theorem~\ref{thm:upper}.

\section{Notation and preliminaries}\label{sec:prelim}
\subsection{Terminology and notation}
For a graph $G$, write $\boldsymbol{V(G)}$ and $\boldsymbol{E(G)}$ for its vertex and edge sets. For $X\subseteq V(G)$, let $\boldsymbol{G[X]}$ denote the induced subgraph on $X$ and let $\boldsymbol{G-X}=G[V(G)\setminus X]$. The neighbourhood of a vertex $v$ is denoted by $\boldsymbol{N_G(v)}$, and its degree by $\boldsymbol{d_G(v)}$. Write $\boldsymbol{e(G)}=|E(G)|$, and let $\boldsymbol{e_G(X,Y)}$ count edges between disjoint sets $X,Y$. The minimum degree and connectivity of $G$ are denoted by $\boldsymbol{\delta(G)}$ and $\boldsymbol{\kappa(G)}$, respectively. All logarithms are natural unless a base is specified. Terminating decimals are exact. We write $|G|=|V(G)|$ and
$N_G(X)=(\bigcup_{v\in X}N_G(v))\setminus X$ for the external neighbourhood of a vertex set. A separation $(A,S,D)$ is a partition into three sets with $A,D$ nonempty and anticomplete. Its order is $|S|$. We write $N_U(v)=N_G(v)\cap U$ when $U$ is a vertex set. For positive quantities, $x\asymp y$ means that both ratios are bounded, and $x\gg y$ means that $x/y\to\infty$ in the specified limit.

In the lower-bound constructions, the graphs have disjoint layers $P_i$ in cyclic order and an independent set $H$ outside them. Layer indices are cyclic. Two sets are \textbf{complete to each other} if all edges between them are present, and \textbf{anticomplete} if none are present.

\begin{lemma}\label{intact}
Suppose that $K$ pairwise disjoint intervals of at least eight layers each induce connected subgraphs and that every vertex of $H$ has a neighbour in each interval. After fewer than $K$ deletions, some intact interval and all surviving vertices of $H$ lie in one component.
\end{lemma}
\begin{proof}
Each deletion meets at most one interval. A surviving vertex of $H$ retains a neighbour in every intact interval.
\end{proof}
We use Lemma~\ref{intact} as follows. Repeat a finite list of layers $K$ times with fresh layer vertices and the same $H$. In each construction a full copy induces a connected graph on its layers and every vertex of $H$ has a neighbour there. Write $Q$ for the component containing an intact copy and all surviving vertices of $H$. Open the cyclic order in the middle of this copy, leaving at least four intact layers at each end. Call surviving vertices outside $Q$ \textbf{exterior vertices}. No exterior vertex has a neighbour in $Q$. We count deletions from both ends of the resulting linear order. In the dense construction we use the first and last layers containing sufficiently many exterior vertices in one group. All graphs constructed have order greater than $K$.
\subsection{Preliminary lemmas}
For Lemma~\ref{lem:matching} and its applications, use at least eight cyclic layers $P_i=U_i\mathbin{\dot\cup}V_i$ of size $M$. Call $U_i$ the main set and $V_i$ the matched set, with $|V_i|=|H|=h$. The edges at $H$ consist of a perfect matching from $H$ to each $V_i$. All other edges lie within or between consecutive layers. For the following lemma, assume $s\ge10^9$ and write
\[K=2M+h=s+t+d,\qquad 0\le d\le0.001s.\]
Suppose an $(s,t)$-partition exists, with the $s$-connected part red and the $t$-connected part blue. With $r$ counting red vertices put
\[g=r(H),\quad p=s-g,\quad u_i=r(U_i),\quad v_i=r(V_i),\quad r_i=u_i+v_i,\quad W_i=r_{i-1}+r_i+r_{i+1}.\]
\begin{lemma}\label{lem:matching}
Under the preceding layer assumptions, suppose $t>M+h$ and no $t$-connected subgraph lies in $H$ and two consecutive layers. Then blue meets every layer, $p>0.49s$, and
\begin{equation}\label{eq:31}r_i+r_j\le p+d,\qquad r_{i-1}+r_{i+1}+v_i\le s+d\end{equation}
where the first inequality holds for distinct nonconsecutive $i,j$ and the second for every $i$. In particular $r_i\le s+d$ and $u_0,u_1\ge r_0+r_1-s-d$. If red meets every layer then each matching has at most $d$ edges of mixed colour, $|v_i-g|\le d$ and $|r_i-p/2|\le d$. Otherwise $g=0$ and red occupies an interval of at most four layers, with at least $s$ red vertices in each internal layer.
\end{lemma}
\begin{proof}
Blue remains connected and nonempty on removing $H$, so if it misses a layer, it occupies a proper interval of length at least three. An internal layer together with $H$ then separates blue at cost at most $M+h<t$. Thus blue meets all layers.

For distinct nonconsecutive $i,j$, deleting blue in $P_i,P_j,H$ separates the open arcs, so $t\le K-r_i-r_j-g$. Isolating blue in $P_i$ by its two neighbouring layers and the ends in $H$ of all blue-blue matching edges at $P_i$ gives $t\le2M-r_{i-1}-r_{i+1}+m_i$, where $m_i$ counts those edges. These cuts give \eqref{eq:31} since $m_i\le h-v_i$. For each $i$ choose a nonconsecutive $j$ to get $r_i\le p+d$. The second inequality gives $v_0+r_1,v_1+r_0\le s+d$, yielding the two lower bounds on $u_0,u_1$. As $H$ is independent, some red vertex lies in a layer $P_i$. It has at most one neighbour in $H$, so
\[
 s\le r_{i-1}+r_{i+1}+r_i-1+1\le2(p+d).
\]
Thus $p\ge s/2-d>0.49s$.

If red meets every layer, the same cuts give $r_i+r_j\ge p$ and $s\le r_{i-1}+r_{i+1}+m'_i$, with $m'_i$ counting red-red edges. Adding the two isolation bounds at $P_i$ gives $h-m_i-m'_i\le d$, hence $|v_i-g|\le d$. Any two layers have a common nonconsecutive layer, so the $r_i$ differ by at most $d$. Hence $p-d\le2r_i\le p+2d$ by the pair sums. If red misses a layer then $g<s$, so deleting the red vertices of $H$ leaves red connected and nonempty. Its occupied layers therefore form one proper interval. Its internal layers have at least $p$ red vertices by separation with $H$, so no two are nonconsecutive since $p>d$. This leaves at most four layers. A red vertex of $H$ would have degree at most four in red, so $g=0$ and $p=s$.
\end{proof}
\section{Counterexamples near the diagonal}\label{sec:diagonal}
We first prove a stronger bound when $s$ and $t$ are close.
\begin{proposition}\label{prop:diagonal}
For integers $1\le s\le t$ and $g\ge0$ with $s\ge5(t-s)+8g+13$, there is an $(s+t+g)$-connected graph with no $(s,t)$-partition.
\end{proposition}
\begin{proof}[Proof of Proposition~\ref{prop:diagonal}]
Put $d=t-s$, $K=s+t+g$, $q=s-1$, $A=K-q$ and
\[
R=A-q=d+g+2,\quad E=2A-s-t=R+g,\quad v=\lfloor q/2\rfloor,\quad e=q-2v.
\]
The hypothesis $s\ge5d+8g+13$ and $e\in\{0,1\}$ give
\begin{equation}\label{eq:21}
\begin{gathered}R\le E<v<s/2,\qquad t/2+E<q-R,\qquad 4E<s,\\3E+2(R+e)=5d+8g+10+2e<s.\end{gathered}
\end{equation}
For instance, the inequality involving $t/2$ reduces to $s>5d+6g+10$.

\noindent\textbf{Layers and edges.} Each cell consists of five layers of types $4,0,1,2,3$ in that order. Call type zero the centre. At types $0,1$ put $b_i=v$, and elsewhere put $b_i=R$. Split $P_i=M_i\mathbin{\dot\cup}W_i$ with
\[|W_i|=b_i,\qquad |M_i|=A-b_i-b_{i+1},\qquad |P_i|=A-b_{i+1}.\]
Then $v<|P_i|\le q$ and $|M_i|\ge b_{i-1}$ since three successive $b$'s sum to at most $2v+R\le A$. In each layer make the two groups independent and complete to one another, with one exception. At type 4 make both groups cliques and join them only by a matching covering $W_i$. This is possible since $|M_i|=q-v>R$ there.

Let $h=v-R$ and $|H|=4h$. List all $2h$-subsets $Y$ of $H$. Allocate two successive runs of $E+12$ cells to each $Y$. Split $Y$ into two equal parts and assign them as $H_i$ at types $4,0$, respectively, throughout both runs. Set $H_i=\varnothing$ elsewhere. Repeat this list $K$ times. Join $P_i$ completely to $S_i$ for every $i$, where we define
\begin{equation}\label{eq:22} S_i=M_{i+1}\cup W_{i+2}\cup H_i,\qquad C_i=P_i\cup W_{i+1}.\end{equation}
Add no other edges. Since $|H_i|=b_{i+1}-R$, we have $|S_i|=q$ and $|C_i|=A$. In $G-H$, deleting $C_i$ blocks passage across layer $i$ in the cyclic order, since an edge jumping over the layer ends in $W_{i+1}$.

For $s=t=21$ and $g=1$, we have $K=43$, $|H|=28$, $|C_i|=23$ and $|S_i|=20$. The group sizes in one cell are as follows.
\begin{center}\begin{tabular}{c|rrrrr}Layer type&4&0&1&2&3\\\hline $|M_i|$&10&3&10&17&17\\$|W_i|$&3&10&10&3&3\\$|H_i|$&7&7&0&0&0\end{tabular}\end{center}
\noindent\textbf{Connectivity.} Delete fewer than $K$ vertices. The intact copy is connected since each layer is connected and consecutive main groups $M_i,M_{i+1}$ are completely joined. Every vertex of $H$ occurs in some $H_i$ of the copy. Let $Q$ be the component supplied by Lemma~\ref{intact}, with the cyclic order opened as described above. Suppose $i,j$ are the first and last layers with exterior vertices. All of $S_j$ is deleted. Indeed, every surviving vertex there would be in $Q$, by the choice of $j$ or because it belongs to $H$, and adjacent to an exterior vertex in $P_j$. We count at least $A$ further deletions at the first end.

If $M_i$ contains an exterior vertex, $P_{i-1}$ is deleted. If $W_i$ contains one too, $P_{i-2}$ is deleted, costing at least $b_i$ more. Otherwise $W_i$ is deleted in a bipartite layer. In a type 4 layer all surviving vertices of the clique $M_i$ are exterior, so each matching edge loses an endpoint. The cost is at least $|P_{i-1}|+b_i=A$.

If only $W_i$ contains exterior vertices, $P_{i-2}$ is deleted. In a bipartite layer $M_i$ is deleted, costing at least $b_{i-1}$. In type 4 the matching again costs $b_i=b_{i-1}$ deletions. This gives $|P_{i-2}|+b_{i-1}=A$. Both counts avoid $S_j$ even for $i=j$, contradicting $A+q=K$.

\noindent\textbf{Both colours must occur frequently.} No $s$-connected subgraph lies in $P_i\cup S_i$. The three pieces of $S_i$ are pairwise anticomplete by \eqref{eq:22} and $H_i\cap(H_{i+1}\cup H_{i+2})=\varnothing$. A vertex isolated in $S_i$ has degree at most $|P_i|\le q$ in the union. The only pieces of $S_i$ that can contain edges are $M_{i+1}$ when $i$ has type 3 and $W_{i+2}$ when $i$ has type 2. In these cases $M_i$ is independent and outside it at most $\max(q-v+R,2R)\le q$ usable vertices remain. No vertex of $M_i$ can then have $s$ neighbours in the subgraph, and the remaining vertices are too few.

It follows that every $s$-connected subgraph meets every consecutive pair of layers. Otherwise, after two unused layers take the first layer $P_i$ it meets, which exists since $H$ is independent. Its vertices in $S_i$ separate $P_i$ from the rest, forcing containment in $P_i\cup S_i$ because $|S_i|<s$.

Suppose we have an $(s,t)$-partition. Colour the part using at most $2h$ vertices of $H$ red, choosing either in a tie, and the other blue. Let $a,b$ denote the respective connectivity requirements, so $a+b=s+t$ and $a,b\ge s$. For a set $Z$ write $r(Z),\ell(Z)$ for its red and blue counts. Put
\[c_i=r(C_i),\qquad \ell_i=A-c_i,\qquad w_i=r(W_i),\qquad X_i=c_i-a/2.\]
\noindent\textbf{An interval without red neighbours in $H$.} Choose an all-blue entry $Y$ in the list. Within this entry, whenever $j-i\ge4$, deleting the red vertices of $C_i\cup C_j$ separates a red vertex in layers $i+2,\ldots,j-1$ from one far outside the entry. Both exist by the consecutive-pair property. Every neighbour in $H$ of an intervening layer belongs to the all-blue set $Y$. The two cuts block both exits within $G-H$, so $c_i+c_j\ge a$. All positions with $X_i<0$ therefore lie in at most four consecutive positions.

In each run consider the interval from one layer before its first centre to one layer after its $(E+3)$rd centre. The two intervals are more than four positions apart. Throughout one of them,
\begin{equation}\label{eq:23}\begin{gathered}X_i\ge0,\qquad \ell_i+2R\le A-a/2+2R<b,\\r(P_i)=c_i-w_{i+1},\qquad r(S_i)=c_{i+1}-w_{i+1}.\end{gathered}\end{equation}
Indeed $a/2+E<q-R$ by \eqref{eq:21}, which gives the strict inequality since $b=2A-E-a$. The last identity uses that $H_i$ is entirely blue.

\noindent\textbf{Three blue inequalities.} Number any two successive centres of this interval $-5,0$. For $j=-4,-3,-2$, a blue vertex in $M_j$ has all its neighbours in $C_{j-1}\cup S_j$, with $S_j\subseteq C_{j+1}$. Thus
\begin{equation}\label{eq:24}\ell(M_j)>0\implies b\le\ell_{j-1}+\ell(S_j)\le\ell_{j-1}+\ell_{j+1}.\end{equation}
If $M_{-3}$ misses blue, then $\ell_{-3}\le2R$, so by \eqref{eq:23} and \eqref{eq:24} both $M_{-4}$ and $M_{-2}$ miss blue too. In particular $\ell_{-2}\le2R$. A blue vertex of $W_{-4}$ could then have at most $\ell_{-6}+\ell_{-3}<b$ blue neighbours, all in $P_{-6}\cup S_{-4}$. The corresponding bound at $W_{-3}$ is $\ell_{-5}+\ell_{-2}<b$. This leaves two consecutive layers without blue. Hence $M_{-3}$ meets blue. Now \eqref{eq:24} gives $\ell_{-2}>2R$, so $M_{-2}$ meets blue as well. Write
\[(u,J,L,B,y)=(X_{-4},X_{-3},X_{-2},X_{-1},X_1),\qquad F=w_{-2},\quad z=w_{-1}.\]
At $j=-3,-2$, \eqref{eq:24} gives $b\le A-c_{j-1}+q-c_{j+1}+w_{j+1}$. Also, removing blue in $C_{-4}\cup C_{-1}$ leaves blue in $M_{-2}$ separated from distant blue vertices, since the two intervening layers have no neighbours in $H$. Thus $b\le\ell_{-4}+\ell_{-1}$. Using $A+q=K$ and $2A=s+t+E$, these three inequalities become
\begin{equation}\label{eq:25}u+L\le g+F,\qquad J+B\le g+z,\qquad u+B\le E.\end{equation}
Here $u$ and $y$ are the values of $X_i$ immediately after the two centres. The last inequality and $B\ge0$ put the first $E+2$ such values in $[0,E]$. Their differences are integers, so they cannot increase strictly at all $E+1$ steps. Fix a successive pair with $y\le u$ and retain these relative indices.

\noindent\textbf{The matching before the centre.} Put $Q_0=w_0-X_0$, $w=w_1$, $m=r(M_0)$. Then
\begin{equation}\label{eq:26}\begin{gathered}a/2=Q_0+w+m,\qquad m\le R+e,\\r(S_{-1})=a/2-Q_0,\qquad r(S_0)=a/2+y-w.\end{gathered}\end{equation}
Both $P_{-1},P_0$ meet red since $c_{-1},c_0\ge a/2>v$. Outside $S_0$ the neighbours of a vertex in $M_0$ lie in $C_{-1}$, and those of a vertex in $W_0$ in $P_{-2}\cup M_0$. Red degrees give
\[m>0\implies w\le B+y,\qquad w_0>0\implies w\le L-z+m+y.\]
Suppose first that $M_{-1}$ meets red. Its red vertices can be separated from distant red vertices by deleting red in $P_{-2}\cup S_{-1}\cup W_{-1}$. Therefore
\[a\le(a/2+L-z)+(a/2-Q_0)+z,\qquad Q_0\le L\le E-u,\]
where the last bound uses \eqref{eq:25} and $F\le R$. If $m=0$, then $w_0>0$ and $w\le L+y\le E$, giving $a\le4E<s$. Hence $m>0$.

If $z=0$, then $B\le g$ by \eqref{eq:25}, and $y\le u$ gives $Q_0+w\le E-u+B+y\le E+g\le3E/2$. If $z>0$, a red vertex in $W_{-1}$ has at most $z-1$ red neighbours in its clique and at most one more along the matching. The others lie in $P_{-3}\cup S_{-1}$, giving $Q_0\le J-F+z$. Adding this to $Q_0\le L$ gives $2Q_0+B+u\le2g+2z\le2E$ by \eqref{eq:25}. Since $w\le B+y\le B+u$, it follows that
\[2(Q_0+w)\le(2Q_0+B+u)+(B+u)\le3E.\]
Either way \eqref{eq:26} gives $a\le3E+2(R+e)<s$.

Finally suppose $M_{-1}$ misses red. Then $W_{-1}$ meets red and $z+w_0=c_{-1}>R$, so $w_0>0$. Separating the red vertices of the clique $W_{-1}$ by $P_{-3}\cup S_{-1}$ gives $Q_0\le J-F$. Hence
\[a/2\le J-F+L-z+2m+y\le2g+2(R+e)=2E+2e\]
by \eqref{eq:25} and $y\le u$. Since $R-g=d+2\ge2e$, we obtain $a\le4E+4e\le3E+2(R+e)<s$. This last contradiction proves the proposition.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:diagonal}]
Apply Proposition~\ref{prop:diagonal} with $s=t=k$ and
$g=\lfloor(k-13)/8\rfloor$. This gives a
$(2k+g)$-connected graph with no $(k,k)$-partition, and hence
\[
f(k,k)\ge 2k+g+1=1+\left\lfloor\frac{17k-13}{8}\right\rfloor.
\]
Taking $k=21$ gives the asserted $43$-connected graph.
\end{proof}
\section{The dense construction}
For the remaining ranges of Theorem~\ref{thm:main}, take $s\ge10^9$. We now give each vertex of $H$ one neighbour in each layer. If both colours run through the cycle, the two connectivity requirements force almost every matching edge to be monochromatic. Varying the matchings will turn this into a contradiction.

We retain the notation preceding Lemma~\ref{lem:matching}.
\begin{proposition}\label{prop:dense}
If $s\ge10^9$, $t\ge1.198s$ and $\log t\le10^{-6}s$, then $f(s,t)>s+t+0.00008s$.
\end{proposition}
\begin{proof}
Choose $D$ to be the least multiple of 625 with $2.72D\ge s+t+0.0008s$. Put $C=0.12D$, $h=2C$, $M=D+h$, $b=0.00006s$, $q=0.1536$ and $\lambda=0.64$. Rounding costs less than 1700, so
\[K=2.72D,\quad 0.0008s\le d<0.000802s,\quad s<1.238D,\quad t>1.48D.\]
In particular $M+h<t$. Split $V_i$ into two independent groups $V_{i1},V_{i2}$ of size $C$, complete to each other. On $U_i$ put a $qD$-regular graph, and between $U_i$ and each $V_{ij}$ a biregular graph of density 0.36. Join consecutive layers completely except between $V$-groups of equal index. List all $C$-subsets of $H$, allocating to each three successive layers in which it is matched onto $V_{i1}$ and its complement onto $V_{i2}$. Repeat the list $K$ times. The degrees on $U_i,V_i$ are respectively $K,K+1$, since $qD+0.36h=h$ and $3M-3C-\lambda D=K$.

\begin{claim}\label{triple} There exists a triple of regular and biregular graphs as specified above with the following properties. Suppress the layer index $i$. For $A$ in one group and $B\subseteq P$, put $x=|A|$, $y=|B|$. Let $X$ count ordered adjacent pairs in $A\times B$ from the three graphs. Edges within $A\cap B$ count twice. 
\begin{enumerate}[label=(\roman*)]
\item Disjoint sets of size at least $b$ inside $U$, or one in $U$ and one in $V$, have an edge between them.
\item For $y\le1.001s$, $A\subseteq U$ and $x\ge0.1s$, $\bigl|X/x-q|B\cap U|-0.36|B\cap V|\bigr|\le0.006s$.
\item If $D\le30000s$, for $A\subseteq V_j$, $x\ge0.01s$, $B\subseteq U$, $y\le1.001s$, we have $|X/x-0.36y|\le0.0024s$.
\end{enumerate}
\end{claim}
\begin{proof}[Proof of Claim~\ref{triple}]
Choose the graphs independently and uniformly subject to their degrees. The sample spaces are nonempty. Use a power of a cycle on $U$, since $qD=96D/625$ is even. For the bipartite graphs take nine edge-disjoint perfect matchings between each pair of opposite blocks of size 25. Both $D$ and $C$ are divisible by 25.

In any one of these graphs, fix a possible edge $uv$. If it is present, do nothing. Otherwise choose $w$ uniformly in $N(u)$ and $z$ uniformly in $N(v)\setminus(N(w)\cup\{w\})$. Replace $uw,vz$ by $uv,wz$, preserving the degrees. The four vertices are distinct. To see that $z$ exists, note that $v,w$ have equal degree and $u$ belongs to $N(w)\setminus N(v)$. If $vw$ is an edge, $v$ is another such vertex, accounting for the exclusion of $w$ on the other side. For any output containing $uv$, each missing possible neighbour $w$ of $u$ gives reverse choices $z\in N(w)\setminus(N(v)\cup\{v\})$. Their number is positive by the same argument and equals the forward count for each corresponding input, since the switch preserves $|N(v)\cap N(w)|$ and adjacency of $v,w$. In fact, for a fixed output and a fixed missing neighbour $w$, let $a_w$ be the number of reverse choices. Each determines a unique input, of which the probability of the required switch is $1/(\deg(u)a_w)$. Each $w$ thus contributes $1/\deg(u)$ in units of one input's mass. Including the unchanged graph, the total is independent of the output. Hence the new graph is uniform conditional on $uv$ being present.

Write $X$ temporarily for the count in just one graph. If $\mu=\mathbb E X>0$, condition on a uniformly chosen possible ordered pair of $A\times B$ being present, excluding loops. Write $X^*$ for the new count. Summing over the possible pairs, which have equal edge probabilities, gives
\[\mathbb E[X\phi(X)]=\mu\mathbb E[\phi(X^*)].\]
Since the switch inserts at most two edges we have $X^*\le X+c$, with $c=4$ internally and $c=2$ for bipartite pairs. Thus
\[\frac{d}{dz}\log\mathbb E e^{zX}=\mu\frac{\mathbb E e^{zX^*}}{\mathbb E e^{zX}}\le\mu e^{cz}\quad(z\ge0)\]
with the inequality reversed for $z\le0$. Integration gives $\log\mathbb E e^{zX}\le(\mu/c)(e^{cz}-1)$ for both signs. This holds also for sums of our independent counts with $c=4$ by using that bound on each.

Taking $z\to-\infty$, or applying Markov's inequality to the exponential with $cz=\log(1\pm a/\mu)$, gives
\[\mathbb P(X=0)\le e^{-\mu/c},\qquad \mathbb P(|X-\mu|\ge a)\le2\exp\left(-\frac{a^2}{2c(\mu+a)}\right)\quad(a>0).\]
Indeed $(1\pm r)\log(1\pm r)\mp r\ge r^2/(2+2r)$ by differentiation for $r\ge0$ where defined, with the lower tail empty for $a>\mu$. Zero-mean counts vanish identically.

\noindent\textbf{Simultaneous estimates.} For fixed sizes there are at most $M^{x+y}$ choices per test. In (i), $\mu/c\ge0.0384xy\ge1.152\cdot10^{-6}s(x+y)$ by $x,y\ge b$, whereas $\log M<10^{-6}s$. In (ii) the internal mean is $qD(x|B\cap U|-|A\cap B|)/(D-1)$, within $x$ of $qx|B\cap U|$. The bipartite contribution has mean $0.36x|B\cap V|$. In (iii) the mean is $0.36xy$.

Thus failure in (ii) or (iii) requires deviation at least $a=0.00599sx$ or $a=0.0024sx$, respectively. Since $y\le1.001s$, $2c(\mu+a)$ is at most $2.95sx$ or $1.46sx$. In (iii) we have the stronger estimate $\log M\le\log(37200s)<3.2\cdot10^{-8}s$. In (ii), $(x+y)/x\le11.01$, whereas in (iii), $(x+y)/x\le101.1$. The two exponents $a^2/[2c(\mu+a)]$ after subtracting $(x+y)\log M$ and dividing by $sx$ are bounded below, respectively, by
\[\frac{0.00599^2}{2.95}-11.01\cdot10^{-6},\qquad \frac{0.0024^2}{1.46}-323.52\cdot10^{-8}.\]
Both exceed $6\cdot10^{-7}$. Since $s\ge10^9$, the total failure probability is at most
\[2\sum_{x,y\ge b}e^{-152(x+y)}+6(1+1.001s)\sum_{x\ge0.01s}e^{-600x}<1.\]
This proves Claim~\ref{triple}.
\end{proof}
Use copies of the same triple in every layer.

\noindent\textbf{Connectivity.} Delete fewer than $K-12b$ vertices. Every layer vertex sees each adjacent main set, so the intact copy is connected. Let $Q$ be the component supplied by Lemma~\ref{intact}, with the same convention for opening the cyclic order. If exterior vertices exist, some group has at least $b$ of them, since otherwise any exterior vertex has fewer than $9b$ surviving neighbours, despite its initial degree being at least $K$. Let $i,j$ be the first and last layers with such a group. At $i$ the preceding layer has fewer than $3b$ exterior vertices.
\begin{enumerate}[label=(\alph*)]
\item If both $V$-groups contain exterior vertices, neither $P_{i-1}$ nor $V_i$ meets $Q$. Count $M-3b$ deletions and reserve the matching at $V_i$, which loses an end of every edge.
\item Otherwise if $U_i$ contains an exterior vertex, count $M-3b$ in $P_{i-1}$ and at least $C$ in $V_i$. Indeed if one $V$-group has exterior vertices the other is deleted. If neither does, there are at least $b$ exterior vertices in $U_i$, so property (i) leaves fewer than $b$ vertices of $V_i$ in $Q$.
\item Otherwise count $M-C-3b$ in $P_{i-1}$, the other $V$-group and the $0.36D=3C$ main neighbours of an exterior vertex in $P_i$.
\end{enumerate}
If $i<j$, count symmetrically at $j$ on disjoint layers. If neither end reserves a matching, each contributes at least $M+C-3b$. Otherwise count only $M-3b$ at each end and the $2C$ disjoint edges of one reserved matching. This gives at least $2(M+C-3b)=K-6b$ deletions in either case, without counting any vertex of $H$ twice. For $i=j$ in case (c) count both adjacent layers and the $4C$ internal deletions. Otherwise both adjacent layers cost $M-3b$ each. If $V_i$ misses $Q$ add its matching. If it meets $Q$, fewer than $b$ main vertices lie in $Q$ by condition (i) applied against the group with at least $b$ exterior vertices. A vertex in $V_i\cap Q$ then has at least $3C-b$ deleted main neighbours. Every count contradicts the deletion budget.

\noindent\textbf{Degree tests.} No $t$-connected subgraph lies in $H$ and two consecutive layers. Within this union the degrees of main vertices are at most $M+h<t$, and only $6C<t$ vertices remain without the main sets. Apply Lemma~\ref{lem:matching} to a putative partition. Write $v_{ij}=r(V_{ij})$, $Z_{ij}=\sum_{k=i-1}^{i+1}v_{kj}$, and put
\[F_i=W_i-(1-q)u_i-\lambda v_i,\qquad F_{ij}=W_i-Z_{ij}-\lambda u_i,\]
\[\delta=0.006s,\qquad\beta=0.0033s,\qquad\tau=0.01s.\]
A red vertex has at least $s$ red neighbours. A blue layer vertex has at most $K+1-t=s+d+1$ red neighbours. Since $r_i\le s+d<1.001s$, averaging over a single colour in $U_i$ of size at least $0.1s$ and using (ii) with $B$ the red set in $P_i$ gives
\[F_i\ge s-\delta\text{ for red},\qquad F_i\le s+0.00681s\text{ for blue}.\]
For at least $\tau$ vertices of one colour in $V_{ij}$, (iii) gives $F_{ij}\ge s-\beta$ for red and $F_{ij}\le s+\beta$ for blue when $D\le30000s$, allowing one neighbour in $H$. The blue bound holds also for $D>30000s$. Indeed $F_{ij}$ is the mean red degree within the three layers over the whole group by biregularity. At most $s+d$ red vertices in the group contribute at most $3(s+d)$ each, giving $F_{ij}\le s+d+1+3(s+d)^2/C<s+\beta$.

\noindent\textbf{Red throughout the cycle.} If red meets every layer, set $\mu=(s-3g)/2$. Then $|u_i-\mu|\le2d$, $|W_i-s-\mu|\le3d$. If $g\ge C$ then $D\le30000s$. Choose an all-red listed subset. Each of its three first groups has at least $C-d>\tau$ red vertices by Lemma~\ref{lem:matching}. The red test at the middle layer gives
\[s-\beta\le F_{i1}\le s+\mu+3d-3(C-d)-\lambda(\mu-2d),\]
so $3C\le0.36\mu+8d+\beta<0.24D$, impossible as $3C=0.36D$. Thus $g<C$. Take an all-blue listed subset. Then $Z_{i1}\le3d$ at the middle layer. Since $C-d>\tau$, the blue test gives $0.36\mu\le8d+\beta$. Hence $\mu<0.028s$ and $g>0.31s$. For a listed subset containing all red vertices of $H$ the three first groups have at least $g-d$ red vertices each. A red vertex of the middle one sees at most $s+\mu+3d-3(g-d)+1<s$ red vertices.

\noindent\textbf{Red in a short interval.} Now $g=0$. In an interval of length three each end $i$ has $v_i\le d$ by \eqref{eq:31} since the middle has at least $s$ red vertices. Each $V_{ij}$ thus has at least $C-d>\tau$ blue vertices. The blue test gives $s+\beta\ge F_{ij}\ge s+0.36u_i-C$ since the middle contributes at least $s-C$. Thus $u_i<0.35D$ and the blue test at $U_i$ gives $s+qr_i\le F_i\le s+0.00681s$. Consequently each end has $r_i<0.045s$ and the total $T'$ of red vertices is below $1.091s$. Some group has at least $T'/9>0.1s$ red vertices. By independence for a $V$-group or the red test for a main group,
\[s-\delta\le T'(1-(1-q)/9)<0.994s,\]
impossible.

In an interval of length four each end has at most $d$ red vertices by pairing with the nonadjacent internal layer. Thus in all remaining cases choose consecutive layers $0,1$ with $w\le2d$ red vertices outside. Put $T=r_0+r_1=s+E$, $z_j=v_{0j}+v_{1j}$, so $z_1+z_2=v_0+v_1$. Using a group with at least $T/6$ red vertices as above gives
\[E\ge(1-q)(s-w)/6-w-\delta>0.133s.\]
For $i=0,1$ put $x_i=u_i-E$ and let $x_-\le x_+$ be these two values in order. Both are at least $-d$ by Lemma~\ref{lem:matching}, so $u_i>0.1s$. The red main tests give $(1-q)u_i+\lambda v_i\le E+w+\delta$, hence
\begin{equation}\label{eq:32}v_i\le0.24E-1.3225x_i+1.5625(w+\delta).\end{equation}
For each index $j$ with at least $\tau$ blue vertices in either group $V_{0j},V_{1j}$, the third layer contributes a nonnegative amount to $W_i-Z_{ij}$ in the corresponding test. Hence
\[s+\beta\ge T-z_j-\lambda u_i,\qquad z_j\ge0.36E-0.64x_+-\beta.\]
If neither group has $\tau$ blue vertices, then $z_j\ge2C-2\tau$.

If neither index gives a blue test then $v_i\ge2C-2\tau$, so \eqref{eq:32} gives $E>D-0.138s$. Thus $s\ge E-2d+4C-4\tau>1.48D-0.18s$, contradicting $s<1.238D$. If just one index gives a test, compare the lower bound on $z_1+z_2$ with the sum of \eqref{eq:32}. Since $x_\pm\ge-d$, this gives
\[0.12E\ge2C-2\tau-\beta-2.005d-3.125(w+\delta)>0.17D,\]
impossible since $E\le u_0+d\le D+d$. With both tests the same comparison yields
\[0.24E+0.0425x_++1.3225x_-\le3.125(w+\delta)+2\beta.\]
The left side exceeds $(0.24\cdot0.133-1.365\cdot0.000802)s>0.0308s$ since $E>0.133s$ and $x_\pm\ge-d$. The right side is at most $(3.125(0.001604+0.006)+0.0066)s<0.0304s$ since $w\le2d$. Thus the graph has no such partition. Since cut sizes are integers, the deletion argument proves $\lceil K-12b\rceil$-connectivity. Hence
\[
 f(s,t)\ge \lceil K-12b\rceil+1>K-12b\ge s+t+0.00008s.
\]
\end{proof}
\section{The sparse construction}\label{sec:sparse}
For larger $t$ we keep the matchings of Lemma~\ref{lem:matching} and change the edges both within and between layers. The key is to give small sets many common neighbours without creating a dense pair of moderately large sets.
\begin{proposition}\label{prop:sparse}
If $s\ge10^9$ and $\log t\ge10^{-6}s$, then $f(s,t)>s+t+10^{-9}s$.
\end{proposition}
\begin{proof}
Set $\Gamma=8\cdot10^6$, $m=64$, $\lambda=t^{-\Gamma/s}$, $k=\lceil s/(2\Gamma)\rceil$, $T_0=s+t+10^{-9}s$. Let $B$ be the least multiple of $2m$ at least $T_0/(10-4\lambda)$. Define
\[\begin{gathered}b=B/(2m),\quad \ell=\lfloor(10B-T_0)/4\rfloor,\quad n=B-\ell,\quad\theta=\ell/B,\\a=\lfloor n\theta\rfloor,\quad M=2n+2B,\quad h=2B,\quad K=10B-4\ell.\end{gathered}\]
Then $t\ge e^{1000}$, $s\le10^6\log t$, $t^{-0.008}\le\lambda\le e^{-8}$ and $k\le0.51s/\Gamma$. Rounding gives
\[t/10\le B<t/8,\quad \lambda B-1<\ell<\lambda B+320,\quad T_0\le K<T_0+4.\]
Using $\lambda B\ge t^{0.992}/10$ and $2e^{-8}<1/1280$, we get
\begin{equation}\label{eq:41}\begin{gathered}b>t/2000,\quad n>t/11,\quad \lambda/2\le\theta\le2\lambda,\quad a\le\ell<b/10,\\10^{-9}s\le d\le5\cdot10^{-9}s,\quad t>2M+2.\end{gathered}\end{equation}
\noindent\textbf{A bipartite graph with prescribed degrees.} Take disjoint sets $A,C$ of sizes $n,B$ and partition $C$ into $2m$ groups of size $b$. \begin{claim}\label{prescribed}
There exists a graph $F$ between $A$ and $C$ with degrees $\ell$ on $A$ and $a$ or $a+1$ on $C$. Every $k$-set in $A$ has more than $2s$ common neighbours in each group, while any two opposite subsets of sizes at least $8s/\Gamma$ have density below $1/2$.

\end{claim}
\begin{proof}[Proof of Claim~\ref{prescribed}]
Assign independent uniform numbers in $[0,1]$ to the pairs and take graphs $F^-\subseteq F^+$ at thresholds $\theta/2,2\theta$. For a fixed $k$-set and group the mean common neighbourhood in $F^-$ has size at least $b(\lambda/4)^k\ge t^{0.38}$, since $k\log(4/\lambda)\le0.51(1+(\log4)/8)\log t<0.60\log t$. As $2s<t^{0.38}/2$, the binomial lower tail bound gives total failure probability at most $128t^k\exp(-t^{0.38}/8)<1/4$, using $k\le10^6\log t$ and $\log t\ge1000$. Indeed, for a binomial $Z$ of mean $m_0$, $\mathbb P(Z\le m_0/2)\le2^{m_0/2}\mathbb E2^{-Z}\le2^{m_0/2}e^{-m_0/2}\le e^{-m_0/8}$. For opposite sets of sizes $x,y\ge8s/\Gamma$, the probability of density at least $1/2$ in $F^+$ is at most
\[2^{xy}(2\theta)^{xy/2}\le\exp(-0.32xy(\Gamma/s)\log t)\le t^{-1.28(x+y)}\]
by $\log(1/\lambda)\ge8$. Summing over at most $t^{x+y}$ choices per size pair costs at most $\sum_{x,y\ge1}t^{-0.28(x+y)}<1/4$.

\noindent\textbf{Meeting the degree requirements.} Choose demands $a_v\in\{a,a+1\}$ on $C$ summing to $n\ell$, possible since $a=\lfloor n\ell/B\rfloor$. To find $F^-\subseteq F\subseteq F^+$ realizing the degrees it suffices that for all $X\subseteq A$, $Y\subseteq C$, with complements in their sides,
\begin{equation}\label{eq:42}e_{F^+}(X,Y)-e_{F^-}(\bar X,\bar Y)\ge\ell|X|-\sum_{v\in\bar Y}a_v.\end{equation}
Taking $X$ empty and $\bar Y$ a singleton or $Y$ empty and $\bar X$ a singleton gives nonnegative residual demands after $F^-$. Use these as capacities from the source to $A$ and from $C$ to the sink, with unit capacities on $F^+\setminus F^-$ directed from $A$ to $C$. For a cut whose source side, apart from the source, is $X\cup\bar Y$, the condition that its capacity cover the total residual demand on $A$ reduces to \eqref{eq:42} by cancellation. The integral max-flow min-cut theorem now gives $F$. In detail, a flow saturating all source arcs also saturates the sink arcs since the two total residual demands agree. The arcs of unit flow between the parts supply exactly the additional edges.

For $x=|X|$, $y=|Y|$ set $W=xy+(n-x)(B-y)$, $j=\min(x+B-y,n-x+y)$. Then $W\ge n\min(y,B-y)$ by linearity in $x$, and $W\ge nj/2$ by writing $W/(nB)=u+v-2uv$ for $u=x/n$, $v=1-y/B$ and using $u+v-2uv\ge(u+v)/2$ if $u+v\le1$, or complementing both variables. The right side of \eqref{eq:42} differs from $\theta(xy-(n-x)(B-y))$ by at most $\min(y,B-y)$ since rounding errors sum to zero. Thus the expected slack is at least $\theta W/2-W/n\ge\theta W/3$. For $j=0$ equality holds deterministically. Otherwise the two rectangles are disjoint, so Hoeffding's inequality~\cite[Theorem 2]{Hoeffding} for $W$ independent terms of range one bounds failure by $\exp(-2\theta^2W/9)\le\exp(-\theta^2nj/9)$. Since $\theta^2n\ge t^{0.9}$ and the smaller of $X\cup\bar Y$ and $\bar X\cup Y$ gives at most $2(n+B)^j$ choices, the total failure probability is bounded by $2\sum_{j\ge1}((n+B)\exp(-t^{0.9}/9))^j<1/4$. With positive probability all cut inequalities hold and the two random graphs have the desired subset properties. Any intermediate graph inherits the common neighbours of $F^-$ and the density bound of $F^+$.
\end{proof}

\noindent\textbf{The layers.} Let $U_i$ consist of two main groups $A_{i1},A_{i2}$ of size $n$ and let $V_i$ consist of two sets $C_{i1},C_{i2}$ of size $B$. Split each $C_{ij}$ into $m$ left and $m$ right groups of size $b$, with unions over both $j$ denoted by $L_i,R_i$ respectively. All $2+4m$ groups are independent. Join distinct groups within a layer completely except between $A_{ij},C_{ij}$, where we use $F$ from Claim~\ref{prescribed}. Join consecutive layers completely except between $R_{i-1},L_i$, where we use a $(b+\ell-a)$-regular bipartite graph with no edges between a designated right group and a designated left group. Indeed number each side modulo $B$ with its designated group first and use offsets $b,\ldots,2b+\ell-a-1$, possible since $3b+\ell-a<B$.

List every $b$-subset of $H$, matching it to the designated groups of a fresh pair $R_{i-1},L_i$, and complete the matchings arbitrarily. Repeat $K$ times. In three consecutive layers a middle main vertex misses its own group and $B-\ell=n$ vertices of the corresponding $C_{ij}$. These $2n$ missed vertices include the main vertex itself. A middle matched vertex misses its own group, $n-a$ or $n-a-1$ main vertices and $n+a-b$ vertices across one boundary. Since $3M-2n=K$, degrees including the matching are $K$ on $U_i$ and $K+1$ or $K+2$ on $V_i$.

\noindent\textbf{Connectivity.} Delete fewer than $K$ vertices. The main groups connect an intact list, so let $Q$ be the component supplied by Lemma~\ref{intact}, with the same convention for opening the cyclic order. Suppose $i,j$ are the first and last layers with exterior vertices. If $V_i$ misses $Q$ its matching costs $2B$ deletions. In particular this holds if two of its groups have exterior vertices.

For $i<j$ count first at $i$. If all exterior vertices there are in $L_i$, count $M-(n+a-b)$ in $P_{i-1}$, all of $R_i$ and at least $n+a$ in $U_i$ by taking neighbours of one exterior vertex. Otherwise $P_{i-1}$ is deleted. If just one matched group has exterior vertices, the other $2B-b$ matched vertices are deleted. If none does, an exterior main vertex costs $B+\ell$ deletions in $V_i$. If two or more do, reserve the matching. The argument at $j$ exchanges left and right and counts on disjoint layers. Thus we count at least $M+B$ at each end, or $M$ at each end and one reserved matching. Both cost at least $K$.

For $i=j$, if all exterior vertices are in $L_i$, count the preceding layer and main neighbours as above, the entire next layer and at least $2B-b$ further deletions in the other matched groups or from the matching. This gives $K$, and similarly for $R_i$. Otherwise both neighbouring layers are deleted. Unless the matching suffices, $V_i$ meets $Q$, so at most one matched group has exterior vertices and there is an exterior main vertex. If only one main group has exterior vertices the other is deleted. If both do, neither meets $Q$, so a vertex in $V_i\cap Q$ costs at least $n$ main deletions. In addition count $B+\ell$ or $2B-b$ matched deletions as above, enough since $n+B+\ell=2B$ and $n>b$. This proves $K$-connectivity.

\noindent\textbf{Excluding a partition.} Since $2M+2<t$ and $h<M$, we have $M+h<t$. A layer vertex sees at most $2M+1$ vertices in two consecutive layers and $H$, so Lemma~\ref{lem:matching} applies. With $\eta=5.1\cdot10^{-9}s$,
\begin{equation}\label{eq:43}W_i-r_i/2\le s+d+3(s+d)^2/(2n)<s+\eta.\end{equation}
Indeed every vertex of $P_i$ sees at least half of $U_i$ and adjacent layers see all of it. Averaging red degree over $U_i$, blue contributes at most $s+d$ per vertex and at most $s+d$ red vertices contribute at most $3(s+d)$ each. The strict inequality in \eqref{eq:43} follows from \eqref{eq:41} and $s\le10^6\log t$.

If red meets every layer then $5p/4-3d<s+\eta$, giving $g>0.19s$. A listed subset containing all red vertices of $H$ exists since $g<s<b$. Both designated groups contain at least $g-d$ red vertices by Lemma~\ref{lem:matching}. A red vertex of the second has red degree at most $W_i-2(g-d)+1\le3s/2-7g/2+5d+1<s$.

Otherwise $g=0$. Ends of a red interval of length three or four have $r_i\le2\eta$ by \eqref{eq:43} since their inner neighbour contains at least $s$ red vertices. Take consecutive layers $0,1$ in forward order with $w\le4\eta$ red vertices outside. Put $T=r_0+r_1=s+E$. Some independent group has at least $T/516$ red vertices, giving $s\le T-T/516+w$, so $E\ge(s-516w)/515>s/600$. In layer zero take the larger red set $X$ of the two main groups, say in $A_{0j}$, and write $x=|X|$. Then $(E-d)/2\le x\le E+w$ by Lemma~\ref{lem:matching} and independence, so $x>s/1300$.

Fix $k$ vertices of $X$, possible since $k\le0.51s/\Gamma$. In each left group of $C_{0j}$ they have more than $2s$ common neighbours, including a blue one since $r_0\le s+d$. If that group contains $y$ red vertices, this neighbour sees all of $P_1$ and all of $P_0$ except possibly its own group and the unchosen vertices of $A_{0j}$. Its degree is at most $K+2$ and it sees at least $t$ blue vertices. Hence
\[s+d+2\ge T-y-x+k,\qquad y\ge E-x+k-d-2\ge k/2,\]
as $w+d+2\le27.4\cdot10^{-9}s\le k/2$. Let $Y$ be the red vertices in all $m$ such left groups. Each vertex of $X$ misses at most $E+w$ red vertices including itself, of which $x$ are in $X$, leaving at most $E+w-x\le E-x+k-d-2\le |Y|/m$ misses in $Y$. This gives density at least $1-1/m$ in $F[X,Y]$. But $x>s/1300$ and $|Y|\ge mk/2\ge8s/\Gamma$, contradicting the density bound.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:main}]
The following cases cover all integers $1\le s\le t$. For $s<10^9$, \eqref{eq:trivial-lower} gives $f(s,t)\ge s+t+1>s+t+10^{-9}s$. Suppose $s\ge10^9$. For $t\le1.198s$ apply Proposition~\ref{prop:diagonal} with $g=\lfloor10^{-5}s\rfloor$, since $5(t-s)+8g+13\le0.99008s+13\le s$. Thus $f(s,t)\ge s+t+g+1>s+t+10^{-5}s$. For $t\ge1.198s$ apply Proposition~\ref{prop:dense} or Proposition~\ref{prop:sparse} according as $\log t\le10^{-6}s$ or $\log t>10^{-6}s$.
\end{proof}
\section{Separators and admissible deletions}\label{sec:upper}
We first control failed deletions, then develop a sampling lemma and use it to find many vertices with nearly identical neighbourhoods. The final construction uses these vertices in pairs. Throughout the upper-bound proof, $s\to\infty$ and $g=t^{1/s}\to\infty$. In the application to Theorem~\ref{thm:upper}, $\xi$ is fixed and $t\ge s^{(2+\xi)s}$. The notation $o(1)$ denotes a quantity tending to zero in the indicated limit. The expressions $t^{o(1)}$ and $g^{o(1)}$ denote quantities whose logarithms are respectively $o(\log t)$ and $o(\log g)$. All estimates are uniform in the order of the graph. Each section specifies its local parameters. The definitions in Section~\ref{sec:profiles} of admissibility, the lists $F_v$, the regions and their number parameter $b$ remain in force through Section~\ref{sec:finish}. For a real number $x$, write $\boldsymbol{x_+}=\max(x,0)$ for its positive part.

\begin{lemma}\label{small}
In a $K_{s,s}$-free graph $H$, if $|F|\le Bt$ and $ut\ge2s$, then
\begin{equation}
 |\{v:|N_H(v)\cap F|\ge ut\}|\le
 (s-1)\binom{\lfloor Bt\rfloor}s\bigg/\binom{\lceil ut\rceil}s
 \le s(2B/u)^s .
 \label{guards:eq:1}
\end{equation}

If $\delta(H)\ge t$, then $|H|>100t$. For $0\le d\le s$ and $|S|\le t+d$, the components of $H-S$ of order at most $100t$ together have fewer than $s$ vertices.
\end{lemma}
\begin{proof}
Count $s$-subsets of $F$ in neighbourhoods, using at most $s-1$ common neighbours per subset. Writing $\boldsymbol{(x)_j}=x(x-1)\cdots(x-j+1)$ for the falling factorial, the ratio of corresponding falling factorials gives \eqref{guards:eq:1}, whose bound is $t^{o(1)}$ for fixed $B,u>0$ since $\log t=s\log g$. Apply this with $u=1$ first to the whole graph if its order is at most $100t$, then to $F=S\cup D$ for any union $D$ of components of order in total at most $100t$. Thus $|D|\le t^{o(1)}$. For a nonempty $D$, each vertex in $D$ has at least $t-|D|+1$ neighbours in $S$ and hence misses at most $d+|D|-1$ vertices of $S$. Any $s$ vertices there would share at least $t-s(|D|+d)>s$ neighbours in $S$. In particular, each small component has fewer than $s$ vertices. If their total reached $s$, a minimal initial union of size at least $s$ would have size below $2s\le100t$, a contradiction.
\end{proof}
Assume also that $H$ is $t$-connected. A large separation has two anticomplete sides of size greater than $100t$ each. Let $C_d(H)$ be the union of inclusion-minimal separators for large separations of size at most $t+d$, where size refers to the separator. By Lemma~\ref{small} each side contains a large component. Every separator vertex meets every such component, since otherwise restoring it preserves a large separation.

Set $m=\lceil s300^s\rceil=t^{o(1)}$. Starting with $V(H)$, split a block $W$ whenever a separation $(A,S,D)$ of $H$ with $|S|\le t+d$ leaves at least $m$ vertices of $W$ on either side. Keep $W\cap A,W\cap D$ and discard $W\cap S$. Write $q$ for the final number of blocks and $q(H)$ for its maximum over all choices (with $d$ fixed).
\begin{lemma}\label{blocks}
The terminal blocks are disjoint and pairwise anticomplete, have size at least $m$, and satisfy
\begin{equation}
 \sum_W|N_H(W)|\le2(t+d)(q-1).
 \label{guards:eq:2}
\end{equation}

Here $N_H(W)$ denotes the external neighbourhood. At least $q/3$ blocks have $|N_H(W)|\le4t$ and $|W|\ge ctg$ for an absolute $c>0$.
\end{lemma}
\begin{proof}
At a split the two new neighbourhoods intersect only in $S$ and their union lies in $N_H(W)\cup S$. This proves \eqref{guards:eq:2} and hence the asserted frequency of small boundaries. For each such block, $|W|\le100t$ would give $|W|<m$ by \eqref{guards:eq:1} with $B=104,u=1$. Applying \eqref{guards:eq:1} to the boundary with $u=1/2$ leaves at least half the block with internal degree at least $t/2$. Counting ordered $s$-tuples in these neighbourhoods gives
\[
 (|W|/2)(t/3)^s\le s|W|^s,
\]
which implies the claim by taking $(s-1)$st roots.
\end{proof}
\begin{lemma}\label{cuts}
For every terminal decomposition, uniformly in $d$,
\begin{equation}
 |C_d(H)|\le t^{o(1)}\,tq .
 \label{guards:eq:3}
\end{equation}

\end{lemma}
\begin{proof}
At most $(t+d)(q-1)$ vertices were discarded. Charge blocks of size at most $4t$ in full. In each larger block put $Z=N_H(W)$ and replace every vertex in $Z$ by $l=m+d+2$ copies in the bipartite graph between $W$ and $Z$. Take a maximum matching and an equal-sized vertex cover by K\H{o}nig's theorem. Let $T$ be the cover in $W$ and $Z_1$ the vertices with all copies covered. Each matching edge meets the cover exactly once, and every cover vertex is matched. Thus
\begin{equation}
 |T|\le l|Z|,\qquad
 N_H(W\setminus T)\setminus W\subseteq Z_1 ,
 \label{guards:eq:4}
\end{equation}
and each $z\in Z_1$ has $l$ distinct partners outside $T$, disjoint across $z$.

For any separator $S$ counted in \eqref{guards:eq:3}, terminality gives a unique side $D$ meeting $W$ in $h<m$ vertices. Put $z_1=|D\cap Z_1|$. The partners give
\begin{equation}
 l z_1\le |S\cap(W\setminus T)|+|D\cap(W\setminus T)|.
 \label{guards:eq:5}
\end{equation}

In particular $z_1\le(t+d+h)/l$. Replace the separator by
\[
 S'=(S\setminus W)\cup(D\cap Z_1)\cup((S\cup D)\cap T).
\]

This separates the nonempty $D\setminus(W\cup Z_1)$ from the opposite side since its edges into $W$ end in $T$ by \eqref{guards:eq:4}. Hence by \eqref{guards:eq:5}
\begin{equation}
 t\le |S'|
 = |S|-|S\cap(W\setminus T)|+z_1+|D\cap T|
 \le t+d+h-(l-1)z_1 .
 \label{guards:eq:6}
\end{equation}

As $l-1>d+h$, \eqref{guards:eq:6} gives $z_1=0$ and
\begin{equation}
 |S\cap(W\setminus T)|\le d+h .
 \label{guards:eq:7}
\end{equation}

Put $P=W\setminus T$. By \eqref{guards:eq:7} each vertex of $D\cap W$ has at most $d+2h\le3m$ neighbours in $P$. Define independently of $S$
\[
 T'=\{u\in T:|N_H(u)\cap P|\le3m\},\qquad
 B=\bigcup_{u\in T'}(N_H(u)\cap P).
\]

Thus $|B|\le3m|T|$ and $D\cap T\subseteq T'$. For $v\in S\cap P$, choose a neighbour $u$ in a large component on side $D$. By \eqref{guards:eq:4} it belongs to $W$. If $u\in T$, then $v\in B$. Otherwise follow a path in the component to the outside of $W$. It first leaves $P$ through $T$, so the last vertex $w$ before that exit belongs to $B\cap D$. Both $u,w$ have all neighbours in $S\cup(D\cap W)$, whence
\begin{equation}
 |N_H(w)|\le t+d+h,\qquad
 |N_H(w)\cap N_H(u)|\ge t-d-h,\qquad |N_H(u)\cap P|\le3m .
 \label{guards:eq:8}
\end{equation}

For each fixed such $w$, fewer than $s$ vertices can have at least $t-d-m$ neighbours in $N_H(w)$, since otherwise they share at least $t-2s(d+m)>s$ neighbours. Thus \eqref{guards:eq:8} gives at most $s|B|$ choices for $u$ and at most $3m$ choices of $v$ per $u$. The union within $W$ costs at most
\[
 |T|+|B|+3ms|B|\le 50s m^3 |Z|.
\]

Summing by \eqref{guards:eq:2} proves \eqref{guards:eq:3} with factor $1000sm^3$.
\end{proof}

\begin{corollary}\label{blocked}
Let $H$ be $t$-connected and $K_{s,s}$-free. Fix $0\le d\le s$ and consider a finite sequence of deletions of at most $d+1$ vertices each, preserving $t$-connectivity. Write $H_f$ for the final graph. Call a candidate $X$ of at most $d+1$ currently present vertices blocked if deleting it would leave a large separation of order below $t$. Every candidate blocked at some stage meets $C_d(H_f)$ in the final graph. For pairwise disjoint candidates tested at most $M$ times each with conditional success probability at most $p$, the expected number of successful trials on blocked candidates is at most
\[
 Mp\,t^{1+o(1)}\,\mathbb E q(H_f).
\]

\end{corollary}
\begin{proof}
Restrict the two sides and the separator $S\cup X$, $|S|<t$, to each subsequent graph. Neither side can first fall to size at most $100t$, since it would still have at least $100t-d$ vertices, contrary to Lemma~\ref{small}. Choose an inclusion-minimal separator for a large separation contained in $(S\cup X)\cap V(H_f)$. Its size is at least $t$ by connectivity and at most $t+d$ since $|S|\le t-1$ and $|X|\le d+1$. At least one of its vertices therefore lies in $X$. For trial $j$ write $B_j$ for the indicator of blockage, $I_j$ for the indicator of success and $\mathcal H_{j-1}$ for the preceding history. Then
\[
 \mathbb E\sum_j B_jI_j
 =\mathbb E\sum_j B_j\mathbb E[I_j\mid\mathcal H_{j-1}]
 \le p\,\mathbb E\sum_j B_j
 \le pM\,\mathbb E|C_d(H_f)|.
\]
The last inequality holds on each history before taking expectations, by disjointness and the trial limit. Lemma~\ref{cuts} completes the proof.
\end{proof}

\section{Weighted matrix approximation}
\begin{lemma}\label{matrix}
Let $g=t^{1/s}\ge s^2$, and fix
\[
 0<\delta\le\varepsilon\le10^{-3},\quad
 \beta=\delta/100,\quad b=g^{-1+\delta}.
\]

Let $1\le K\le1+sg^{-3\varepsilon}$ be integral. A finite nonnegative matrix on $W\times T$ has rows $v_w$ with masses $m_w$, where $m(S)=\sum_{w\in S}m_w$ and $M=m(W)$. Allow a symmetric conflict relation of maximum degree $t^{o(1)}$. Any $s$ distinct pairwise nonconflicting rows have fewer than $s$ common positive coordinates. Suppose
\begin{equation}
 \begin{gathered}
 \|v_w\|_1\le t,\qquad \|v_w\|_\infty\le g^{\delta/4},\qquad
 0\le m_w\le t^{1-20\delta},\\
 \sum_w m_w v_{wx}\le t^{1+\beta/K}\qquad(x\in T).
 \end{gathered}\label{predict:eq:1}
\end{equation}

For sufficiently large $s$ there exist $W'\subseteq W$ and nonnegative vectors $q_w$ satisfying
\begin{equation}
 \begin{gathered}
 m(W\setminus W')=O(g^{-\varepsilon})M,\qquad
 \|q_w\|_1\le\|v_w\|_1,\qquad
 \|q_w\|_\infty\le K b,\qquad
 \|q_w\|_2^2\le t b g^\varepsilon ,
 \end{gathered}\label{predict:eq:2}
\end{equation}
and, simultaneously for $0\le z_w\le1$,
\begin{equation}
 \left\|\sum_{w\in W'} z_w m_w(v_w-q_w)\right\|_2
 \le C\left(t+\sum_{w\in W'} z_w m_w\right)
       \sqrt{\frac{t b g^\varepsilon}{K}}\ .
 \label{predict:eq:3}
\end{equation}

\end{lemma}
\begin{proof}
For $m(S)\ge t^{1-\delta}$ put
\[
 u_S=\frac{1}{m(S)}\sum_{w\in S}m_w v_w.
\]

We claim
\begin{equation}
 |\{x:u_{S,x}>b\}|\le t^{1-\delta/2}.
 \label{predict:eq:4}
\end{equation}

Sample $s$ rows independently in proportion to mass. For each indicated coordinate the probability of all positive entries is at least $g^{(-1+3\delta/4)s}$ by \eqref{predict:eq:1}. Conditional on positivity the draws remain independent with atoms at most $gt^{-19\delta}$. Repetitions or conflicts thus have conditional probability at most $s^2gt^{-19\delta+o(1)}=o(1)$. Counting common coordinates on valid draws bounds the left side by $2sg^{(1-3\delta/4)s}$, proving \eqref{predict:eq:4}.

Initially all positive-mass rows are active and $q_w=0$. Put
\[
 r=\sqrt{t b g^\varepsilon/K},\qquad
 \Phi=\sum_{w\in W}m_w\left(2\langle q_w,v_w\rangle-\|q_w\|_2^2\right).
\]

While an active subset satisfies
\begin{equation}
 t g^{-10}\le m(S)\le2t,\qquad
 d=\frac1{m(S)}\sum_{w\in S}m_w(v_w-q_w),\qquad
 \|d\|_2>r ,
 \label{predict:eq:5}
\end{equation}
zero the coordinates of $d$ with $|d_x|<g^{-10}$ or $u_{S,x}>b$, obtaining $a$. For $w\in S$ project $q_w+a$ onto
\[
 \{y:y\ge0,\ \|y\|_1\le \|v_w\|_1\}
\]
by choosing the smallest $\lambda_w\ge0$ for which the following vector is feasible.
\begin{equation}
 q'_{w,x}=(q_{w,x}+a_x-\lambda_w)_+
 \label{predict:eq:6}
\end{equation}

Indeed $\langle q_w+a-q'_w,z-q'_w\rangle\le0$ for every feasible $z$, since the first factor is at most $\lambda_w$, with equality on the positive support, and the sum constraint binds if $\lambda_w>0$. Thus projection cannot increase distance to $v_w$. Retire a row after $K$ updates but retain its potential. Each increment is at most $b$, so $\|q_w\|_\infty\le Kb\le1$ and $\lambda_w\le2$. Since $\|d\|_1\le2t$ and $tg^{-10}\ge t^{1-\delta}$, the discarded squared norm is at most $2tg^{-10}+4g^{\delta/2}t^{1-\delta/2}=o(r^2)$ by \eqref{predict:eq:4}. Indeed, $r^2\ge tb/(2\sqrt g)$ and $t^{-\delta/2}=g^{-s\delta/2}$, so both errors divided by $r^2$ tend to zero. Writing each summand of $\Phi$ as $m_w(\|v_w\|_2^2-\|v_w-q_w\|_2^2)$ shows that the potential increases by at least
\begin{equation}
 m(S)(2\langle a,d\rangle-\|a\|_2^2)=m(S)\|a\|_2^2\ge m(S)r^2/2.
 \label{predict:eq:7}
\end{equation}

Index updates by $i$, writing $S_i,a_i,P_i=\operatorname{supp}(a_i)$. The participation limit and \eqref{predict:eq:5} imply termination and
\begin{equation}
 \sum_i m(S_i)\le K M,\quad
 \#\{i\}\le K g^{10} M/t,\quad |P_i|\le 2t g^{10}.
 \label{predict:eq:8}
\end{equation}

For a fixed column, \eqref{predict:eq:1} implies
\[
 \sum_i m(S_i)(a_{i,x})_+\le K t^{1+\beta/K}.
\]

This also bounds the weighted sum of historical coordinate maxima. Each negative increment in magnitude is at most the current weighted mean of that coordinate of $q_w$, so
\[
 \sum_i m(S_i)(-a_{i,x})_+\le K^2t^{1+\beta/K}.
\]

Each nonzero term costs at least $tg^{-20}$, giving
\begin{equation}
 |\{i:x\in P_i\}|\le g^{22} t^{\beta/K}.
 \label{predict:eq:9}
\end{equation}

Call updates adjacent if their supports intersect in at least $tg^{-15}$ positions. By \eqref{predict:eq:8} and \eqref{predict:eq:9} each has at most $g^{48}t^{\beta/K}$ neighbours.

We next prove
\begin{equation}
 \Psi=\sum_{w\in W}m_w\left(2\langle q_w,v_w\rangle-\tfrac12\|q_w\|_2^2\right)
 \le 3M t b.
 \label{predict:eq:10}
\end{equation}

For each row assign each touched coordinate to its first update, giving disjoint domains $D_{w,i}\subseteq P_i$. For fixed $i$ classify rows of $S_i$ by their chronological lists of at most $K$ updates. Record $i$ itself, local indices for its neighbours and a blank elsewhere. At every position, including blanks, record the projection threshold rounded down to a multiple of $g^{-20}$. The number of classes is at most
\begin{equation}
 (K+1)(g^{72}t^{\beta/K})^K\le t^{2\beta}
 \label{predict:eq:11}
\end{equation}
since $72K/s=o(1)$ and $(K+1)g^{72K}t^\beta\le t^{2\beta}$ eventually. The indices of neighbouring updates are local to the fixed update $i$ and do not depend on the total number of rows. For each class $C$ remove from $P_i$ the supports of recorded nonblank earlier updates to obtain $D_C$. Reconstruct $Q_C$ from zero by \eqref{predict:eq:6} using zero increments at blanks and rounded thresholds everywhere. For each row at most $Ktg^{-15}$ coordinates in $P_i$ intersect blank supports. Elsewhere domain membership is exact and the error is at most $Kg^{-20}$ by the Lipschitz property of the positive part. Both vectors lie in $[0,Kb]^T$. Replacing each domain and vector in $\Psi$ therefore costs at most
\begin{equation}
 \sum_i m(S_i)\,O\!\left(g^{\delta/4}
 (K t g^{-15}+K g^{-20}|P_i|)\right)=o(Mtb),
\label{predict:eq:12}
\end{equation}
by \eqref{predict:eq:8} and $K\le2\sqrt g$. Similarly the total weighted original entries on reconstructed domains sum to at most $Mt+o(Mtb)$.

By \eqref{predict:eq:11} and \eqref{predict:eq:8} classes of mass below $t^{1-\delta}$ have aggregate mass at most $Kg^{10}Mt^{2\beta-\delta}$, contributing at most $2t$ times this, or $o(Mtb)$. Each remaining class contributes
\[
 m(C)\sum_{x\in D_C}(2Q_{C,x}u_{C,x}-Q_{C,x}^2/2)
 \le 2m(C)\sum_{x\in D_C}u_{C,x}^2 .
\]

For $u_{C,x}\le b$ use $u_{C,x}^2\le bu_{C,x}$, giving at most $2b(Mt+o(Mtb))$ overall. By \eqref{predict:eq:4} the rest costs at most $2m(C)t^{1-\delta/2}g^{\delta/2}$ per class, hence $o(Mtb)$ by \eqref{predict:eq:8}. Together with \eqref{predict:eq:12} this proves \eqref{predict:eq:10}.

By \eqref{predict:eq:7} and \eqref{predict:eq:10},
\[
 0\le \tfrac12 r^2\sum_i m(S_i)\le\Phi
 =\Psi-\tfrac12\sum_w m_w\|q_w\|_2^2
 \le 3Mtb-\tfrac12\sum_w m_w\|q_w\|_2^2.
\]

Retired rows and rows violating the squared norm bound each have mass at most $6Mg^{-\varepsilon}$, proving \eqref{predict:eq:2} after their removal. For $P\subseteq W'$ of mass in $[tg^{-10},2t]$, termination gives
\[
 \left\|\sum_{w\in P}m_w(v_w-q_w)\right\|_2\le r m(P).
\]

For smaller mass the left side is at most $2tg^{-10}\sqrt{tg^{\delta/4}}\le rt$. For larger mass split greedily at the first crossing of $t$, obtaining pieces of mass below $2t$ and a remainder below $t$. Summation gives $r(m(P)+t)$. Integrate over $P=\{w:z_w\ge y\}$ for $0\le y\le1$ to obtain \eqref{predict:eq:3}.
\end{proof}

\section{Probabilistic sampling and matrix correction}
Fix $0<\xi\le1$, an integer $r\ge1$ and constants
\[
 \varepsilon=\xi/1000,\qquad 0<\delta\le\varepsilon/100,\qquad
 \beta=\delta/100,\qquad \tau=\delta^4 .
\]

Assume $t^{1/s}\ge s^{2+\xi}$ and set
\begin{equation}
 \begin{gathered}
 k=\lceil s/r\rceil,\qquad G=t^{1/k},\qquad
 K=\lceil k G^{-3\varepsilon}\rceil,\qquad b=G^{-1+\delta},\\
 \alpha=\tfrac12+10\delta,\qquad p=\frac{k}{t G^\alpha}.
 \end{gathered}\label{correct:eq:1}
\end{equation}

Throughout this section $G$ denotes the scalar in \eqref{correct:eq:1}. We have $G\ge k^{2+\xi}$, $k\le G^{1/2-100\varepsilon}$ by $1/(2+\xi)\le1/2-\xi/6$, and $G^{O(1)}e^{O(k)}=t^{o(1)}$.

Each row $w\in W$ is incident with $q_w$ distinct columns $A_w\subseteq T$ and has target probability $\rho_w>0$. Each column has at most $D$ rows and any $k$ columns share at most $s$ rows. A symmetric conflict relation has degree $O(s^2)$ and any $k$ distinct mutually nonconflicting rows share fewer than $k$ columns. Allow either of the following hypotheses for fixed $c,C>0$.
\begin{enumerate}[label=\Roman*.]
\item $ct\le q_w\le2t$, $cp\le\rho_w\le Cp$, $D\le t^{1+\beta/(20K)}$.
\item $r=1$, $\beta/(20K)\le u\le\tau$, $t/(2(\log G)^4)\le q_w\le2t$, $D\le t^{1+2u}$ and $\rho_w\le p t^{-u+o(u)}$.
\end{enumerate}
Set
\begin{equation}
 (\ell,k_-,k_+)=
 \begin{cases}
 (2-120\delta,\,2-121\delta,\,2-119\delta)&\text{type I},\\
 (1+2\delta,\,1+\delta,\,1+3\delta)&\text{type II}.
 \end{cases}\label{correct:eq:2}
\end{equation}

\begin{lemma}\label{sampling}
For every integer $M\ge t^{100}(1+|W|+|T|)$, perform $M$ independent steps. At each step each column arrives with probability $p/M$, with at most one arrival per step. Let $Q$ consist of columns arriving at least once. Conditional on the complete column history one can independently select rows as centres with probabilities $\lambda_w\le t^{-12\delta}$ vanishing unless $k_-k\le |A_w\cap Q|\le k_+k$, with $\mathbb E\lambda_w\le\rho_w$ and
\begin{equation}
 \sum_{w\in W}\left(1-\frac{\mathbb E\lambda_w}{\rho_w}\right)=o(|W|).
 \label{correct:eq:3}
\end{equation}

For the number $X$ of centres among any at most $n'$ rows and any fixed column $z$,
\begin{equation}
 \begin{aligned}
 \mathbb E X^2&\le p n' t^{o(1)}+p^2 n'(n'+t)t^{o(1)},\\
 \mathbb E[X^2\mid z\in Q]&\le p n' t^{o(1)}+p^2 n'(n'+t)t^{o(1)}.
 \end{aligned}\label{correct:eq:4}
\end{equation}

In addition, for any fixed row subset $S$, write $X_S$ for its number of centres and $\rho_*=\max_{w\in S}\rho_w$, taking zero for the empty set. Then
\begin{equation}\label{eq:subset-moment}
 \mathbb E X_S^2\le \rho_*|S|+C_1\rho_*^2|S|(|S|+t).
\end{equation}
For fixed sets of rows $F$ and columns $T'$, each of size at most $2t$, let $J$ denote the number of centres in $F$ and put $Q_*=r|T'\cap Q|$. Then
\begin{equation}
 \mathbb E[Q_*{\bf1}_{Q_*>2s}]\le t^{-1-15\delta}.
 \label{correct:eq:5}
\end{equation}

In type I allow an exempt set $E\subseteq T$ for this list provided every $x\notin E$ satisfies
\begin{equation}
 \sum_{\substack{w\in F\\ x\in A_w}}
    \frac{\rho_w}{p}\frac{t}{q_w}\le (1-400\delta)rt .
 \label{correct:eq:6}
\end{equation}

Then
\begin{equation}
 \mathbb E[J{\bf1}_{Q_*+J>2s}{\bf1}_{E\cap Q=\varnothing}]
      =o(p/s^6).
 \label{correct:eq:7}
\end{equation}

In type II take $E=\varnothing$ and omit \eqref{correct:eq:6}. The left side of \eqref{correct:eq:7} is at most $t^{-1-14\delta}$.
\end{lemma}
\begin{proof}
Put
\begin{equation}
 L=\ell G^\alpha,\qquad
 v^0_{wx}=(t/q_w){\bf1}_{x\in A_w},\qquad
 H=\begin{cases}K&\text{type I},\\
 \min(K,\lfloor\beta/(4u)\rfloor)&\text{type II}.
 \end{cases}
 \label{correct:eq:8}
\end{equation}

Here $H\ge1$ and in type II $H\ge c_\beta/u$ by the lower bound on $u$. Take $M\ge t^{100}(1+|W|+|T|)$, allowing empty steps. Each column has selection probability $1-(1-p/M)^M\le p$, asymptotic to $p$ since $p=o(1)$.

Start with $m_w(0)=1$. Before step $i$ write $m_w=m_w(i-1)$ and temporarily zero columns with $\sum_w m_wv^0_{wx}>t^{1+\beta/H}$ to obtain $v_w$. Apply Lemma~\ref{matrix} with $(s,g,K)=(k,G,H)$, fixing choices deterministically. Write $z_w$ for the approximants. Suspend excluded rows and those with at least $\lfloor k_+k\rfloor$ previous arrivals in $A_w$, counting repetitions. For active rows put
\begin{equation}
 h_{wx}=L(v_{wx}-z_{wx}),\qquad
 B_w=p\sum_x h_{wx}\in[0,pLt]=[0,\ell k] .
 \label{correct:eq:9}
\end{equation}

Use zeros for suspended rows and $h_{w,\varnothing}=0$. For outcome $x$ put
\begin{equation}
 m_w(i)=m_w\,\frac{1+h_{wx}}{1+B_w/M}.
 \label{correct:eq:10}
\end{equation}

The negative part of $h$ is at most $LHb=o(1)$ by \eqref{correct:eq:1}. Normalization makes each mass a mean-one martingale. Growth requires an arrival in $A_w$, so with $C_0=\max(1,\max_w t/q_w)=G^{o(1)}$,
\begin{equation}
 0<m_w(i)\le (1+L G^{o(1)})^{k_+k}
 \le t^{1-38\delta},
\label{correct:eq:11}
\end{equation}
since $k_+\alpha\le1-39\delta$. This inductively verifies the mass hypothesis of Lemma~\ref{matrix}, whose coordinate bound follows from $C_0\le G^{\delta/4}$. Set
\begin{equation}
 \lambda_w=\rho_w m_w(M)\mathbf1_{\{k_-k\le|A_w\cap Q|\le k_+k\}}.
 \label{correct:eq:12}
\end{equation}

The individual bounds follow from \eqref{correct:eq:11} and the martingale property.

\paragraph{Joint moments.}
For each $w$, $|S|\le n'$ and time $i$ we prove
\begin{equation}
 \sum_{w'\in S}\mathbb E[m_w(i)m_{w'}(i)]\le C_1(n'+t) .
 \label{correct:eq:13}
\end{equation}

The diagonal follows from \eqref{correct:eq:11}. Put $y=|A_w\cap A_{w'}|/t$. The conditional mean joint multiplier is at most
\begin{equation}
 1+\frac{p L^2}{M}\big(C_0^2 t y + t b G^\varepsilon\big) .
 \label{correct:eq:14}
\end{equation}

Indeed the denominators absorb linear terms, mixed correction terms are nonpositive and the correction product is bounded by Cauchy--Schwarz and \eqref{predict:eq:2}. For
\[
 y\le y_*=(C_0^2 k G^\alpha)^{-1},
\]
iteration gives $O(1)$ since
\begin{equation}
 p L^2t b G^\varepsilon=O(k G^{\alpha-1+\delta+\varepsilon})=o(1).
 \label{correct:eq:15}
\end{equation}

Otherwise write $j_w$ for the arrivals in $A_w$ so far and $d_w=Lt/q_w$. Pathwise
\[
 m_w(i)\le(1+d_w)^{\min(j_w,\lfloor k_+k\rfloor)}
 \le \sum_{j=0}^{\lfloor k_+k\rfloor}\binom{j_w}{j}d_w^j .
\]

Bound the other mass by $(1+d_{w'})^{j_{w'}}$. At each of the $j$ designated steps the first row is hit with probability $q_wp/M$, and the second multiplier then averages at most $1+C_0^2Ly$. Other steps cost at most $e^{pLt}$. Since $d_wq_wp=\ell k$,
\begin{equation}
 \begin{aligned}
 \mathbb E[m_w(i)m_{w'}(i)]
 &\le e^{\ell k}\sum_{j\le k_+k}
 \frac{(\ell k)^j}{j!}(1+C_0^2 L y)^j\\
 &\le e^{2\ell k}(1+C_0^2 L y)^{k_+ k}.
 \end{aligned}\label{correct:eq:16}
\end{equation}

For $v\le y\le2v$, $v\ge y_*$, counting $k$-subsets in $A_w$ gives at most $s(4/v)^k$ rows since $vt\gg k$. If $C_0^2Lv\ge1$, multiplying by \eqref{correct:eq:16} gives at most
\[
 t^{o(1)}\,G^{\alpha k_+ k}v^{(k_+-1)k}\le t^{1-38\delta}.
\]

Otherwise use $1/v\le C_0^2 kG^\alpha\le G^{1-100\varepsilon+10\delta+o(1)}$ for the same bound. Summing $O(\log G)$ dyadic ranges proves \eqref{correct:eq:13}. Conditioning on $z\in Q$ costs at most twice the maximum bound with one forced arrival, by summing over its time and using $\Pr(z\in Q)\ge p/2$. That step costs $1+C_0L$ per row, with \eqref{correct:eq:14} and \eqref{correct:eq:16} unchanged on remaining steps. Thus \eqref{correct:eq:13} and the single mean increase by at most $G^{O(1)}$. Conditional on the column history the selected row indicators are independent. In the expansion of $\mathbb E X_S^2$ the diagonal contributes at most $\rho_*|S|$. For distinct rows use $\lambda_w\lambda_{w'}\le\rho_*^2m_w(M)m_{w'}(M)$ and sum \eqref{correct:eq:13} over $w\in S$ to obtain \eqref{eq:subset-moment}. The same calculation with the forced-arrival bounds gives \eqref{correct:eq:4}, since $\rho_*=O(p)$ and $G^{O(1)}=t^{o(1)}$.

\paragraph{The truncation loss.}
Before each step write $Z_x=\sum_w m_wv^0_{wx}$. Sum \eqref{correct:eq:13} over rows and their columns to obtain
\[
 \mathbb E\sum_x Z_x^2\le 2C_1 C_0^2 |W|t(D+t).
\]

Both types satisfy $D\le t^{1+\beta/(2H)}$. Thus
\begin{equation}
 \mathbb E\sum_w m_w\|v_w^0-v_w\|_1
 \le t^{-1-\beta/H}\mathbb E\sum_x Z_x^2
 =o(|W|t),
\label{correct:eq:17}
\end{equation}
since $C_0^2t^{-\beta/(2H)}=G^{o(1)-\beta k/(2H)}=o(1)$ by $k/H\to\infty$. The expected excluded mass from Lemma~\ref{matrix} is $O(G^{-\varepsilon})|W|$. Tilt the law by $m_w(M)$, writing $\Pr_w,\mathbb E_w$. The prefix density is the current martingale value, so the conditional arrival probability becomes
\begin{equation}
 \frac pM\frac{1+h_{wx}}{1+B_w/M} .
 \label{correct:eq:18}
\end{equation}

Before reaching the cap put $d_{wi}=1-\|v_w\|_1/t$, or $1$ if excluded. After reaching it put $d_{wi}=0$. By \eqref{correct:eq:17} and the prefix density,
\begin{equation}
 \sum_w\mathbb E_w\left[\frac1M\sum_{i=1}^M d_{wi}\right]=o(|W|).
 \label{correct:eq:19}
\end{equation}

The sum $a_{wi}$ of \eqref{correct:eq:18} over $A_w$ is at most $(\ell+o(1))k/M$ and before the cap
\begin{equation}
 a_{wi}\ge(\ell(1-d_{wi})-o(1))k/M ,
\label{correct:eq:20}
\end{equation}
since $\sum_{A_w}z_{wx}\le2tHb=o(t)$ and $pq_w=o(k)$. Under the tilted law the centred hit count $j_w-\sum_i a_{wi}$ has variance at most $(\ell+o(1))k$ by martingale orthogonality. Its absolute value exceeds $\delta k/4$ with probability $o(1)$. Repetitions have probability at most
\[
 2t\binom M2\left(\frac{p(1+C_0 L)}{M}\right)^2=o(1).
\]

By \eqref{correct:eq:19} and Markov's inequality, $\sum_i d_{wi}\le\delta M/10$ except on events of aggregate tilted probability $o(|W|)$. On histories without repetitions the arrival count equals the distinct hit count. If the cap is never reached, the loss in its lower estimate is at most $(\ell\delta/10+\delta/4+o(1))k<\delta k$. The upper hit bound and \eqref{correct:eq:20} then give the interval in \eqref{correct:eq:12}, with the lower endpoint automatic if the cap was reached. This proves \eqref{correct:eq:3}.

\paragraph{Controlling the mass on a list.}
For a fixed list define
\begin{equation}
 a_w=\begin{cases}\rho_w/p&\text{type I},\\1&\text{type II},\end{cases}
 \qquad V(i)=t+\sum_{w\in F}a_w m_w(i) .
 \label{correct:eq:21}
\end{equation}

Before each step put
\[
 \omega_w=a_w m_w/V(i-1)\quad(w\in F),\qquad
 b_x=\sum_{\substack{w\in F\\x\in A_w}}\omega_w .
\]

By \eqref{correct:eq:11}, $\max\omega_w\le t^{-30\delta}$. For $b\le y\le1$,
\begin{equation}
 |\{x:b_x\ge y\}|\le2k y^{-k}.
 \label{correct:eq:22}
\end{equation}

Indeed draw $k$ rows independently with these weights, assigning unused probability to an empty row. Conditional on all meeting a column with $b_x\ge y$, the probability of conflict or repetition is $O(k^2s^2)t^{-30\delta}/y=o(1)$. Sum over columns using the common-column hypothesis. For fixed $0<y_0<1$ we also have
\begin{equation}
 |\{x:b_x\ge y_0\}|\le4k/y_0 .
 \label{correct:eq:23}
\end{equation}

Otherwise for $h>4k/y_0$ such columns, discrete convexity gives probability at least $\binom{\lfloor y_0h\rfloor}k/\binom hk\ge(y_0/2)^k$ that a drawn row contains a uniform $k$-subset, contradicting the upper bound $st^{-30\delta}$.

An arrival is exceptional if $b_x>b$, large if $b_x\ge G^{-.6}$. A step without an exceptional arrival is ordinary. By \eqref{correct:eq:22} the probability of at least $R_0=\lceil40/\delta\rceil$ exceptional arrivals is at most $(2kpt^{1-\delta})^{R_0}<t^{-20}$ by summing over times.

Write $\mathbb E_{i-1}$ for conditional expectation given the first $i-1$ steps. Track the increments
\[
 R_i=\frac{V(i)-V(i-1)}{V(i-1)} ,
\]
and in type I also track for each $z$
\[
 U_z(i)=\sum_{\substack{w\in F\\z\in A_w}}a_w\frac{t}{q_w}m_w(i),\qquad
 R_i=\frac{U_z(i)-U_z(i-1)}{t},
\]
stopping the latter after $V>C_2t$, $C_2>4(1+2\max a_w)$. Both have conditional mean zero and form
\begin{equation}
 R_i(x)=\frac1{N_i}\sum_{w\in F}c_w m_w
     \frac{h_{wx}-B_w/M}{1+B_w/M} ,
\label{correct:eq:24}
\end{equation}
with $(N_i,c_w)=(V(i-1),a_w)$ or $(t,a_w(t/q_w){\bf1}_{z\in A_w})$, coefficients zero after stopping. Thus $N_i\ge t$, $c_w=O(1)$ and $\sum c_wm_w=O(N_i)$. Ordinary positive increments are at most $O(C_0Lb)\le h_*=G^{-1/2+12\delta}$, using the stopping rule. Always $|R_i|\le G^{O(1)}$. By \eqref{predict:eq:3} with coefficients proportional to $c_w/(1+B_w/M)$ on active rows, the vector of uncentred increments has norm $O(L)\sqrt{tbG^\varepsilon/H}$. Centering reduces second moments, hence
\begin{equation}
 \mathbb E_{i-1} R_i^2
 \le \frac{C_3 p L^2 t b G^\varepsilon}{M H}
 \le\frac{A}{M},\qquad
 A=C_4 k G^{\alpha-1+\delta+\varepsilon}/H .
 \label{correct:eq:25}
\end{equation}

Let $X_i=R_i$ on ordinary steps and zero otherwise, allowing predictable suppression. Then $\mathbb E_{i-1}X_i\le t^{-\delta+o(1)}/M$ by \eqref{correct:eq:22}. For $0\le\lambda\le1/h_*$ use $e^z\le1+z+z^2$ for $z\le1$ and \eqref{correct:eq:25} successively to get
\[
 \mathbb E\exp(\lambda\sum_i X_i)
 \le\exp(\lambda t^{-\delta+o(1)}+\lambda^2 A).
\]

Stop on first exceeding $d\ge\delta^2$ and use $\lambda=\min(1/h_*,d/(4A))$ to obtain
\begin{equation}
 \mathbb P\left(\max_j\sum_{i\le j}X_i>d\right)
 \le \exp\big(-c_5\min(d/h_*,d^2/A)\big).
 \label{correct:eq:26}
\end{equation}

In type I take $d=\delta^2$. Both $1/h_*$ and
\[
 A^{-1}\ge c_6 G^{1/2-11\delta-4\varepsilon}\gg k\log G ,
\]
dominate $\log t$ by \eqref{correct:eq:1}. In type II take $d=u\log t/4$. Since $uk\to\infty$ and $H\ge c_\beta/u$,
\[
 \frac{d}{h_*\log t}\longrightarrow\infty,\qquad
 \frac{d^2}{A\log t}
 \ge c_7 u\,G^{1/2-11\delta-\varepsilon}\log G\longrightarrow\infty.
\]

Thus \eqref{correct:eq:26} is below $t^{-20}$. Require the prefix bounds for both processes and for the first restarted after the first large arrival, and fewer than $R_0$ exceptional arrivals. These conditions fail with probability below $t^{-16}$ since at most $4t^2$ columns affect $U_z$. On good histories $\log(1+x)\le x$ and \eqref{correct:eq:24} give
\begin{equation}
 V(j)\le V(0)e^d
       \prod_{\substack{\text{exceptional arrival }x\\i\le j}}(1+C_0 L b_x),
\label{correct:eq:27}
\end{equation}
also on restarting with the current value. Nonlarge exceptional factors multiply to at most $(1+C_0LG^{-.6})^{R_0}=1+o(1)$. Thus before the first large arrival in type I the stopping rule is inactive, and these factors cost $O(R_0LG^{-.6})=o(1)$ in $U_z/t$, giving
\begin{equation}
 U_z(i)\le U_z(0)+2\delta^2t\qquad(z\in T).
 \label{correct:eq:28}
\end{equation}

\paragraph{Excess on a list.}
Conditional on the column history $\mathcal H$, put $\Lambda=\sum_{w\in F}\lambda_w$. Fixing one success and multiplying over the rest gives
\begin{equation}
 \mathbb E[J e^{zJ}\mid\mathcal H]\le
 e^z\Lambda\exp((e^z-1)\Lambda)\qquad(z\ge0).
 \label{correct:eq:29}
\end{equation}

Bad histories contribute at most $2t\cdot t^{-16}=2t^{-15}$ to \eqref{correct:eq:7}. We henceforth estimate the centre contribution only on good histories. If $\mathcal E$ requires $h$ ordered arrivals with at most $D_i$ eligible names determined before each, then
\begin{equation}
 \mathbb E[e^{z Q_*}{\bf1}_{\mathcal E}]
 \le e^{2k}\prod_{i=1}^h(pD_i e^{rz}),
 \qquad 0\le z\le(\alpha/r)\log G .
 \label{correct:eq:30}
\end{equation}

Indeed count repeated arrivals in $T'$ with weight $r$ and tilt by their exponential. Normalization costs at most $\exp(2tp(e^{rz}-1))\le e^{2k}$ and each specified step costs at most $pD_ie^{rz}/M$ over at most $M^h$ choices. Marking one counted time gives $\mathbb E[Q_*e^{zQ_*}]\le2rtpe^{rz}e^{2k}$. At $z=(\alpha/r)\log G$, for $a\ge(2-\delta)s$,
\begin{equation}
 \mathbb E[Q_*{\bf1}_{Q_*>a}]\le
 e^{-(2-\delta)sz+O(s)}\le t^{-1-15\delta},
\label{correct:eq:31}
\end{equation}
since $s/(rk)=1-O(1/k)$. This proves \eqref{correct:eq:5}.

In type II, \eqref{correct:eq:27} and \eqref{correct:eq:12} imply
\[
 \Lambda\le p t^{-u+o(u)} O(t)t^{u/4} G^{O(1)}
 \le t^{-u/2},
\]
since $uk\to\infty$ and hence $G^{O(1)}=t^{o(u)}$. Apply \eqref{correct:eq:29} with $z=u\log t/4$ for $J>\delta s$ to bound the conditional tail expectation by $\exp(1-\delta s u\log t/4)<t^{-20}$, using $su\to\infty$. Otherwise overflow requires $Q_*>(2-\delta)s$, so \eqref{correct:eq:31} and the conditional mean bound suffice.

In type I write $u_i=-\log_G b_x$ for each large arrival. By \eqref{correct:eq:27},
\begin{equation}
 \Lambda\le C_8 s G^{-\alpha}\prod_{\text{large arrival }i}
 (1+C_9 G^{\alpha-u_i})\le t^{o(1)}.
 \label{correct:eq:32}
\end{equation}

For required large arrivals with $u_i\le a_i\le.6$, \eqref{correct:eq:22} allows $D_i=2kt^{a_i}$. If $\Lambda\le C'sG^{-l}$, $0\le l\le\alpha$, apply \eqref{correct:eq:29} and \eqref{correct:eq:30} with $z=l(\log G)/r$ and factor $e^{-2sz}$ to bound their contribution by
\begin{equation}
 t^{-\sum_i(1-a_i)-2l+o(1)} .
 \label{correct:eq:33}
\end{equation}

Indeed $e^z\Lambda=O(s)$, $2sz=(2l+o(1))\log t$, and the number of prescribed arrivals is bounded independently of $s$. In \eqref{correct:eq:33} with $l=0$ it suffices that $\Lambda\le t^{o(1)}$. With no large arrivals take $l=\alpha$, with at least three take three $a_i=.6$. The decay exponents are $1+20\delta$ and $1.2$. For two with sum below $.8$, rounding up in bins of width $.01$ gives exponent at least $1.18$. Otherwise both are at least $.2$, so
\[
 (\alpha-u_1)_++(\alpha-u_2)_+\le\max(2\alpha-.8,\alpha-.2)\le .301,
\]
and \eqref{correct:eq:32} permits $l=.19$ with both $a_i=.6$. For one with $u_1\ge\delta$, use bins $[v,a_1]$ of width at most $\delta/4$ and $l=\min(v,\alpha)$, giving exponent at least $1+3\delta/4$. All these bounds are $o(p/s^6)$.

For a unique large arrival $x$ with $u_1<\delta$ and $E\cap Q=\varnothing$, \eqref{correct:eq:24}, \eqref{correct:eq:28} and \eqref{correct:eq:6} bound the increase of $V$ by
\[
 L U_x(i-1)\le L\big((1-400\delta)rt+2\delta^2t\big).
\]

Restart \eqref{correct:eq:27} to get
\begin{equation}
 \Lambda\le (1+o(1))e^{\delta^2}
 \left(C_2tp+\ell k((1-400\delta)r+2\delta^2)\right)
 \le (2-100\delta)s ,
\label{correct:eq:34}
\end{equation}
using $rk/s\to1$ and $tp=o(s)$. For fixed large $J_0$, arrivals with $b_x\ge e^{-J_0}$ cost at most $4ke^{J_0}p$ by \eqref{correct:eq:23}. If $Q_*\le\delta s$, use \eqref{correct:eq:29} with $z=\delta$ and \eqref{correct:eq:34} to bound the conditional tail expectation by
\[
 2s e^\delta\exp\big((e^\delta-1)(2-100\delta)s-\delta(2-\delta)s\big)
 \le e^{-40\delta^2s}.
\]

Otherwise use \eqref{correct:eq:30} at its maximal $z$ with $D_1=4ke^{J_0}$ and factor $2se^{-z\delta s}$. Both contributions are $o(p/s^6)$. Finally for $e^{-j-1}<b_x\le e^{-j}$, $J_0\le j\le\delta\log G$, \eqref{correct:eq:32} gives $\Lambda e^j\le C_{10}s$. Use $D_1=2ke^{(j+1)k}$ and $z=j/r$ in \eqref{correct:eq:29} and \eqref{correct:eq:30} to get
\[
 2C_{10}skp\exp\big((j+1)k+j+(2+C_{10})s-2sj/r\big)
 \le p e^{-.5kj},
\]
since $s/r>k-1$ and we may take $J_0>10(1+r(2+C_{10}))$. Summing the geometric series proves \eqref{correct:eq:7}.
\end{proof}

\section{Structural reduction of counterexamples}\label{sec:profiles}
Suppose Theorem~\ref{thm:upper} fails. It suffices to prove the theorem for $0<\xi\le1$, since the assertion for $\xi>1$ follows from the case $\xi=1$. Thus take $0<\xi\le1$ and a sequence of counterexamples $G$ with $s\to\infty$, $t\ge s^{(2+\xi)s}$ and $\kappa(G)\ge t+2s$, none admitting an $(s,t)$-partition. Set
\begin{equation}
 \begin{gathered}
 K=t+2s,\quad a=2s,\qquad g=t^{1/s}\ge s^{2+\xi},\\
 \varepsilon=\xi/1000,\quad 0<\delta\le\varepsilon/100,\quad\beta=\delta/100,\quad \tau=\delta^4,\\
 \alpha=\tfrac12+10\delta,\quad H=2-4\delta,\qquad p_0=\frac{s}{t g^\alpha}.
 \end{gathered}\label{profiles:eq:1}
\end{equation}

Further fixed restrictions on $\delta$ will be imposed after the regions have been chosen. All errors are uniform over regions and vertices. We use $s^{O(1)}g^{O(1)}e^{O(s)}=t^{o(1)}$ without any upper bound on $\log g$.

\begin{lemma}\label{fragile}
The graph $G$ contains no $K_{s,s}$. If $G-Y$ is $t$-connected, every bipartite subgraph $D$ of $G[Y]$ satisfies $e(D)\le(s-1)|V(D)|$.
\end{lemma}
\begin{proof}
Disjoint $s$- and $t$-connected subgraphs would suffice. Enlarge the former to a maximal induced $s$-connected set $A$ avoiding the latter. If $G-A$ fails to be $t$-connected, a cut $S$ of size below $t$ leaves a component $R$ avoiding the second subgraph. After fewer than $s$ further deletions, every surviving vertex of $R$ can reach the surviving connected part of $A$ in $G-S$, staying in $R$ until first entry. Thus $A\cup R$ contradicts maximality. In particular a $K_{s,s}$ is impossible since deleting its $2s$ vertices preserves $t$-connectivity.

Put $k=s-1$. If both sides of $D$ have size at least $k$, induction on its order $n$ gives $e(D)\le k(n-k)$. Equality of one size with $k$ is immediate, and otherwise we can delete a vertex of degree at most $k$ if one exists. With larger minimum degree a separator of size at most $k$ exists by the first paragraph. Each side outside the separator contains vertices of both colours, since a vertex on a monochromatic side could have neighbours only in the separator. Thus each side together with the separator has more than $k$ vertices of each colour. Apply induction to these two graphs of total order at most $n+k$. Smaller bipartitions satisfy the stated bound directly.
\end{proof}
By Lemma~\ref{small} the number of vertices with at least $ut$ neighbours in a set of size at most $Bt$ is at most
\begin{equation}
 (s-1)\binom{\lfloor Bt\rfloor}{s}\bigg/\binom{\lceil ut\rceil}{s}
 \le s(2B/u)^s\quad(ut\ge2s).
 \label{profiles:eq:2}
\end{equation}

For fixed $B$ this is $o(t/s)$ even at $u=1/(100s)$ since $g\ge s^{2+\xi}$.

\subsection{Local deletion conditions}
Choose $K$ neighbours $D_v$ of each $v$ and up to $2s$ further neighbours $E_v$, taking all if fewer remain. Say $u$ is near $v$ if $|D_u\cap D_v|\ge t-10s$. Put
\[
 F_v=\bigcup_{u:\,u\text{ is near }v}(D_u\cup E_u).
\]
Fewer than $s$ vertices are near $v$, since otherwise their lists share at least $K-12s^2>s$ entries in $D_v$. Thus $D_v\subseteq F_v$ and $|F_v|\le K+15s^2\le2t$. The local condition on $Y$ is
\[
 |D_v\cap Y|\ge s+3\quad\Longrightarrow\quad |F_v\cap Y|\le a\qquad (v\notin Y).
\]

Call $Y$ admissible if this holds and $G-Y$ is $t$-connected, and strictly admissible if additionally the implication holds for all vertices. Strict admissibility passes to subsets, since each restored vertex has at least $K-a=t$ remaining neighbours.

\begin{lemma}\label{local}
For admissible $Y$ put $F=G-Y$ and take $d=s$ in Section~\ref{sec:upper}. At least $q(F)/3$ terminal blocks in a maximizing decomposition satisfy
\begin{equation}
 |U_i^0|\ge c t g,\qquad |N_F(U_i^0)|\le4t.
 \label{profiles:eq:3}
\end{equation}

During successive admissible deletions of at most $s+1$ vertices each, the number of distinct disjoint candidates ever passing the local test but failing connectivity is at most
\begin{equation}
 t^{o(1)}\,t q(G-Y),
\label{profiles:eq:4}
\end{equation}
where $Y$ now denotes the final deleted set.
\end{lemma}
\begin{proof}
Apply Lemma~\ref{blocks}. A trial passing the local test leaves a nonempty graph of minimum degree at least $t$. If a separator $S$ of size below $t$ leaves a small component $A$, then $|A|<s$ by Lemma~\ref{small}. Writing $Y$ temporarily for the proposed deletion, each $u\in A$ satisfies
\[
 |D_u\cap Y|\ge K-(t-1)-(s-2)=s+3,\qquad
 |D_u\cap S|\ge K-a-(s-2)\ge t-s .
\]

Thus the vertices in $A$ are mutually near. Their lists $D_u\cup E_u$ together contain at least $K$ vertices outside $A$, since either some $E_u$ is full or the union includes the entire external neighbourhood in $G$. These vertices lie in $Y\cup S$, forcing $|F_v\cap Y|>a$ for every $v\in A$. This contradicts the local test. Thus a failed trial gives a large separation and Corollary~\ref{blocked} applies.
\end{proof}
Over admissible sets take
\[
 B=\max_Y (tq(G-Y)-|Y|/10)
\]

Fix a maximizer $Y_*$ and put $F=G-Y_*$, $b=q(F)$. The empty set gives $B\ge t$, so
\begin{equation}
 B\le tb,\quad |Y_*|\le 10tb,\quad
 tq(G-Y)\le B+|Y|/10\quad(Y\text{ admissible}).
 \label{profiles:eq:5}
\end{equation}

Use the blocks in \eqref{profiles:eq:3} for this $F$. All subsequent trials start afresh in $G$ unless otherwise specified.

\begin{lemma}\label{regions}
At least $b/5$ of these blocks contain pairwise anticomplete regions $U_i$ of sizes $n_i\ge ctg$ with $|N_F(U_i)|=O(t)$. In one region every locally valid deletion of at most $t/s^2$ vertices is admissible. Apart from $O(stb)$ shared lists, any $F_v$ meeting a region belongs to a vertex of that region and meets no other. All but $o(n_i)$ vertices there have $|D_v\cap U_i|\ge(1-o(1))t$, and only $o(n_i)$ outside vertices have $|D_v\cap U_i|\ge t/2$.
\end{lemma}
\begin{proof}
In each block choose an inclusion-minimal $R_i$ of size at least $t$ with $|N_F(R_i)|\le4t$. By \eqref{profiles:eq:2} all but $t^{o(1)}$ vertices have internal degree at least $t/2$, so for $n=|R_i|$ common-neighbour counting gives
\[
 (n/2)(t/3)^s\le s n^s,\qquad n\ge c_0 t g .
\]

Discard vertices with more than $t/(100s)$ external neighbours in $F$, losing $o(t/s)$ by \eqref{profiles:eq:2}. The remaining $P_i$ satisfies
\begin{equation}
 \delta(G[P_i])\ge (1-1/(50s))t .
 \label{profiles:eq:6}
\end{equation}

For any separation of $G$ with $|S|\le2t$ choose a side meeting $N_F(R_i)$ in at most $2t$ vertices. Its intersection with $R_i$ has boundary at most $4t$ in $F$, so is either all of $R_i$ or has size below $t$, hence at most $t^{o(1)}$ by \eqref{profiles:eq:2} applied to the intersection and its boundary. Thus a unique dominant side contains all but $t^{o(1)}$ vertices of $P_i$ outside $S$. Across all indices the exceptional vertices still number $t^{o(1)}$ by \eqref{profiles:eq:6} and \eqref{profiles:eq:2} applied to $S$. If $|S|\le t+t/s^2$ there are fewer than $s$, since any $s$ would share at least $t-t/50-o(t)$ neighbours in $S$.

Start with one class of indices and $P'_i=P_i$. Whenever such a separation of order at most $2t$ distinguishes dominant sides in a class, split it accordingly and restrict each $P'_i$ there to its dominant side determined by the original $P_i$. Each split costs at most $2t+t^{o(1)}$ vertices. For each class put $P=\bigcup P'_i$, $Z=N_G(P)$. Initially $|Z|=O(tb)$ by \eqref{profiles:eq:5}, the original boundaries and discarded vertices. Each split increases the boundary sum by $O(t)$ since the new boundaries intersect only in $S$. Thus the final sum is $O(tb)$.

For each final class protect the endpoints $T_*$ in $P$ of a maximum matching to $Z$. An equal-sized vertex cover $T_0\cup Z_1$ has $T_0\subseteq T_*$ and $Z_1\subseteq Z$ matched into $T_*\setminus T_0$. If a locally valid $X\subseteq P\setminus T_*$ of size at most $t/s^2$ fails, the proof of Lemma~\ref{local} gives a large separation with separator $S$ in $G-X$, $|S|<t$. For $S\cup X$ all indices here have the same dominant side $A$ and the other side $D$ has $|D\cap P|<s$. Put
\[
 S'=(S\setminus P)\cup(D\cap Z_1)\cup((S\cup D)\cap T_0).
\]

Partners of $D\cap Z_1$ lie in $(S\cup D)\cap(T_*\setminus T_0)$, giving
\[
 |S'|\le |S\setminus P|+|(S\cup D)\cap T_*|
 \le |S|+|D\cap P|<K .
\]

Thus $D\setminus(P\cup Z_1)$ is nonempty, and its edges into $P$ end in $T_0$ outside $A\cup X$. Hence $S'$ separates it from $A$ in $G$, a contradiction.

Total losses including protection are $O(tb)$, leaving at least $b/4$ indices losing only $O(t)$ each. Put $U_i=P'_i\setminus T_*$. By \eqref{profiles:eq:2} at most $s(Cs^{1/4})^s=o(t)$ vertices have $t/s^{1/4}$ external neighbours in $F$, and at least $t$ entries of each internal vertex's $D_v$ lie in $F$. Put $Z_i=\{v\notin U_i:|D_v\cap U_i|\ge t/2\}$. Each vertex occurs at most three times and lies in $Y_*$ or a boundary, so $\sum|Z_i|=O(tb)$. Discard the $o(b)$ regions with $|Z_i|>st$.

Declare lists shared if their owners are near a vertex of $Y_*$, a boundary vertex or an internal vertex with fewer than $t/2$ internal entries. This costs $O(stb)$. If any other $F_v$ meets $U_i$ through $D_u\cup E_u$, then $u\in U_i$ with at least $t/2$ internal entries. Nearness forces $D_v$ to meet $U_i$, hence $v\in U_i$.
\end{proof}

\subsection{Columns of very high multiplicity}
For $w\in U_i$ take $D'_w$ consisting of $\min(2t,|N_{U_i}(w)|)$ internal neighbours, with $N_U(w)=N_G(w)\cap U$. Elsewhere take $D'_w=\varnothing$. Set $D''_w=D_w\cup D'_w$, $K'=4t$ and
\[
 R_j(Y)=|\{v:|D''_v\cap Y|\ge j\}|,\qquad B_1=100(s+1)^2 .
\]

A singleton rejected by the strict local test belongs to a list whose $D_v$ already has $s+2$ deletions. Thus at most $2tR_{s+2}(Y)$ distinct vertices have been rejected locally by any given time.
\begin{lemma}\label{rows}
Every strictly admissible $Y$ satisfies
\begin{equation}
 R_s(Y)\le t^{B_1}(|Y|+B).
 \label{profiles:eq:7}
\end{equation}

\end{lemma}
\begin{proof}
Suppose the maximum $D$ of $R_s(A)/(|A|+B)$ over such sets exceeds $t^{B_1}$. For a maximizer put $N=|A|+B$ and retain its vertices independently with probability $u=t^{-4(s+1)}$, giving $P$. Specifying $s$ entries and taking a union bound for $s+2$ gives
\[
 \mathbb E R_s(P)\ge u^s DN,\qquad
 \mathbb E R_{s+2}(P)\le (K' u)^{s+2} DN .
\]

Starting at $P$, test each outside $w$ with $|D''_w\cap P|\ge s$ once in fixed order with probability $z=t^{-10(s+1)^2}$, preserving strict admissibility. For the final $Y$, Lemma~\ref{fragile} applied between old and new deletions gives
\[
 s|Y\setminus P|\le (s-1)|Y|,\qquad |Y|\le s|P| .
\]

Cuts block at most $t^{o(1)}N$ vertices by \eqref{profiles:eq:4} and \eqref{profiles:eq:5}, and $R_s(Y)\le sDN$. Each list newly reaching $s+2$ requires a success after reaching $s$, with at most $K'$ subsequent opportunities. Conditioning before trials yields
\[
 \mathbb E R_{s+2}(Y)\le (K'u)^{s+2}DN+K'zsDN .
\]

Since blockage is predictable, comparison of expected attempts with successes and rejections gives
\[
 z(u^sDN-N)\le sN+zt^{o(1)}N+2tz\big((K'u)^{s+2}+K'zs\big)DN .
\]

This contradicts $K'(K'u)^{s+2}+(K')^2zs=o(u^s)$ and $zu^sD\to\infty$.
\end{proof}
Put
\[
 P=10(B_1+1),\quad L_*=100s^2P,\quad \pi=t^{-P},
 \qquad d_i(x)=|\{w\in U_i:x\in D'_w\}|\quad(x\in U_i).
\]

Call a region ordinary if columns with $d_i(x)>t^{L_*}$ receive fewer than $\tau^4tn_i$ incidences. By Lemma~\ref{regions},
\begin{equation}
 (1-o(1))tn_i\le S_i=\sum_{x\in U_i} d_i(x)\le 2tn_i .
 \label{profiles:eq:8}
\end{equation}

\begin{lemma}\label{ordinary}
For fixed $\delta$ all but $o(b)$ regions are ordinary.
\end{lemma}
\begin{proof}
Otherwise take $c_0b$ or more exceptions along a subsequence, $c_0>0$. Each $n_i>t^{L_*}$. Exclude the $t^4$ largest columns and denote the remaining columns above threshold by $T_i$. Each has $d_i(x)\le2n_i/t^3$. At most $st^{4s}$ rows meet $s$ excluded columns by Lemma~\ref{fragile}. Subtracting $sn_i+2tst^{4s}$ incidences leaves at least $cn_i$ rows meeting at least $ct$ columns in $T_i$ for fixed $c>0$.

For $x\in T_i$ let $Z_x$ consist of other columns there sharing more than $\pi^{4s}d_i(x)$ rows with it. Then $|Z_x|\le K'\pi^{-4s}$ and the number of rows containing $x$ and at least $s-1$ such columns is at most
\[
 (s-1)\binom{\lfloor K'\pi^{-4s}\rfloor}{s-1}.
\]

Multiplication by $|T_i|\le K'n_i/t^{L_*}$ gives $o(n_i)$. Discard these rows. In each remaining long row choose $s$ columns $E_w$ avoiding all ordered pairs $x,y$ with $y\in Z_x$. Indeed the directed graph has outdegree at most $s-2$, so each induced underlying graph has average degree at most $2(s-2)$ and greedy selection suffices. At least $c'n_i$ rows remain.

Order all these regions' columns in $T_i$ by decreasing $\omega_x=d_i(x)/n_i$ of total at most $K'b$. Test strict admissibility before tossing independent coins of probability $\pi$, deleting on unblocked successes. Write $Y_l,F_l$ for deletions and number blocked through trial $l$. After a list reaches $s$ it needs two further successes among at most $K'$ coins. Conditioning at first passage and using Lemma~\ref{rows} gives
\[
 \mathbb E |Y_l|\le \pi l,\qquad
 \mathbb E R_{s+2}(Y_l)\le(K'\pi)^2t^{B_1}(B+\pi l).
\]

Thus \eqref{profiles:eq:4}, \eqref{profiles:eq:5} and the local rejection bound give $\mathbb EF_l\le t^{o(1)}(B+\pi l)$. Summation by parts with decreasing weights yields
\begin{equation}
 \sum_x\omega_x\Pr(x\text{ blocked})
 \le t^{o(1)}(2B/t^3+\pi K' b)=o(b).
 \label{profiles:eq:9}
\end{equation}

Give each designated row weight $1/n_i$. Rows with all $E_w$ coins successful have expected weight at least $c'c_0\pi^sb$. Let $X_x$ count designated rows containing $x$ whose other coins succeed. Disjoint remaining sets give independent events and each row overlaps at most $(s-1)\pi^{4s}d_i(x)$ others, so
\[
 \mathbb E X_x\le d_i(x)\pi^{s-1},\qquad
 {\rm Var}(X_x)\le d_i(x)+(s-1)\pi^{4s}d_i(x)^2.
\]

The coin of $x$ is independent of its blockage indicator jointly with $X_x$. By \eqref{profiles:eq:9} and Cauchy--Schwarz the expected blocked weight is at most
\[
 \pi^s\sum_x\omega_x\Pr(x\text{ blocked})
 +\pi\sum_x\omega_x(t^{-L_*/2}+\sqrt{s-1}\,\pi^{2s})
 =o(\pi^s b).
\]

Yet the number of completed rows through time $l$ is bounded by $R_s(Y_l)$ of expectation at most $t^{B_1}(B+\pi l)$. At completion on $x$ the row weight is below $t^{-L_*}\omega_x$. Summation by parts now bounds the expected completed weight by
\[
 t^{B_1-L_*}(2B/t^3+\pi K'b)=o(\pi^s b),
\]
a contradiction.
\end{proof}
\subsection{Choosing the incidence systems}
We consider two alternatives. Each asserts that, along an infinite subsequence of graphs, at least $c_0 b$ regions have the stated property for some fixed $c_0>0$. The regions, their lists and the counts $d_i(x)$ were chosen independently of $\delta$. For each alternative we first fix its witnesses, then fix $\delta>0$ subject to the restrictions below, and only then invoke Lemma~\ref{ordinary}. Suppress $i$ and write $n=|U|$.

First suppose that for fixed $0<c\le1$,
\[
 E=\sum_{x\in U}(d_i(x)-t)_+\ge c tn .
\]

Require $\delta\le c/10^5$. If this alternative fails for every fixed $c>0$, discard $o(b)$ regions to obtain $E=o(tn)$ uniformly. Since $S_i\le tn+E$, \eqref{profiles:eq:8} gives $S_i\sim tn$. Here and below one may impose thresholds $1/j$ for each fixed $j$ beyond successive sufficiently large indices and let $j$ increase along these intervals. By Lemma~\ref{regions} the sum of negative deviations of $|D'_w|$ from $t$ is $o(nt)$, hence so is the sum of positive deviations. Thus all but $o(n)$ vertices are regular in the sense that uniformly
\[
 |N_U(w)|=(1+o(1))t,\qquad |D_w\triangle N_U(w)|=o(t).
\]

Write $\mathcal R(U)$ for these vertices and use the pseudometric
\[
 d(u,w)=|N_U(u)\triangle N_U(w)|/t.
\]

Let $\operatorname{dist}_j(w)$ be the distance to the $j$th nearest regular vertex, counting $w$ first and breaking other ties by a fixed order. Whenever we use $\operatorname{dist}_j(w)=o(1)$ to select vertices, we impose a common deterministic bound tending to zero along the sequence.

The second alternative is that at least $hn$ regular vertices satisfy $\operatorname{dist}_{r+1}(w)\ge h$ for fixed $0<h<1$ and integer $r\ge1$. Choose the least possible $r$ across subsequences and thresholds. Then after discarding $o(b)$ regions, all but $o(n)$ vertices are regular with $\operatorname{dist}_r(w)=o(1)$, by minimality and the same diagonal argument. Put $\eta_0=h/100$ and require $\delta\le\eta_0/10^5$. In either alternative retain only ordinary regions by Lemma~\ref{ordinary}.

For singleton columns $T\subseteq U$ and rows $W\subseteq U$, possibly overlapping, choose $q$ incidences $A_w\subseteq D'_w\cap T$ per row. Put
\[
 m=|T|,\qquad M=n/m=t^\gamma,\qquad
 N=|W|,\qquad d'_z=|\{w\in W:z\in A_w\}| .
\]

Throughout the three singleton cases below we use $r=1$ in the sampling procedure, regardless of the witness in the second alternative. The original witness is used again in the grouped case. If columns of degree above $t^{1+\tau}$ receive at least $\tau^2tn$ incidences, use one of the following two cases.

\paragraph{Very high degrees.}
If $(t^{201},t^{L_*}]$ accounts for at least $\tau^2tn/4$, divide it into at most $sL_*+1=O(s^5)$ intervals of ratio at most $g$. The interval with the most incidences gives columns $T$ with at least $nt/s^7$ incidences. Take $q=\lfloor t/s^9\rfloor$ and let $W$ consist of all rows meeting $T$ at least $q$ times. There are at least $n/s^9$ by the row bound $2t$. Since $mt^{201}\le2tn$ and the largest degree is at most $g$ times the mean,
\begin{equation}
 M\ge t^{199},\qquad d'_z\le 2g tM\le D_0:=M q g s^{10}.
 \label{profiles:eq:10}
\end{equation}

\paragraph{Intermediate degrees.}
Otherwise, since the region is ordinary, there are at least $\tau^2tn/2$ incidences in $(t^{1+\tau},t^{201}]$. Divide this range into a constant number of intervals of ratio at most $t^\tau$. Take as $T$ the columns in an interval of maximum total incidence. They account for at least $ctn$ incidences, where $c=c(\tau)>0$. Take $q=\lfloor ct/4\rfloor$ and use all rows meeting $T$ at least $q$ times. There are at least $cn/4$ such rows, since $ctn\le nq+2tN$. The interval endpoints and total count give
\begin{equation}
 t^{\tau/2}\le M\le t^{201},\qquad d'_z\le2 t^{1+\tau} M\le M q t^{2\tau}.
 \label{profiles:eq:11}
\end{equation}

Separate $\gamma<1.1$ from $\gamma\ge1.1$. In both degree cases take
\begin{equation}
 p=p_0 M^{-1/(Hs)},\qquad \mu=mp,\qquad
 \rho=(10/\delta)\mu/N .
 \label{profiles:eq:12}
\end{equation}

Then
\begin{equation}
 \mu\to\infty,\qquad
 \frac{p}{M}\le\rho\le\frac{10s^9p}{\delta M}.
 \label{profiles:eq:13}
\end{equation}

Indeed $n/s^9\le N\le mM$ and $N(q/2)^s\le sm^s$ by counting common rows. Hence
\[
 \mu\ge p (M/s^{10})^{1/(s-1)}(q/2)^{s/(s-1)}
 \ge c'\frac{s}{g^\alpha}\,g\,\frac qt\,
 M^{1/(s-1)-1/(Hs)} .
\]

Here $(q/t)^{1/(s-1)}$ is bounded below. For intermediate degrees $q/t$ is bounded below. For very high degrees the factor from $M$ is at least $g^{199(1-1/H)}$ by \eqref{profiles:eq:10}, which dominates $s^9$ since $g\ge s^2$ and $H=2-4\delta$.

\paragraph{Transition range.}
In the remaining regions put
\[
 K_0=\lceil s g^{-3\varepsilon}\rceil,\qquad
 v_0=\beta/(20K_0).
\]

If degrees above $t^{1+v_0}$ account for at least $2\tau^2tn$ incidences then $v_0<\tau$. Split exponents $v$ of degrees $t^{1+v}$ in $(v_0,\tau]$ into $O(\log g)$ dyadic intervals. Let $T$ consist of the columns in an interval $(u,2u]$ of maximum total incidence, truncating the last interval if necessary. These columns account for at least $nt/(\log g)^2$ incidences. With $q=\lfloor t/(\log g)^4\rfloor$ and all qualifying rows this gives
\[
 N\ge n/(\log g)^4,\qquad t^u/2\le M\le t^{2u}(\log g)^2,\qquad
 d'_z\le t^{1+2u}.
\]

Take
\[
 p=p_0,\qquad \mu=mp,\qquad \rho_w=(10/\delta)\mu/N\le p\,t^{-u+o(u)},
\]
Indeed, $us\ge \beta s/(20K_0)\to\infty$ since $K_0/s\le g^{-3\varepsilon}+1/s$. Thus $(\log g)^{O(1)}=t^{o(u)}$ and $\rho_w/p\le(20/\delta)(\log g)^4t^{-u}$. Counting common rows as in the proof of \eqref{profiles:eq:13}, now using $N\ge n/(\log g)^4$ and $q\sim t/(\log g)^4$, gives $\mu\ge c'sg^{1-\alpha}/(\log g)^5\to\infty$.

\paragraph{Surplus and grouped columns.}
In all remaining regions use disjoint $r$-sets as columns. An incidence with a column means adjacency to every member of that column. Put $q_w=|A_w|$, $\mathcal S=\sum_W q_w$.

In the first alternative take $r=1$ and use singleton columns of degree above $t$, padding to at least $\lceil cn/8\rceil$ columns. Their total degree is at least $mt+3ctn/4$. Start with $A_w=D'_w\cap T$ and identify each singleton column with its vertex. Remove incidences above degree $t^{1+v_1}$, $v_1=\min(v_0,\tau)$, losing fewer than $2\tau^2tn$, and discard rows with $q_w<ct/10$. Thus $\mathcal S\ge(1+c/2)mt$. Put $M(w)=\{w\}$.

In the second alternative take the $r$ nearest regular vertices of each regular $w$ with $\operatorname{dist}_{r+1}(w)\ge h$ and $\operatorname{dist}_r(w)=o(1)$. The sets have diameter $o(1)$ and distance at least $h/2$ from other regular vertices, so distinct sets are disjoint. Choose a representative $u$ in each distinct set. Discard its set if $|D_v\triangle N_U(u)|<ht/10$ for some $v\in(U\setminus\mathcal R(U))\cup Z_i$, with $Z_i$ from Lemma~\ref{regions}. A vertex excluding two sets would give two representatives at distance below $h/5$, contradicting the separation of the sets. Before these exclusions there were at least $(hn-o(n))/r$ distinct sets. The excluded vertices number $o(n)$ by Lemma~\ref{regions}, leaving $m\asymp n$ columns. For any column $x$ with representative $u$ and any $v\notin x$,
\[
 |F_v\cap N_U(u)|\le (1-\eta_0)t ,
\]
since otherwise $|F_v\setminus D_v|=O(s^2)$ gives symmetric difference at most $(2\eta_0+o(1))t$, violating separation or the exclusion test.

For every regular $w$ with $\operatorname{dist}_r(w)=o(1)$ let $M(w)$ be its $r$ nearest regular vertices including itself. Let $A_w$ consist of the columns completely joined to $M(w)$. Each column has $(1+o(1))t$ common neighbours in $U$, as it has fixed size and diameter $o(1)$. Ignoring the $o(n)$ unused rows $A$ loses at most
\[
 \sum_{z\in A}d_i(z)\le t|A|+E=o(nt) ,
\]
since regular vertices have $D'_u=N_U(u)$. Testing the other members of $M(w)$ loses at most $\sum_{z\in M(w)}|N_U(w)\setminus N_U(z)|=o(t)$ columns per row. Discard rows with $q_w<c_1t$ for sufficiently small fixed $c_1>0$, retaining $\mathcal S\ge(1-\eta_0/100)mt$ and $d'_x\le2t$.

In both cases $N\asymp m\asymp n$ and $c_2t\le q_w\le2t$. Put $k=\lceil s/r\rceil$. By Lemma~\ref{fragile} any $k$ columns share fewer than $s$ rows and $k$ rows with disjoint $M(w)$ share fewer than $k$ columns. No vertex $z$ lies in more than $4s$ sets $M(w)$, since otherwise $4s$ such regular vertices have average incidence $(1-o(1))4s$ per vertex of $N_U(z)$. Convexity of binomial coefficients gives some $s$ with at least $|N_U(z)|2^{-s}>s$ common neighbours. Set
\[
 \Gamma=t^{1/k},\qquad p=\frac{k}{t\Gamma^\alpha},\quad
 \mu=mp,\qquad \rho_w=(1+150\delta)r\mu\, q_w/\mathcal S .
\]

Then $\rho_w\asymp p\le p_0$, $p=t^{-1+o(1)}$. Counting gives $N(c_2t/2)^k\le sm^k$, hence $m\ge c_3t\Gamma$ and $\mu\to\infty$. Since $r$ is fixed,
\[
 \Gamma\ge g,\qquad \Gamma^{1/r}=g^{1-O_r(1/s)}.
\]

\subsection{Selecting columns and centres}
Retain a most frequent case and then a most frequent size range, small if $\mu\le t^{1-4\delta}$ and large otherwise. In the transition range further retain the most frequent pair of $u$ and a dyadic interval for $\rho_w/p\in[t^{-3\tau},1]$. This costs at most $O(\log g\log t)=t^{o(1)}$ classes. Thus at least $bt^{-o(1)}$ regions participate in that case and $\Omega(b)$ in every other case.

Select columns $Q$, then conditionally independently select centres $w$ with probabilities $\lambda_w$, joining each to all members of its $j_w=|A_w\cap Q|$ selected columns. In the resulting bipartite graph $D$ count coincident roles separately, including isolated column members. Put $R_D=|V(D)|$ and let $I_z$ be a member's degree for column $z$, zero if unselected.

Apply Lemma~\ref{sampling} jointly to the disjoint union in the transition range (type II) and in the surplus and grouped cases (type I). In the latter two use $G=\Gamma$ in that lemma and conflicts for intersecting $M(w)$, of degree $O(s^2)$. The multiplicity bound follows from $v_0$ for $r=1$ and from $2t$ for $r>1$ since $k/\lceil k\Gamma^{-3\varepsilon}\rceil\to\infty$. For transition rows use Lemma~\ref{fragile} with no conflicts. Targets within each experiment are comparable, so \eqref{correct:eq:3} gives
\[
 \sum_{U}\sum_{w\in W(U)}\mathbb E\lambda_w
 =(1-o(1))\sum_{U}\sum_{w\in W(U)}\rho_w .
\]

For intermediate and very high degrees select columns independently with regional probability $p$.

For intermediate degrees take $q_w=q$, $\rho_w=\rho$, $k=s$, $\Gamma=g$ and
\[
 (\ell,k_-,k_+)=(1+2\delta,1+\delta,1+3\delta).
\]

Set
\begin{equation}
 L_w=\frac{\ell k}{p q_w},\qquad Z_w=(1+p(L_w-1))^{q_w},\qquad
 \lambda_w=\frac{\rho_w L_w^{j_w}}{Z_w}\,{\bf1}_{k_-k\le j_w\le k_+k}.
 \label{profiles:eq:14}
\end{equation}

Since $1<L_w\le Cg^\alpha M^{1/(Hs)}$, \eqref{profiles:eq:13} yields
\begin{equation}
 \lambda_w\le p\,t^{k_+\alpha+o(1)} M^{-1+k_+/H}.
 \label{profiles:eq:15}
\end{equation}

Here $k_+\alpha<.501$ and $k_+\alpha-\gamma(1-k_+/H)<-.04$ for $\gamma\ge1.1$. Thus $\lambda_w\le t^{-12\delta}$ and even $\lambda_w\le p$ in the latter range. Tilting the binomial distribution by $L_w^{j_w}/Z_w$ gives success probability $pL_w/(1+p(L_w-1))$, mean $(\ell+o(1))k$ and variance $O(k)$, so Chebyshev gives $\mathbb E\lambda_w\sim\rho_w$.

For very high degrees put $k=\lceil(1+2\delta)s\rceil$ and
\[
 \pi_k=\binom qk p^k(1-p)^{q-k}.
\]

Select with probability $\rho/\pi_k$ only for $j_w=k$ passing the test \eqref{profiles:eq:20} below. We have
\begin{equation}
 \frac{\rho}{\pi_k}
 \le\frac{\rho e^{2pq}}{(qp/k)^k}
 \le p\,t^{7+o(1)} M^{-1+k/(Hs)}\le p ,
\label{profiles:eq:16}
\end{equation}
by $k/(pq)\le4s^9g^\alpha M^{1/(Hs)}$, $g\ge s^2$, $pq\le2s$ and \eqref{profiles:eq:10}.

\begin{lemma}\label{moments}
With $\mathcal M=\sum_U\mu_U$, we have
\begin{equation}
 \begin{aligned}
 \mathbb E R_D&=O(\mu),\qquad
 \sum_U\mathbb E(e(D)-(s-1)R_D)\ge\delta s\mathcal M,\\
 \mathbb E[I_z^2\mid z\in Q]&\le t^{5\tau},\qquad
 \mathbb E R_D^2\le t^\tau\mu^2 .
 \end{aligned}\label{profiles:eq:17}
\end{equation}

\end{lemma}
\begin{proof}
In the surplus and grouped cases each centre contributes at least $(1-121\delta)s$ edges beyond $s-1$, and the expected total number is asymptotic to $(1+150\delta)r\mathcal M$. Their coefficient product exceeds $1+2\delta$. Otherwise each contributes at least $\delta s$ with expected count asymptotic to $(10/\delta)\mathcal M$, subject to the test below. Column members cost at most $(s-1)r\mathcal M$ in expectation. The regional first moment follows from $\sum\rho_w=O(\mu)$.

In the three cases of Lemma~\ref{sampling}, apply \eqref{correct:eq:4} with $n'=d'_z\le t^{1+2\tau}$ for the conditional bound. By \eqref{eq:subset-moment} and $\rho_w=O(\mu/N)$ the centre count has second moment at most
\[
 O(\mu)+O\big((\mu/N)^2N(N+t)\big)=O(\mu^2),
\]
since $N\ge t$ by the size estimates. Column counts have second moment at most $\mu+\mu^2$ by summing over pairs of arrival times.

For intermediate degrees put $L_*'=\max L_w$. Given $z\in Q$, a row meeting it has probability at most $\rho_wL_w$. For two distinct such rows with $y=|A_w\cap A_{w'}|/q$, the joint probability is at most
\begin{equation}
 \rho_w L_w\rho_{w'}L_{w'}(1+2L_*' y)^{k_+k}.
 \label{profiles:eq:18}
\end{equation}

Reveal the first hit set. Outside the first row the expected multipliers of the second cost at most $Z_{w'}$. Apart from $z$ the at most $k_+k$ hits are uniform given their count, so any $j$ specified hits are shared with probability at most $(2y)^j$. Expanding the product of $1+(L_{w'}-1){\bf1}_{\rm shared}$ proves \eqref{profiles:eq:18}. Unconditionally omit the two leading $L$ factors.

For $y\le1/(kL_*')$ the last factor is at most $e^{2k_+}$. In a larger dyadic range $[v,2v]$ there are at most $s(C/v)^k$ partners per row by counting $k$-subsets, since $tv\gg k$. Their last factors sum, after division by $Mt$, to at most
\begin{equation}
 \frac{s(C/v)^k(1+4L_*'v)^{k_+k}}{Mt}
 \le
 \begin{cases}
 t^{k_+\alpha-1+o(1)}M^{-1+k_+/H},&L_*'v\ge1,\\
 t^{\alpha+1/2-100\varepsilon-1+o(1)}M^{-1+1/H},&L_*'v<1 .
 \end{cases}\label{profiles:eq:19}
\end{equation}

Use $v^{k_+-1}\le1$ or $v^{-1}\le2kL_*'$ and $k^k\le t^{1/2-100\varepsilon}$ respectively. Both exponents of $t$ are strictly negative and the $O(\log t)$ ranges sum to $o(1)$. With $P_*=\max\rho_wL_w=O(s/(Mt))$ and $P'=\max\rho_w=O(\mu/N)$,
\[
 \mathbb E[I_z^2\mid z\in Q]
 \le d'_z P_*+P_*^2 d'_z\big(O(d'_z)+o(Mt)\big),
\]
which is at most $t^{5\tau}$ by \eqref{profiles:eq:11}. The unconditional centre second moment is at most
\[
 NP'+(P')^2N\big(O(N)+o(Mt)\big)=O(\mu^2)
\]
since $N=\Omega(mM)$ and $m=\Omega(t)$.

For very high degrees set $\theta=M^{-3/(4s)}$ and let $d'_A$ count rows containing $A$. Require every nonempty subset $A$ of the hit set to satisfy
\begin{equation}
 d'_A\le D_0\theta^{|A|-1}.
 \label{profiles:eq:20}
\end{equation}

This holds for singletons by \eqref{profiles:eq:10} and for $|A|\ge s$ since $D_0\theta^k\ge qM^{.2}>s$. Sample a uniform row and $k$ ordered distinct entries uniformly. In a minimal violation designate a last element and expose the other $j$ positions $I$, $1\le j\le s-2$. Then
\[
 D_0\theta^j<d'_I\le D_0\theta^{j-1}.
\]

The conditional row is uniform among those containing $I$. The last element must belong to
\[
 Z_I=\{y\in T\setminus I:d'_{I\cup\{y\}}>D_0\theta^j\}
\]
of size at most $q/\theta$ by summing degrees. If $M\le t^{s/2}$ then $|Z_I|\le2s/\theta$, since otherwise the mean intersection exceeds $\theta|Z_I|>2s$, and convexity applied to $(s-j)$-subsets gives
\[
 d'_I(\theta/2)^{s-j}\le s-1 ,
\]
contradicting $d'_I\theta^{s-j}>D_0\theta^s\ge qM^{1/4}$. The last position therefore fails with probability at most $2s/(\theta(q-j))\le t^{-.5}$. If $M>t^{s/2}$ set $q_0=\lceil t^{.95}\rceil$. Rows containing $I$ and meeting $Z_I$ at least $q_0$ times number at most
\[
 (s-1)\binom{\lfloor q/\theta\rfloor}{s-j}\bigg/\binom{q_0}{s-j}
 \le s(2t^{0.05}/\theta)^{s-j}.
\]

Dividing by $d'_I>D_0\theta^j$ gives less than $t^{-.06s}$ using $M^{1/4}>t^{s/8}$. Other rows cost at most $q_0/(q-j)<t^{-.04}$. Union over $k2^k=t^{o(1)}$ choices proves loss $o(1)$ and expected centre count $(1-o(1))N\rho$.

Before screening each exact hit set has selection mass $\rho/\binom qk$. Given $z\in Q$, sets containing $z$ in an incident row have total mass
\[
 D_1=\rho k/(pq).
\]

Requiring $j$ more entries costs a factor at most $(2k/q)^j$. Two exact sets sharing $j$ further hits have joint mass at most the product times $p^{-j}(1-p)^{-2q}$, with incompatible sets impossible and $pq=o(1)$. Fix a passing first set. Choosing $j$ shared entries in at most $k^j$ ways leaves at most $D_0\theta^j$ partner rows by \eqref{profiles:eq:20}. Relative to the first mass the overlap contribution is at most
\begin{equation}
 (1+o(1))D_0D_1\sum_{j=1}^{k-1}
 \left(\frac{2 k^2\theta}{p q}\right)^j=o(D_0D_1),
\label{profiles:eq:21}
\end{equation}
because
\[
 \frac{2k^2\theta}{pq}
 \le 20s^{10}g^\alpha M^{-(3/4-1/H)/s}
 \le 20s^{10}g^{\alpha-199\cdot .249}=o(1).
\]

The contribution from distinct rows with no shared hit other than $z$ is at most $(1+o(1))D_0D_1$, giving
\[
 \mathbb E[I_z^2\mid z\in Q]\le D_0D_1+(1+o(1))(D_0D_1)^2 ,
\]
where $D_0D_1=t^{o(1)}$ by \eqref{profiles:eq:10} and \eqref{profiles:eq:13}. Unconditionally disjoint partners cost at most $(1+o(1))N\rho$. For $j\ge1$ use $D_0\theta^{j-1}$ partners, giving at most
\[
 (1+o(1))D_0\rho\,\frac{2k^2}{pq}
 \sum_{j=1}^k\left(\frac{2k^2\theta}{pq}\right)^{j-1}
 =t^{o(1)}
\]

Thus the centre second moment is at most $N\rho(1+(1+o(1))N\rho+t^{o(1)})$. Combining with the column bound proves \eqref{profiles:eq:17}.
\end{proof}
\subsection{Losses on neighbourhood lists}
For $F_v$ let $Q_*$ be $r$ times the number of selected columns meeting it, $J$ its centre count, and $\bigcup Q$ the set of all selected column members. Charge respectively
\begin{equation}
 Q_*{\bf1}_{Q_*>a},\qquad J{\bf1}_{Q_*+J>a}\,L(v),
 \qquad
 L(v)=
 \begin{cases}
 {\bf1}_{v\notin\bigcup Q}&\text{grouped},\\
 1&\text{otherwise}.
 \end{cases}
 \label{profiles:eq:22}
\end{equation}

Call nonshared lists owned within a participating region internal.
\begin{lemma}\label{charges}
The expected total internal charges per region are respectively
\begin{equation}
 o(\mu t^{-10\tau}),\qquad o(\mu).
 \label{profiles:eq:23}
\end{equation}

Over shared lists they are $o(bt^{-10\tau})$ and $o(b)$, with the latter also $o(bt^{-10\tau})$ in the transition case.
\end{lemma}
\begin{proof}
For intermediate and very high degrees the column count is dominated by $\mathrm{Bin}(2t,p)$. When $\lambda_w\le p$, independent uniforms also dominate the combined count by $X\sim\mathrm{Bin}(4t,p)$. Use $p_0$ for shared lists. For threshold $r$ temporarily equal to $a$ or $\lfloor a-\delta s\rfloor$, mark one success and use the union bound on $r$ others:
\begin{equation}
 \mathbb E[X{\bf1}_{X>r}]
 \le 4tp(4etp/r)^r
 \le t^{-1-15\delta} M^{-r/(Hs)} .
 \label{profiles:eq:24}
\end{equation}

Indeed $(2-\delta)\alpha>1+18\delta$ and $e^{O(s)}=t^{o(1)}$. Since $r/(Hs)>1+1/(Hs)$, multiplying by $n=mM$ and dividing by $\mu$ costs in total at most $t^{-15\delta}g^\alpha/s$. Shared lists use $M=1$ and multiplicity $O(stb)$.

For intermediate degrees with $\gamma<1.1$ it remains to show $\Pr(J>\delta s)\le t^{-10}$. Indeed, on $J\le\delta s$ an overflow implies $Q_*>(2-\delta)s>J$, so its centre charge is covered by \eqref{profiles:eq:24}, and the exceptional contribution is negligible since $J\le2t$ and $n/\mu\le t^{2.1+o(1)}$. Let $h(I)$ count rows in the list containing $I$ and $\zeta=\tau/100$. Except with probability $t^{-20}$ all subsets of selected columns satisfy
\begin{equation}
 h(I)\le t^{\max(0,1-|I|/s)+\zeta}.
 \label{profiles:eq:25}
\end{equation}

This is immediate for $|I|\ge s$ or $|I|\le\zeta s/2$. Otherwise, for $j=|I|$, counting common columns of $s$ rows gives
\[
 \sum_{|I|=j}\binom{h(I)}s\le \binom{2t}s\binom{s}{j}.
\]

Each violating set is selected with probability at most $p_0^j$, so the union bound per size is
\[
 p_0^j\,2^s(4t^{j/s-\zeta})^s
 \le t^{-\zeta s+o(s)} ,
\]
which suffices after summation.

Take $l=\lceil100/\tau\rceil$. On \eqref{profiles:eq:25}, $J>\delta s$ supplies $l$ distinct selected rows with exact hit sets $B_w$. Sum in order, denoting previous hits by $U'$, of size at most $2ls$. Ignoring required misses gives a product of factors
\[
 p^{|B_w\setminus U'|}\rho L^{|B_w|}/Z,
\]
with regional parameters, charging hits only once. Summing over hit sets for a fixed row costs at most
\[
 \rho (1+L)^{|U'\cap A_w|}(1+pL)^q/Z
 \le \rho (1+L)^{|U'\cap A_w|} e^{O(s)} .
\]

For $j=|U'\cap A_w|\le k_+s$, \eqref{profiles:eq:25} gives at most $2^{2ls}t^{\max(0,1-j/s)+\zeta}$ rows across all regions. Using worst-case parameters in \eqref{profiles:eq:12} and \eqref{profiles:eq:13} gives per step at most
\[
 \max_{\substack{0\le u\le k_+\\ \tau/2\le\gamma\le1.1}}
 t^{-1-\gamma+\max(0,1-u)+\zeta+u(\alpha+\gamma/H)+o(1)}
 \le t^{-\tau/3},
\]
by convexity in $u=j/s$, checking $0,k_+$ with $k_+\alpha<.501$ and $k_+<H$. Thus the bound is $t^{-l\tau/3}+t^{-20}$.

For the other cases use Lemma~\ref{sampling} with at most $2t$ rows and $2t$ columns. The column and transition centre bounds follow from $n/m\le t^{3\tau}$ and the shared list count. Exempt only the column containing $v$ in the grouped case, if present. For every nonexempt column $x$, write $P_x$ for incident rows in the list. Then
\begin{equation}
 \sum_{w\in P_x}\frac{\rho_w}{p}\frac{t}{q_w}
 = (1+150\delta) r t\frac{m|P_x|}{\mathcal S}
 \le (1-400\delta)r t .
 \label{profiles:eq:26}
\end{equation}

Indeed in the surplus case use $|P_x|\le(1+o(1))t$ and $\mathcal S\ge(1+c/2)mt$. For grouped columns use $|P_x|\le(1-\eta_0)t$ and $\mathcal S\ge(1-\eta_0/100)mt$. Thus \eqref{profiles:eq:26} verifies \eqref{correct:eq:6}, and \eqref{correct:eq:7} summed over $O(\mu/p)$ internal and $O(stb)$ shared lists completes the proof.
\end{proof}

\begin{proposition}\label{structure}
For the sequence under consideration there are between $b/6$ and $b$ regions of Lemma~\ref{regions} with $E=o(nt)$, $(1-o(1))n$ regular vertices and $\operatorname{dist}_R(w)=o(1)$ for all but $o(n)$ regular vertices for every fixed $R$. Moreover $n/(tg^{B_0})\to\infty$ for each fixed $B_0>0$.
\end{proposition}
\begin{proof}
We exclude the surplus alternative first. Once it has been excluded, the diagonal argument defining the regular vertices applies and we can exclude the second alternative by the same argument below. In either case, assume the alternative holds and use the corresponding family of participating regions and the selection experiment of Lemma~\ref{moments}. In the transition case $\mathcal M\ge bt^{-o(1)}$, otherwise $\mathcal M/b\to\infty$. Let $D_Q,D_W$ denote the expected numbers of discarded selected columns and centres, respectively, and let $E_{\rm loss}$ count edges lost through these discards. By Lemma~\ref{moments} and Cauchy--Schwarz over columns and outcomes,
\begin{equation}
 \mathbb E E_{\rm loss}\le 3s D_W+
 r\sqrt{t^{5\tau}\mathcal M D_Q},
\label{profiles:eq:27}
\end{equation}
since centre degrees are at most $3s$. More explicitly, if $A_z$ is the event that a selected column is discarded, then
\[
 \sum_z\mathbb E[I_z\mathbf1_{A_z}]
 \le \left(\sum_z\Pr(z\in Q)\mathbb E[I_z^2\mid z\in Q]\right)^{1/2}
      \left(\sum_z\Pr(A_z)\right)^{1/2}.
\]
The two sums under the square roots are at most $t^{5\tau}\mathcal M$ and $D_Q$, respectively. It suffices to achieve
\begin{equation}
 D_Q=o(t^{-8\tau}\mathcal M),\qquad D_W=o(\mathcal M),
\label{profiles:eq:28}
\end{equation}
and embed each retained graph in an admissible deletion set. Indeed \eqref{profiles:eq:27} then costs $o(s\mathcal M)$, leaving positive expected excess by \eqref{profiles:eq:17}, contrary to Lemma~\ref{fragile}.

Discard centres coinciding with selected members at expected cost at most $rt^{-12\delta}\mathcal M$. For each discarded grouped column $x$, we may also discard the centres on the lists of its members $v$ from the preliminary bipartite graph. Denote the number of selected centres in $F_v$ by $J_v$. These graph restrictions never restore vertices to the graph on which connectivity is being tested. By \eqref{correct:eq:4}, $\mathbb E[J_v^2\mid x\in Q]\le t^{o(1)}$, so under the first bound of \eqref{profiles:eq:28} this costs at most
\begin{equation}
 r\sqrt{D_Q\, t^{o(1)}\mathcal M}=o(\mathcal M),
\label{profiles:eq:29}
\end{equation}
by Cauchy--Schwarz.

For small inputs discard all columns and centres charged separately by \eqref{profiles:eq:22}, discarding whole columns. Lemma~\ref{charges} gives \eqref{profiles:eq:28} including the preceding adjustments. In the grouped case also discard centres from other regions in $F_v$ when $v$ is a selected member. Only shared lists matter, with at most $O(s^2)$ such entries since $D_v$ misses other regions. The expected cost is $O(s^3tbpt^{-12\delta})=o(b)$. Finally abandon any region with $R_D>T_0=t/s^2$, charging edges directly at expected cost at most
\[
 3s\,\mathbb E R_D^2/T_0\le 3s\mu\,t^\tau\mu/T_0=o(s\mu),
\]
since $\mu\le t^{1-4\delta}$. Consider each remaining region separately. Its retained set $X$ meets every list owned outside $X$ in at most $a$ points by \eqref{profiles:eq:22}. Indeed an exempt owner either belongs to a discarded column handled by \eqref{profiles:eq:29} or lies in another region handled by the additional adjustment. Thus $X$ is admissible by Lemma~\ref{regions}.

For large inputs $\mathcal M\ge bt^{1-4\delta-o(1)}$. Starting from the empty deletion, test whole columns on first arrival or independent selection, then centres singly after removing coincident roles. Preserve admissibility, keeping the full selection history regardless of actual deletions. Locally rejected columns meet a list with $Q_*>a$. Locally rejected centres meet a list with $Q_*+J>a$ whose owner remains, covered by \eqref{profiles:eq:22} or \eqref{profiles:eq:29}. By \eqref{profiles:eq:4} and \eqref{profiles:eq:5} the number ever blocked by cuts in each family is at most $t^{o(1)}(tb+|Y|)$ for final deletion $Y$. Check before each trial. Each column has one chance of probability at most $p_0$ or at most $M'$ chances of probability at most $p_0/M'$ for $M'$ sampling steps. Each centre has probability at most $t^{-12\delta}$. Conditional expectation as in Corollary~\ref{blocked} and $\mathbb E|Y|=O(\mathcal M)$ bound the respective cut losses by
\[
 p_0\,t^{o(1)}(tb+\mathcal M)=o(t^{-8\tau}\mathcal M),\qquad
 t^{-12\delta+o(1)}(tb+\mathcal M)=o(\mathcal M).
\]

Indeed $tb/\mathcal M\le t^{4\delta+o(1)}$, so after division by $\mathcal M$ the two bounds are $t^{-1+4\delta+o(1)}$ and $t^{-8\delta+o(1)}$. Apply the column estimate of Lemma~\ref{charges} first, then \eqref{profiles:eq:29} and the centre estimate. This proves \eqref{profiles:eq:28}, with all remaining graphs embedded in $G[Y]$.

Both alternatives are therefore impossible. Apply the diagonal choice above simultaneously for $R\le j$ and thresholds $1/j$ with $j$ tending slowly to infinity. This costs $o(b)$ regions, leaving at least $b/6$.

Finally take a fixed integer $L>\max(1,B_0)$. Almost all regular vertices have $L$ regular vertices within $\epsilon_s=o(1)$. Take maximal disjoint $L$-sets of diameter at most $2\epsilon_s$. Every uncovered typical vertex lies within $\epsilon_s$ of a covered vertex, and each covered vertex accounts for at most $L-1$ such vertices by maximality. Thus there are $m\ge c_Ln$ sets, each with at least $t/2$ common neighbours. Let $h(w)$ count sets completely adjacent to $w$ and put $k=\lceil s/L\rceil$. Convexity and Lemma~\ref{fragile} give
\[
 n\binom{\lfloor c_L t/2\rfloor}{k}
 \le\sum_{w\in U}\binom{h(w)}{k}\le (s-1)\binom{m}{k}.
\]

Using $m\le n$ and bounding the factorial ratio below by $(c_Lt/(3n))^k$ gives $n\ge c'_Lt\,t^{1/k}$. Since $t^{1/k}=g^{L-O_L(1/s)}$, the assertion follows.
\end{proof}

\section{A layered random construction}
Return to the sequence of Section~\ref{sec:profiles}. For the last two sections reset the local parameters by taking
\begin{equation}
 g=t^{1/s}\ge s^{2+\xi},\quad \kappa(G)\ge t+2s,\quad
 \epsilon=\xi/10^5,\quad \sigma=\log_g s\le 1/2-2000\epsilon.
 \label{twos:eq:1}
\end{equation}

The last inequality in \eqref{twos:eq:1} follows from $1/(2+\xi)\le1/2-\xi/6$. For fixed $C$, $(\log g)^C=g^{o(1)}$ and $g^C=t^{o(1)}$. Use the family of regions supplied by Proposition~\ref{structure}, retaining $b$ from \eqref{profiles:eq:5}. We impose $|Y\cap F_v|\le2s$ for every list, which implies the local condition. By Lemma~\ref{local} and \eqref{profiles:eq:5} the number $C(Y)$ of distinct disjoint singletons or pairs ever blocked by cuts up to final deletion $Y$ satisfies
\begin{equation}
 C(Y)\le t^{o(1)}(tb+|Y|).
 \label{twos:eq:2}
\end{equation}

For $A\subseteq U$ the number of ordered adjacencies from regular vertices to $A$ is at most
\begin{equation}
 t|A|+o(nt),
\label{twos:eq:3}
\end{equation}
since $D'_v=N_U(v)$ on regular vertices and $E=o(nt)$.

\begin{lemma}\label{represent}
Put
\[
 A=10^6,\qquad L_*=\lceil10^4 A/\epsilon\rceil,\qquad k_*=\lceil s/L_*\rceil .
\]

In each region there is a graph $J$ on representatives satisfying, for fixed $c>0$,
\begin{equation}
 e(J)\ge cnt,\qquad ct\le d_J(v)\le2t\quad(v\in V(J)),
 \qquad K_{k_*,k_*}\not\subseteq J .
 \label{twos:eq:4}
\end{equation}

Each representative $x$ has a partner $x^*$, the pairs are disjoint and adjacent representatives give completely joined pairs. In the disjoint union of these graphs, for $|F|\le4t$ and $0<\beta\le300$,
\begin{equation}
 |\{x:|N_J(x)\cap F|\ge t/g^\beta\}|\le20s g^\beta .
 \label{twos:eq:5}
\end{equation}

\end{lemma}
\begin{proof}
Take $D=1000L_*^2$ in Proposition~\ref{structure} and write $\omega=o(1)$ for the corresponding distance bound. Choose maximal disjoint regular $L_*$-sets of diameter at most $2\omega$. Each uncovered typical vertex has at least $D-L_*+1$ covered vertices within $\omega$, while each covered vertex accounts for at most $L_*-1$ such uncovered vertices by maximality. Fewer than $n/100$ vertices remain uncovered.

By \eqref{twos:eq:3} and regularity at least $nt/3$ edges join covered vertices. Internal edges cost $O(L_*n)$. Each partially joined pair of sets witnesses a neighbourhood difference within one set at a vertex of the other. The sum of these differences is $O(L_*n\omega t)=o(nt)$, so discarding all partial pairs costs $o(nt)$ edges for fixed $L_*$. Take one representative per set and retain complete joins, giving at least $nt/(4L_*^2)$ edges. A $K_{k_*,k_*}$ would expand to a forbidden $K_{s,s}$. Prune degrees below $t/(10L_*^2)$, losing at most $nt/(10L_*^2)$ edges, and choose partners from the same sets.

If the count $m$ in \eqref{twos:eq:5} exceeds the bound, pad $F$ to $4t$ with zeros. The average incidence is at least $m/(4g^\beta)>5s$. Convexity gives
\[
 4t(8g^\beta)^{-k_*}
 \le 4t\binom{\lfloor m/(4g^\beta)\rfloor}{k_*}\bigg/\binom m{k_*}
 \le k_*-1 ,
\]
impossible since $k_*=\lceil s/L_*\rceil$ and $300/L_*<1$.
\end{proof}

\subsection{Layer sizes and nominal probabilities}
Set
\begin{equation}
 a=1+20\epsilon,\quad p=t^{-1}g^{-a},\quad \mu=np,\qquad r=2s-1 .
 \label{twos:eq:6}
\end{equation}

Independently in each region build a preliminary bipartite graph on representatives of maximum degree $r$ and girth greater than $R=10$. Actual deletion decisions never affect this graph. For a bipartite graph $D$ define
\[
 \mathcal E(D)=e(D)-(s-1)|V(D)|.
\]

We seek positive expected excess after expanding representatives and paying for failed deletions.

In layer $i=0,\ldots,L$ expand each representative to $m_i$ vertices, using $x$ alone or both $x,x^*$. Each selected representative has $h_i$ children in the previous layer and may serve at most $b_i$ parents in the next. To give expanded degree at most $2s-m_i$ require for $1\le i<L$
\[
 m_{i-1} h_i+m_{i+1} b_i=2s-m_i .
\]

We take $m_{l+1}=m_{l+2}=1$ and $m_i=2$ at every other layer. Put
\[
 h_-=\lceil .27s\rceil,\qquad h_+=\lceil(.5+\epsilon)s\rceil .
\]

Set $h_0=0$, $h_i=h_-$ for $1\le i\le l$, $b_i=s-1-h_-$ for $0\le i<l$, and $b_l=2s-2-2h_-$. For $l+1,l+2,l+3$ take $h_i$ nearest to $.46s$ among integers, odd integers and even integers respectively, rounding ties down. Set
\[
 b_{l+1}=2s-1-2h_{l+1},\quad
 b_{l+2}=(2s-1-h_{l+2})/2,\quad
 b_{l+3}=(2s-2-h_{l+3})/2 .
\]

Thereafter take $h_i=h_+$ and $b_i=s-1-h_+$ including at $L$. At layers $l,l+1,l+2,l+3$ the four degree expressions are respectively
\[
 2h_-+b_l,\quad 2h_{l+1}+b_{l+1},\quad
 h_{l+2}+2b_{l+2},\quad h_{l+3}+2b_{l+3}.
\]
They equal $2s-2,2s-1,2s-1,2s-2$ in that order. The parity choices ensure integral capacities. At all other internal layers $2(h_i+b_i)=2s-2$, and the endpoints satisfy the corresponding upper bounds. In every layer $h_i+b_i\le r$. Define
\begin{equation}
 c_i/c_{i-1}=b_{i-1}/h_i,\qquad c_{l+4}=1 .
 \label{twos:eq:7}
\end{equation}

Proceed in both directions from $l+4$ until first reaching $c_i\le g^{-1/2}$, thereby determining $0,L$. The first four backward factors tend to
\[
 \frac{.5+\epsilon}{.77},\qquad\frac{.46}{.77},\qquad
 \frac{.46}{1.08},\qquad\frac{.46}{1.46},
\]
then equal $h_-/(s-1-h_-)$. Forward factors equal $(s-1-h_+)/h_+$. All lie a fixed distance from zero and one, with $c_{l+2}>.3$. Thus by \eqref{twos:eq:1}
\begin{equation}
 L=O(\log g),\qquad c g^{-1/2}\le c_i\le1,\quad
 \sum_i c_i=O(1),\quad s(c_0+c_L)=o(1).
 \label{twos:eq:8}
\end{equation}

Positive constants $c,C$ may change between occurrences.

We can partition $V(J)$ into layers $V_0,\ldots,V_L$ such that for every vertex $v$ and every index $i$,
\[
 |N_J(v)\cap V_i|=(1\pm t^{-1/5})d_J(v)/(L+1).
\]
Assign vertices independently and uniformly to layers. For a fixed vertex the probability that some layer violates this estimate is at most
\[
 2(L+1)\exp\bigl(-ct^{3/5}/(3(L+1))\bigr)\le e^{-t^{1/2}}.
\] Indeed, for a binomial variable $X$ of mean $m$, independence gives $\mathbb E e^{zX}\le\exp(m(e^z-1))$. Taking $z=\log(1\pm u)$ in the two exponential tail estimates gives $\Pr(|X-m|\ge um)\le2e^{-mu^2/3}$ for $0<u<1$, since $(1\pm u)\log(1\pm u)\mp u\ge u^2/3$ on this interval. Each event shares variables with at most $16t^2$ others. With $x=1/(16t^2+1)$ the bound is below $x(1-x)^{16t^2}$. Conditional on avoiding any other events the probability is at most $x$ by induction on their number. First condition on nonneighbours. The chain rule and induction bound the conditional probability of avoiding all the neighbouring events from below by $(1-x)^{16t^2}$. Thus simultaneous avoidance has positive probability.

Put $\pi_v=pc_id_J(v)/t$ for $v\in V_i$. For $i>0$ put $A_v=N_J(v)\cap V_{i-1}$ and $q_v=|A_v|$. Summing layer degrees gives
\begin{equation}
 \begin{gathered}
 cp c_i\le\pi_v\le 2p c_i,\qquad q_v\ge ct/\log g,\qquad
 \sum_{v\in V_i}\pi_v=(1\pm t^{-1/5})c_i\mu_*,\\
 \mu_*=\frac{2pe(J)}{(L+1)t}\asymp\frac{\mu}{L+1}.
 \end{gathered}\label{twos:eq:9}
\end{equation}

By Proposition~\ref{structure}, $\mu_*/g^B\to\infty$ for each fixed $B$. Replacing $q_v$ by $d_J(v)/(L+1)$ and counting next-layer neighbours of $x\in V_{i-1}$ using \eqref{twos:eq:7} gives
\begin{equation}
 \sum_{v:x\in A_v}\frac{\pi_v h_i}{b_{i-1}q_v\pi_x}=1\pm 4t^{-1/5} .\label{twos:eq:10}
\end{equation}

\subsection{Candidate edges}
Let $\mathscr F_i$ record all preliminary trials through layer $i$, trivial for negative indices, and $Q_i$ be the selected representatives there. Layer zero uses independent probabilities $\lambda_v=\pi_v$. For $i\ge1$ put $k=h_i$, $b'=b_{i-1}$. Given $\mathscr F_{i-2}$ we may compute
\begin{equation}
 \alpha_x=p/\pi_x,\qquad
 m_v=\sum_{x\in A_v}\alpha_x\lambda_x,\qquad
 m_v^*=p q_v,\qquad
 \theta_v=\min(1,m_v/m_v^*).
 \label{twos:eq:11}
\end{equation}

Here $1/2\le\alpha_x\le C/c_{i-1}$ and $cg^{-a}/\log g\le m_v^*\le2g^{-a}$. Use only rows with $g^{-\epsilon}m_v^*\le m_v\le2m_v^*$. When $J_v=A_v\cap Q_{i-1}$ has exactly $k$ children pairwise at distance greater than $R$ in the preliminary graph (infinite across components), make it a candidate hyperedge labelled $v$ with weights
\begin{equation}
 w(v)=W_v/b',\qquad
 W_v=\pi_v\theta_v\frac{k!}{m_v^k}\prod_{x\in J_v}\alpha_x .
 \label{twos:eq:12}
\end{equation}

Otherwise set $J_v=\varnothing$ and both weights zero. At layer zero use $W_v=\pi_v$ and empty child sets. Different labels may give identical edges. Put
\begin{equation}
 u_i=\log_g(1/c_{i-1}),\quad
 \nu_i=\begin{cases}
 1/2+5\epsilon & i\le l,\\
 1/2+5\epsilon-u_i & i>l .
 \end{cases}\label{twos:eq:13}
\end{equation}

Then $0\le u_i\le1/2+o(1)$ and $\nu_i\ge4\epsilon$. By \eqref{twos:eq:1}, \eqref{twos:eq:8}, \eqref{twos:eq:9} and \eqref{twos:eq:11},
\begin{equation}
 \begin{aligned}
 W_v&\le t^{-1}g^{(a+\sigma+u_i+2\epsilon)k},\\
 (a+\sigma+u_i+3\epsilon+\nu_i)k&\le (1-300\epsilon)s .
 \end{aligned}\label{twos:eq:14}
\end{equation}

Use $k!\le(2s)^k$ for the first bound. For the second, up to $l$ use $k\le.28s$ and coefficient at most $2.51$. Thereafter $u_i$ cancels and the coefficient is at most $2-1972\epsilon$ with $k\le(.5+2\epsilon)s$.

Fix
\begin{equation}
 \begin{gathered}
 \delta=g^{-1000},\quad N=\lceil g^{20}\rceil,\quad B_0=\lceil g^{10}\rceil,\quad
 \eta=g^{-2},\quad \varrho=g^{-200},\\
 \tau_0=g^{-A},\quad d_0=\lceil\epsilon s/A\rceil,\quad
 J_0=\left\lceil \nu_i(\log g)/\delta\right\rceil,\qquad
 \chi_i=e^{-J_0\delta}\le g^{-\nu_i}.
 \end{gathered}\label{twos:eq:15}
\end{equation}

The weighted codegree of $I$ is the sum of weights of edges containing $I$. Starting with $w$, simultaneously delete all edges containing a $d_0$-set of codegree above $t^{-100\epsilon}g^{-\nu_i k}$. Then for $d=d_0-1,\ldots,2$ do the same with threshold $\tau_0^{d-1}$ for $d$-sets. Finally delete all edges through a point of weighted degree above $1+\eta$. Divide surviving weights by $1+\eta$ to obtain $\bar w(v)$, zero on deleted edges. Set
\begin{equation}
 \lambda_v=(1-\chi_i)b'\bar w(v).
 \label{twos:eq:16}
\end{equation}

Thus $\lambda_v\le W_v$ and $\max\lambda_v\le t^{-200\epsilon}$ by \eqref{twos:eq:14}.

\begin{lemma}\label{rounds}
Conditional on $\mathscr F_{i-1}$ one can select $Q_i$ and join each selected label to all its children, using each child at most $b'$ times and preserving girth greater than $R$. For any set $S$ of at most $N$ distinct candidate labels the joint selection probability is at most $(1+g^{-300})\prod_{v\in S}\lambda_v$. If their edges are disjoint and all distinct children are initially pairwise farther than $R$ apart, the probability of joint selection with final pairwise distances greater than $R$ among these labels is at least $(1-g^{-300})\prod_{v\in S}\lambda_v$. Each label has at most $b'J_0$ trials with decisions made immediately and conditional trial probability at most $t^{-100\epsilon}/(b'J_0)$.
\end{lemma}
\begin{proof}
Run $b'$ independent matching rounds starting from the same cleaned weights, retaining the preliminary graph across rounds. In each round take steps $0\le j<J_0$. Put $\tau_j=e^{2j\delta}\tau_0\le g^{-A+2}$ and maintain codegrees
\begin{equation}
 d_j(I)\le\tau_j^{|I|-1}\qquad(1\le |I|\le d_0).
 \label{twos:eq:17}
\end{equation}

For each current edge of weight $w_e$, generate an independent mark with probability $1-e^{-\delta w_e}$. Expose the marks one at a time in a fixed order. Accept a marked edge into the matching if disjoint from all earlier marks in this step. Immediately add its centre and star if new and creating no cycle of length at most $R$. The choice of stars does not affect the matching or the probabilities of any unexposed marks. In particular, neither a cycle test nor a subsequent failed deletion changes the distribution of the remaining marks. Independently mark each point with probability $1-e^{-\delta(1-d_j(x))}$. Keep only points untouched by marks of either kind and edges on them. Multiply weights by $e^{(k-1)\delta}$, obtaining codegrees $D'(I)$. Delete edges containing any $I$ with $1\le|I|<d_0$ and $D'(I)>(1+\delta^2)\tau_{j+1}^{|I|-1}$, then divide weights by $1+\delta^2$. At size $d_0$ even full amplification gives at most
\[
 e^{(k-1)J_0\delta}t^{-100\epsilon}g^{-\nu_i k}
 \le 2t^{-100\epsilon}\le \tau_0^{d_0-1},
\]
proving \eqref{twos:eq:17}. Each round uses each child at most once. By \eqref{twos:eq:14} each trial probability is at most
\begin{equation}
 \delta e^{(k-1)J_0\delta}\max_v w(v)\le 2\delta t^{-300\epsilon} ,
\label{twos:eq:18}
\end{equation}
which suffices since $b'J_0\delta=t^{o(1)}$.

The one-step probability of survival of a current set $I$ is
\begin{equation}
 \exp\left(-\delta |I|+\delta\sum_e (|e\cap I|-1)_+w_e\right),
 \quad
 0\le\sum_e (|e\cap I|-1)_+w_e\le\binom{|I|}2\tau_j ,
\label{twos:eq:19}
\end{equation}
by multiplying no-mark probabilities and counting repetitions by pairs. Assign each specified edge a round and a step $j_v$. Intersecting edges in one round cannot both be accepted. Otherwise current required marks and survival of all later required vertices in the same round use disjoint variables. Missing edges give probability zero. The sum of waiting vertex counts over steps is $k\sum_v j_v$ in each round, so \eqref{twos:eq:19} cancels the weight amplification up to the bound
\[
 \exp\bigl(b'J_0\delta(kN)^2\tau_{J_0}\bigr)
 \prod_{v\in S}\left(\delta e^{-j_v\delta}\bar w(v)\right).
\]

The prefactor is $1+o(\delta)$ by \eqref{twos:eq:15}, since $b',k=O(\sqrt g)$, $J_0\delta=O(\log g)$ and $\tau_{J_0}\le g^{-A+2}$. Sum over assignments using
\[
 \sum_{j=0}^{J_0-1}\delta e^{-j\delta}
 =\frac{\delta}{1-e^{-\delta}}(1-\chi_i)
 \le (1+2\delta)(1-\chi_i)
\]
and $N\delta=o(g^{-300})$ to obtain the upper bound.

For the lower bound the result is immediate if any target weight is zero. Assume positive weights and fix an assignment. Force each assigned mark and prohibit all other marks touching that edge at its step and all marks touching it earlier in that round. In other rounds prohibit only its own mark. These requirements are consistent by disjointness. Keep all other conditional trials unchanged. Count premature deletion of a waiting edge as failure.

For a waiting edge $e$ and $\varnothing\ne I\subseteq e$, $d'=|I|<d_0$, put $\tau=\tau_j$. Let $U$ contain the vertices of all currently required and waiting edges in the round and of the at most $N$ individually prohibited edges, retaining only current points. Then $|U|\le2kN$. For an upper bound on expected survival suppress all marks touching $U$, including required marks. Edges containing $I$ and meeting $U\setminus I$ have weight at most $2kN\tau^{d'}$. For others divide the joint survival probability with $U$ by that of $U$ in \eqref{twos:eq:19}. For an edge $f$ in the latter class, $|U\cup f|-|U|=k-d'$. The ratio in \eqref{twos:eq:19} is therefore at most $\exp(-(k-d')\delta+9\delta k^2N^2\tau)$. After amplification,
\[
 \mathbb E D'(I)\le
 e^{(d'-1)\delta+9\delta k^2N^2\tau}\tau^{d'-1}
 +4kN\tau^{d'}\le(1+\delta^2/2)\tau_{j+1}^{d'-1}.
\]

A still random mark $a'$ of probability $p_{a'}$ on $F_{a'}$ misses $I$ and has influence at most
\[
 B_{a'}=2\sum_{x\in F_{a'}}d_j(I\cup\{x\})\le 2k\tau^{d'}.
\]

Since mark probabilities at each point sum to at most $\delta$,
\[
 \sum_{a'}p_{a'}B_{a'}^2\le
 4k\delta\tau^{d'}\sum_{x\notin I}d_j(I\cup\{x\})
 \le 4k^2\delta\tau^{2d'-1}.
\]

Expose independent marks successively. The conditional expectation differences are bounded by $B_{a'}$ with conditional variance at most $p_{a'}B_{a'}^2$. For $B_*=\max B_{a'}$ and $V=\sum p_{a'}B_{a'}^2$ the upper tail at $u$ is at most $\exp(-u^2/(4(V+B_*u)))$: use $y=u/(2(V+B_*u))$, $e^x\le1+x+x^2$ for $|x|\le1$ and iterate conditional expectations before applying Markov's inequality. Zero influences are trivial. With $u=\delta^2\tau^{d'-1}/2$ the pruning probability is at most
\[
 \exp\left(-\frac{\delta^3}{100 k^2\tau}\right)\le\exp(-g^{10^4}),
\]
which remains $o(\delta)$ after multiplication by $2^kNb'J_0$ since $k\le2\sqrt g$.

Temporarily include all specified stars in the old graph. The distance assumptions prevent short cycles and short paths between specified centres. Add other accepted stars as usual without duplicating specified stars. Maximum degree is at most $r+1$. For any new forbidden cycle through a specified centre or short path between specified centres, the last added nonspecified centre must have two children already within distance $R$ of specified centres, by following the two remaining segments. This neighbourhood is known before each trial and grows monotonically to size at most $N(2s+2)^{R+1}$. Once a pair appears the remaining trial weights containing it sum to at most $\tau_j$. Thus the sum of conditional danger probabilities per step is at most
\[
 \delta\bigl(N(2s+2)^{R+1}\bigr)^2\tau_j,
\]
and summation over all steps and rounds gives $o(\delta)$. To justify the union bound with a growing neighbourhood, sum the predictable conditional probabilities of dangerous marks in trial order. On each history charge a pair only from its first appearance in the neighbourhood. All subsequent edges containing this pair in the same step have total weight at most $\tau_j$, and the number of pairs is at most the square of the final neighbourhood size. Taking expectations preserves the displayed bound. In the absence of failure all specified stars can therefore be added.

On each successful forced history multiply its probability by the original conditional probabilities of forced outcomes. Each designated edge has current weight
\[
 \bar w(v)e^{(k-1)j_v\delta}(1+\delta^2)^{-j_v},
\]
and marking probability at least this weight times $\delta e^{-\delta}$. Prohibitions touching the edge cost a factor at least $e^{-k\delta}$ per step by the unit total rate at each vertex. Overlapping prohibitions only improve this bound. Other rounds cost at least $\exp(-2Nb'J_0\delta t^{-300\epsilon})$ by \eqref{twos:eq:18}. Including failures gives a lower bound
\[
 (1-\delta^{1/2})\prod_{v\in S}\left(\delta e^{-j_v\delta}\bar w(v)\right),
\]
since $N((k+1)\delta+J_0\delta^2)=o(\delta^{1/2})$. Assignments are disjoint because each designated edge is marked exactly once. Sum using $\sum_{j<J_0}\delta e^{-j\delta}\ge1-\chi_i$, \eqref{twos:eq:16} and $\delta^{1/2}=g^{-500}$.
\end{proof}
\section{Completion of the upper-bound proof}\label{sec:finish}
Retain the notation of the preceding section. Combine equal layers in any collection of independent regions and use the joint history. By Lemma~\ref{rounds}, for $|S|\le N$,
\begin{equation}
 \Pr(S\subseteq Q_i\mid\mathscr F_{i-1})\le
 (1+\varrho)\prod_{v\in S}\lambda_v .
 \label{twos:eq:20}
\end{equation}

For disjoint specified child sets with all children pairwise farther than $R$ apart, joint selection with pairwise distances above $R$ has probability at least $(1-\varrho)\prod_{v\in S}\lambda_v$. Both assertions include layer zero, since $(1\pm g^{-300})^N$ lies between $1-\varrho$ and $1+\varrho$.

\subsection{The loss from screening}
Condition on $\mathscr F_{i-2}$. To bound a product of $W_v$ from usable rows, expose ordered child positions and ignore extra hits and distance restrictions for an upper bound. Division by $k!$ cancels the factorial in \eqref{twos:eq:12}. For distinct children \eqref{twos:eq:20} gives one factor $1+\varrho$, a factor $\pi_v\theta_v$ per row and per position the normalized weight
\begin{equation}
 \frac{\alpha_x\lambda_x}{m_v},\qquad x\in A_v.
 \label{twos:eq:21}
\end{equation}

Only after bounding the probability do we relax distinctness in summation. If $d$ distinct specified children $I$ already have their $\lambda_x$ counted, summing remaining fresh positions gives per row at most
\begin{equation}
 \pi_v\theta_v\frac{(k)_d}{m_v^d}
 \prod_{x\in I}\alpha_x\ \mathbf 1_{I\subseteq A_v}
 \le \pi_v(k)_d
 \left(\frac{C g^{a+\epsilon}\log g}{c_{i-1}}\right)^d \mathbf 1_{I\subseteq A_v} .
 \label{twos:eq:22}
\end{equation}

For $d=1$ and weight $w(v)$ the bound before relaxation is at most $\pi_vk/(b'q_v\pi_x)$ since $\theta_v/m_v\le1/(pq_v)$. Its sum over incident $v$ is at most $1+4t^{-1/5}$ by \eqref{twos:eq:10}. Thus
\begin{equation}
 \mathbb E[\lambda_v\mid\mathscr F_{i-2}]
 \le\mathbb E[W_v\mid\mathscr F_{i-2}]\le(1+\varrho)\pi_v .
 \label{twos:eq:23}
\end{equation}

\begin{lemma}\label{lem:disjoint-products}
For $S\subseteq V_i$ with $h_i|S|\le N$, let $\mathcal D(S)$ denote the event that the sets $J_v$, $v\in S$, are pairwise disjoint. Then
\[
 \mathbb E\left[\mathbf 1_{\mathcal D(S)}\prod_{v\in S}W_v
          \,\middle|\,\mathscr F_{i-2}\right]
 \le (1+\varrho)\prod_{v\in S}\pi_v .
\]
The same bound holds with any of the factors $W_v$ replaced by $\lambda_v$.
\end{lemma}
\begin{proof}
In layer zero the assertion is deterministic. In later layers all child positions in a contributing configuration are distinct. Apply \eqref{twos:eq:20} once to their union. After relaxing distinctness each position contributes a sum of one by \eqref{twos:eq:21}. Finally $\theta_v\le1$ and $\lambda_v\le W_v$.
\end{proof}

\begin{lemma}\label{screen}
For $v\in V_i$ with $i\ge1$,
\begin{equation}
 \mathbb E(W_v-b'\bar w(v))\le 3\eta\pi_v .
 \label{twos:eq:24}
\end{equation}

\end{lemma}
\begin{proof}
For $u$ ranging over the same layer, including $v$, consider
\[
 T_d=\mathbb E\left[W_v\sum_{u:\,|J_v\cap J_u|=d} w(u)\right],
 \qquad 2\le d\le k .
\]

Given $\mathscr F_{i-2}$ count the intersection $I$ once and use \eqref{twos:eq:22} for both rows. The conditional contribution per $u$ is at most
\[
 (1+\varrho)\pi_v\pi_u(k)_d^2
 \left(\frac{C g^{a+\epsilon}\log g}{c_{i-1}}\right)^{2d}
 \sum_{\substack{I\subseteq A_v\cap A_u\\|I|=d}}
 \mathbf 1_{\mathcal D(I)}\prod_{x\in I}\lambda_x .
\]

Here $\mathcal D(I)$ requires the child sets of the members of $I$ to be disjoint. This is known and necessary by the distance rule. For $u=v,d=k$ the two permutation factors are exactly $(k!)^2$. Averaging again, Lemma~\ref{lem:disjoint-products} bounds each summand by $(1+\varrho)\prod_{x\in I}\pi_x$.

Put $Y_u=|A_v\cap A_u|$. By \eqref{twos:eq:4},
\[
 \sum_u Y_u\le4t^2,\qquad
 \sum_u\binom{Y_u}{k_*}\le(k_*-1)\binom{2t}{k_*}.
\]

For $Y_u\ge2k_*$ use $Y_u^{k_*}\le2^{k_*}k_*!\binom{Y_u}{k_*}$, otherwise use $(2k_*)^{k_*-1}Y_u$. Hence $\sum_uY_u^{k_*}\le C^{k_*}t^{k_*}$. For $2\le d\le k_*$ put $\theta=(d-1)/(k_*-1)$. H\"older's inequality gives
\[
 \sum_uY_u^d\le \left(\sum_uY_u\right)^{1-\theta}
                   \left(\sum_uY_u^{k_*}\right)^\theta
 \le C^d t^{d+1-\theta}.
\]
For $d>k_*$ use $Y_u\le2t$ to bound $Y_u^{d-k_*}$ and sum the remaining powers. Together these estimates give
\[
 \sum_u Y_u^d\le C^d t^{d+1}g^{-\min\{s,(L_*/2)(d-1)\}} ,
\]
since $s/(k_*-1)\ge L_*/2$. Using $\binom{Y_u}d\le Y_u^d/d!$, $\pi_x\le2pc_{i-1}$ and $\pi_u\le2p$ gives
\begin{equation}
 T_d/\pi_v\le
 \frac{(k)_d^2}{d!} g^{(a+u_i+3\epsilon)d-\min\{s,(L_*/2)(d-1)\}} .
 \label{twos:eq:25}
\end{equation}

For $d\ge s/(2L_*)$ use $(k)_d^2/d!\le(C_{L_*}s)^d$ by $d!\ge(d/e)^d$, absorbing constants and logarithms in the slack from $2\epsilon$ to $3\epsilon$ in \eqref{twos:eq:25}. Otherwise use $(2s)^{2d}$.

Deletion at the first threshold requires total weight above $t^{-100\epsilon}g^{-\nu_i k}$ overlapping $J_v$ in at least $d_0$ places. Since $d_0\ge3s/L_*$ the minimum in \eqref{twos:eq:25} equals $s$ there. By \eqref{twos:eq:14} the expected loss relative to $\pi_v$ is at most
\[
 t^{100\epsilon}g^{\nu_i k}\sum_{d=d_0}^k T_d/\pi_v
 \le k t^{100\epsilon-1}g^{(a+\sigma+u_i+3\epsilon+\nu_i)k}
 \le k t^{-200\epsilon}
\]

For later deletion through $I\subseteq J_v$ of size $2\le d<d_0$, weight also meeting $J_v\setminus I$ is at most $k\tau_0^d$ by prior screening, including the cutoff since $t^{-100\epsilon}g^{-\nu_i k}\le\tau_0^{d_0-1}$. Thus exact overlap carries at least $\tau_0^{d-1}/2$. The relative loss is at most $2g^{A(d-1)}T_d/\pi_v$. When the minimum in \eqref{twos:eq:25} equals $s$, use $A(d-1)\le\epsilon s$ and \eqref{twos:eq:14} to get at most $2t^{-200\epsilon}$. Otherwise the crude factorial bound gives at most $g^{-100(d-1)}$ since $L_*/2>A+110$. Summed losses are $o(\eta)\pi_v$.

If a child $x\in J_v$ has remaining degree above $1+\eta$, list $B_0$ successive edges through $x$ otherwise disjoint from $J_v$ and each other. Each choice excludes weight at most $k(B_0+1)\tau_0=o(\eta)$ by pair screening. The sum of products is at least $(1+\eta/2)^{B_0}$. Multiplied by $W_v$ and summed over $x$, its expectation is at most
\[
 (1+\varrho)\pi_v k(1+4t^{-1/5})^{B_0},
\]
by designating one position of $v$ and using the singleton estimate after \eqref{twos:eq:22} for each new edge, since $(B_0+1)k<N$. Division gives $o(\eta)\pi_v$ as $B_0\eta\ge g^8$. Final rescaling costs at most $\eta(1+\varrho)\pi_v$ by \eqref{twos:eq:23}.
\end{proof}

\subsection{Weights on a fixed list}
For any fixed $|F|\le4t$ and $0\le\zeta_v\le g$ put
\[
 \Lambda_i(F)=\sum_{v\in F\cap V_i}\zeta_v\lambda_v,\qquad
 \Lambda_i^*(F)=\sum_{v\in F\cap V_i}\zeta_v\pi_v .
\]

For $i\ge1$ define
\[
 T_i(F)=\{x\in V_{i-1}:|N_J(x)\cap F\cap V_i|\ge t/g^{200}\},\qquad
 \mathcal B_i(F)=\{Q_{i-1}\cap T_i(F)\ne\varnothing\}.
\]

Let $\mathcal B_0(F)$ be empty. Call $x$ strong for $F$ if $|N_J(x)\cap F|\ge t/g^\epsilon$. By \eqref{twos:eq:5} there are at most $20sg^\epsilon$ strong vertices and $|T_i(F)|\le20sg^{200}$.

\begin{lemma}\label{list}
For $i\ge1$,
\begin{equation}
 \begin{aligned}
 \Pr(\mathcal B_i(F)\mid\mathscr F_{i-2})&\le t^{-100\epsilon},\\
 \Pr(\mathcal B_i(F)\mid\mathscr F_{i-3})&\le t^{-1+o(1)},\\
 \mathbb E[W_v\mathbf 1_{\mathcal B_i(F)}\mid\mathscr F_{i-2}]
 &\le t^{-100\epsilon}\pi_v\qquad(v\in V_i).
 \end{aligned}\label{twos:eq:26}
\end{equation}

Conditional on $\mathscr F_{i-2}$, except with probability at most $t^{-100}$, both implications below hold. If $\mathcal B_i(F)$ fails then
\begin{equation}
 \begin{aligned}
 \Lambda_i(F)&\le(1+\eta)\Lambda_i^*(F)+\eta g^{-a},\\
 U(x):=\sum_{v\in F\cap V_i:\,x\in J_v}\zeta_v\lambda_v
 &\le g^{-100}\quad\text{for all }x.
 \end{aligned}\label{twos:eq:27}
\end{equation}

If all coefficients are one and $Q_{i-1}$ contains no strong vertex then
\begin{equation}
 \Lambda_i(F)\le s g^{-\epsilon/2}.
 \label{twos:eq:28}
\end{equation}

\end{lemma}
\begin{proof}
Use \eqref{twos:eq:20} with $\lambda_x\le t^{-200\epsilon}$ for the first bound of \eqref{twos:eq:26}, and \eqref{twos:eq:23} one layer earlier for the second, using independence at layer zero. For the third expand by \eqref{twos:eq:21}. A designated selected $x\in T_i(F)$ outside the child set costs $\lambda_x$ and a child costs at most $Ckg^{a+\epsilon}(\log g)\lambda_x/c_{i-1}$ over all positions. Summing gives the claim as $g^{O(1)}=t^{o(1)}$.

Two distinct children carry joint weight at most $gb'\tau_0\le g^{-A+2}$ by \eqref{twos:eq:16}. Take $u=g^{-100}$ outside $T_i(F)$, or $u=sg^{-2\epsilon/3}$ for nonstrong vertices with unit coefficients. If $U(x)>u$, successive choices of $B_0$ edges through $x$ otherwise disjoint have available weight at least
\[
 u-k B_0 g^{-A+2}\ge u/2 ,
\]
per choice. Thus their product sum is at least $(u/2)^{B_0}$. Conditional expectation is at most
\[
 (1+\varrho)
 \left(\sum_{\substack{v\in F\cap V_i\\ x\in A_v}}
 \zeta_v\frac{\pi_v h_i}{q_v\pi_x}\right)^{B_0},
\]
by \eqref{twos:eq:21} and the singleton estimate after \eqref{twos:eq:22}, counting $\lambda_x\le1$ once. The parenthesis is at most $Cgs(\log g)g^{-200}$ or $Cs(\log g)g^{-\epsilon}$ respectively by \eqref{twos:eq:9} and bounded consecutive ratios, hence at most $u/4$. Failure costs at most $2^{1-B_0}$ per vertex, negligible even over $8t^2$ possibilities since $\log t\le\sqrt g\log g$.

Let $\Lambda_i^0$ count only rows with children avoiding $T_i(F)$. If
\[
 \Lambda_i^0>(1+\eta)\Lambda_i^*(F)+\eta g^{-a}
\]
and the first singleton bound holds, select $B_0$ disjoint edges, losing at most $kB_0g^{-100}=o(\eta g^{-a})$ per choice, leaving at least
\[
 (1+\eta)\Lambda_i^*(F)+(\eta/2)g^{-a}.
\]

The expected product sum is at most $(1+\varrho)(\Lambda_i^*(F))^{B_0}$ by \eqref{twos:eq:21}, so failure costs at most $2e^{-B_0\eta/2}=o(t^{-100})$. Outside $\mathcal B_i(F)$ this proves \eqref{twos:eq:27}. Finally by \eqref{twos:eq:20} the probability of selecting at least $M_0=\lceil2/\epsilon\rceil$ vertices of $T_i(F)$ is at most
\[
 (1+\varrho)(20s g^{200} t^{-200\epsilon})^{M_0}=o(t^{-100}).
\]

With no strong selection and unit coefficients the second singleton bound gives
\[
 \Lambda_i(F)\le \Lambda_i^0+M_0s g^{-2\epsilon/3}
 \le O(g^{-a})+M_0s g^{-2\epsilon/3}\le s g^{-\epsilon/2}
\]
as required.
\end{proof}
Layer zero satisfies the corresponding deterministic bounds. Applying \eqref{twos:eq:26} row by row on $\mathcal B_i(F)$, using $\Lambda_i\le4gt$ on the exceptional histories and \eqref{twos:eq:27} elsewhere, yields
\begin{equation}
 \mathbb E(\Lambda_i(F)-\Lambda_i^*(F))_+
 \le\eta(\Lambda_i^*(F)+g^{-a})+t^{-100\epsilon}\Lambda_i^*(F)+4g t^{-99}.
 \label{twos:eq:29}
\end{equation}

\subsection{Expected excess after expanding the representatives}
In one region let $D_0$ be the preliminary graph and expand each selected representative into its $m_i$ vertices and each edge into all $m_im_{i-1}$ edges, obtaining $D$. Layer parity makes it bipartite, and Lemma~\ref{represent} embeds it in $G$.
\begin{lemma}\label{retention}
For $v\in V_i$ with $i\ge1$,
\begin{equation}
 \pi_v-\mathbb E\lambda_v
 \le (1+2g^{-\epsilon})\pi_v\mathbb E(1-m_v/m_v^*)_+
       +\pi_v\big(O(g^{-a})+\chi_i\big).
 \label{twos:eq:30}
\end{equation}

Moreover, in each region,
\begin{equation}
 \mathbb E\mathcal E(D)\ge\mu_*/10,\quad
 \mathbb E|V(D)|=O(\mu_*),\quad
 \mathbb E|V(D)|^2\le g^2\mu_*^2 .
 \label{twos:eq:31}
\end{equation}

\end{lemma}
\begin{proof}
Use $F=A_v$ and $\zeta_x=\alpha_x\le g$ in the previous layer. Then $\Lambda_{i-1}=m_v$ and $\Lambda_{i-1}^*=m_v^*$, so \eqref{twos:eq:29} gives
\[
 \mathbb E(m_v-m_v^*)_+\le O(g^{-2}\log g)m_v^* .
\]

Thus $m_v>2m_v^*$ costs probability $O(g^{-2}\log g)$. Given $\mathscr F_{i-2}$ consider usable rows and, for $i\ge2$, require the second bound of \eqref{twos:eq:27} on this previous list. It is already determined and fails with unconditional probability at most $t^{-100\epsilon}+t^{-100}$ by \eqref{twos:eq:26} and \eqref{twos:eq:27}.

Draw $k$ independent labels using \eqref{twos:eq:21}. A pair coincides with probability at most $\max_x\alpha_x\lambda_x/m_v\le t^{-100\epsilon}$. For $i\ge2$ if two positive-weight labels have children within distance $R$ of one another, after fixing the first the second must have a child in a set of size at most $h_{i-1}(2s+1)^{R+1}$. By \eqref{twos:eq:27} this costs at most
\[
 \frac{h_{i-1}(2s+1)^{R+1}g^{-100}}{m_v}\le g^{-90}.
\]

Thus the remaining ordered weight is at least $1-g^{-80}$ by a union bound. Each individual child set already satisfies the distance condition. At $i=1$ only repetitions matter.

Use the lower bound following \eqref{twos:eq:20} in layer $i-1$ for each retained configuration. By \eqref{twos:eq:20} the probability of additional hits together with it is at most
\[
 (1+\varrho)\left(\sum_{y\in A_v}\lambda_y\right)
 \prod_{x\text{ in the configuration}}\lambda_x ,
\]
where $\sum_{y\in A_v}\lambda_y\le2m_v\le8g^{-a}$. Exact unordered events are disjoint and division by $k!$ cancels \eqref{twos:eq:12}. Thus on these histories
\[
 \mathbb E[W_v\mid\mathscr F_{i-2}]\ge (1-O(g^{-a}))\pi_v\theta_v
\]

For $m_v<g^{-\epsilon}m_v^*$ use $1\le(1+2g^{-\epsilon})(1-m_v/m_v^*)_+$, otherwise on usable rows $1-\theta_v=(1-m_v/m_v^*)_+$. Combining the exceptional probabilities with Lemma~\ref{screen} and \eqref{twos:eq:16} gives \eqref{twos:eq:30}.

Put
\[
 \Delta_i=\frac{\sum_{v\in V_i}(\pi_v-\mathbb E\lambda_v)_+}{c_i\mu_*}.
\]

Then $\Delta_0=0$. Subtracting positive and negative parts and using \eqref{twos:eq:29} gives
\[
 \mathbb E(1-m_v/m_v^*)_+
 \le O(g^{-2}\log g)+\sum_{x\in A_v}\frac{(\pi_x-\mathbb E\lambda_x)_+}{q_v\pi_x}.
\]

Sum \eqref{twos:eq:30} over $v$ after taking positive parts. By \eqref{twos:eq:10} the summed coefficient of each deficit is $(1\pm4t^{-1/5})c_i/c_{i-1}$ before normalization, hence
\[
 \Delta_i\le(1+3g^{-\epsilon})\Delta_{i-1}+O(g^{-a}+\chi_i).
\]

Total amplification is at most $(1+3g^{-\epsilon})^L=1+o(1)$. For $1\le j\le i$, $c_i\chi_j\le Cg^{-1/2-5\epsilon}$ by \eqref{twos:eq:13} and \eqref{twos:eq:15}, using $c_i\le Cc_{j-1}$ after the growth phase. Thus
\[
 \sum_{i=0}^L c_i\Delta_i
 \le O\big((\log g)^2(g^{-a}+g^{-1/2-5\epsilon})\big)=o(1/s),
\]
by \eqref{twos:eq:1}. Now \eqref{twos:eq:9}, \eqref{twos:eq:20} with its singleton lower bound, and \eqref{twos:eq:23} give
\[
 \sum_i\left|\mathbb E|Q_i|-c_i\mu_*\right|=o(\mu_*/s).
\]

Put $A_i=m_{i-1}h_i$, $B_i=m_{i+1}b_i$, with $A_0=B_L=0$. By \eqref{twos:eq:7}, $c_im_iA_i=c_{i-1}m_{i-1}B_{i-1}$ for $i>0$, so
\[
 2\sum_i c_i m_i A_i=\sum_i c_i m_i(A_i+B_i).
\]

Each layer contributes $m_iA_i|Q_i|$ downward edges. The internal degree identities give
\[
 \begin{aligned}
 \mathbb E\mathcal E(D)/\mu_*
 &=\tfrac12\sum_i c_i m_i(A_i+B_i-2s+2)+o(1)\\
 &=\tfrac12(c_{l+1}+c_{l+2})+O(s(c_0+c_L))+o(1)\ge\tfrac1{10}.
 \end{aligned}
\]
by \eqref{twos:eq:8} and $c_{l+2}>.3$. The first moment also follows from \eqref{twos:eq:8}. Since $h_i|Q_i|\le b_{i-1}|Q_{i-1}|$, $|Q_i|\le(c_i/c_0)|Q_0|$. Independence gives $\mathbb E|Q_0|^2\le\mathbb E|Q_0|+(\mathbb E|Q_0|)^2$. Now $|V(D)|\le2\sum_i|Q_i|$ and $c_0\mu_*\to\infty$ give the second moment in \eqref{twos:eq:31}.
\end{proof}
\subsection{Overflow on a list}
Combine any participating regions. For $|F|\le2t$ let $F'$ be the representatives whose prescribed singleton or pair meets $F$. Then $|F'|\le2t$. Put
\[
 Z_i=|Q_i\cap F'|,\qquad Z=\sum_i Z_i,\qquad
 Z_F=|F\cap V(D)|\le2 Z.
\]

Use Lemma~\ref{list} with unit coefficients and strength relative to $F'$.
\begin{lemma}\label{overflow}
For every such list,
\begin{equation}
 \mathbb E(Z_F-2s)_+\le C p s g^{\epsilon-a}+t^{-1-\epsilon^2}.
 \label{twos:eq:32}
\end{equation}

\end{lemma}
\begin{proof}
When a strong $x$ is selected, remove its set and the sets of its neighbours in $D_0$. This removes at most $m_i+(2s-m_i)=2s$ actual vertices. Thus the overflow is at most twice the number of other selected representatives in $F'$ nonadjacent to $x$. We show
\begin{equation}
 \mathbb E[\mathbf 1_{\{x\text{ selected}\}}(Z_F-2s)_+]\le C\pi_x g^{-a}.
 \label{twos:eq:33}
\end{equation}

For $y\in F'\setminus\{x\}$ at least two layers away, \eqref{twos:eq:20} and \eqref{twos:eq:23} by conditioning give joint probability at most $2\pi_x\pi_y$. In consecutive layers write $u$ for the later and $v$ for the earlier vertex. Nonadjacency excludes $v$ from $J_u$, so expand $u$ by \eqref{twos:eq:21} and count $v$ separately by \eqref{twos:eq:20}. Conditional on the history two layers before $u$ this costs at most $(1+\varrho)^2\pi_u\lambda_v$, and \eqref{twos:eq:23} suffices.

In the same layer with disjoint children the same bound follows from \eqref{twos:eq:20} and Lemma~\ref{lem:disjoint-products}. Otherwise there is exactly one shared child $u$ since $D_0$ has no four-cycle. Apply \eqref{twos:eq:21} to fresh positions and the singleton bound following \eqref{twos:eq:22} to both specified positions, counting selection of $u$ once and averaging by \eqref{twos:eq:23}. This gives at most
\[
 2\pi_x\pi_y\,\frac{h_i^2}{q_x q_y\pi_u}.
\]

By \eqref{twos:eq:5},
\[
 \sum_{u\in N_J(x)} |N_J(u)\cap F'|\le t^2g^{-100},
\]
since at most $20sg^{200}$ vertices have intersection above $t/g^{200}$ and there are at most $2t$ other terms. Thus \eqref{twos:eq:9} and bounded consecutive ratios give total shared-child cost at most $C\pi_xs^2(\log g)^2g^{-100}$. Other terms sum to at most $8\pi_xtp$, proving \eqref{twos:eq:33}. Sum over at most $20sg^\epsilon$ strong vertices with $\pi_x\le2p$ to get the first term of \eqref{twos:eq:32}.

We next estimate the contribution of histories with no selected strong vertex. We do not condition the sampling process on this future event. Whenever $\Lambda_j(F')\le u$, \eqref{twos:eq:20} yields for $0\le d\le2s+1$
\begin{equation}
 \mathbb E[(Z_j)_d\mid\mathscr F_{j-1}]\le (1+\varrho) u^d .
 \label{twos:eq:34}
\end{equation}

Use one for order zero. By \eqref{twos:eq:27} and \eqref{twos:eq:28}, outside probability $Lt^{-100}$ all layers satisfy
\begin{equation}
 \Lambda_j(F')\le s g^{-\epsilon/2},\qquad
 \Lambda_j(F')\le Cg^{-a}\quad\text{if }\mathcal B_j(F')\text{ fails}.
 \label{twos:eq:35}
\end{equation}

The two estimates in \eqref{twos:eq:35} will be called the broad and narrow bounds, respectively. Even multiplied by $2t$ the exceptional probability is negligible. For factorial moments on several layers assign the ordered positions to layers and condition backwards, retaining only the required weight restrictions known before each layer. There are at most $(L+1)^d$ assignments and $(1+\varrho)^d=1+o(1)$. If no $\mathcal B_j(F')$ occurs, use the narrow bound with $(Z_F-2s)_+\le2(Z-s)_+\le2(Z)_{s+1}$ to get at most
\[
 4(C(L+1)g^{-a})^{s+1}\le t^{-1-10\epsilon}.
\]

Otherwise classify by the first $\mathcal B_i(F')$. Write $Z^{\rm in}$ for the sum in layers $i-2,i-1$, treating negative layers as empty, and $Z^{\rm out}$ for the remaining sum. Set
\[
 d_1=\lceil(1-5\epsilon)s\rceil,\qquad d_2=\lfloor 4\epsilon s\rfloor .
\]

If $Z^{\rm in}\ge d_1$, bound overflow by $2(Z^{\rm in})_{d_1}(1+Z^{\rm out})$. Both inner layers admit the narrow bound. In layer $i-1$ with $\Lambda_{i-1}(F')\le Cg^{-a}$ we also have for $0\le d\le d_1$
\begin{equation}
 \mathbb E[\mathbf 1_{\mathcal B_i(F')}(Z_{i-1})_d\mid\mathscr F_{i-2}]
 \le t^{-100\epsilon}(C g^{-a})^d .
 \label{twos:eq:36}
\end{equation}

Indeed specify a selected vertex of $T_i(F')$ which may occupy one counted position. With $u=Cg^{-a}$, \eqref{twos:eq:20} gives at most
\[
 (1+\varrho)|T_i(F')|t^{-200\epsilon}(u^d+d u^{d-1}),
\]
omitting the second term for $d=0$. This proves \eqref{twos:eq:36} since $g^{O(1)}=t^{o(1)}$. Use the broad bound for at most one later position, then \eqref{twos:eq:36} even at order zero, the narrow bound in layer $i-2$ and finally the earlier layers. The resulting bound is
\[
 t^{-100\epsilon+o(1)}(2C g^{-a})^{d_1}\le t^{-1-10\epsilon}.
\]

If $Z^{\rm in}<d_1$, overflow requires $Z>s$ and hence $Z^{\rm out}\ge d_2$. Bound it by
\[
 2(d_1+d_2+1)\binom{Z^{\rm out}}{d_2}
\]
since $z\le d_2\binom z{d_2}$ for $z\ge d_2$. Apply the broad bound from layer $i$ onwards, then the second estimate of \eqref{twos:eq:26} across the two inner layers without any counted positions, and finally the broad bound earlier. Retaining the factorial denominator and absorbing the prefactor $2(d_1+d_2+1)=t^{o(1)}$ gives
\[
 \begin{aligned}
 t^{-1+o(1)}\frac{\big((L+1)s g^{-\epsilon/2}\big)^{d_2}}{d_2!}
 &\le t^{-1+o(1)}
 \left(\frac{e(L+1)s g^{-\epsilon/2}}{d_2}\right)^{d_2}\\
 &\le t^{-1-1.5\epsilon^2}.
 \end{aligned}
\]
since $d_2/s\to4\epsilon$ and $L+1=O(\log g)$. Summing over first indices proves \eqref{twos:eq:32}.
\end{proof}

\subsection{From the preliminary graph to an admissible deletion}
\begin{proof}[Proof of Theorem~\ref{thm:upper}]
Divide the regions of Proposition~\ref{structure} according as $\mu\le t^{1-10\epsilon}$ or $\mu>t^{1-10\epsilon}$. Use a class containing at least $b/12$ regions. Put $\mathcal M=\sum_U\mu_*(U)$. By \eqref{twos:eq:9} and Proposition~\ref{structure}, $\mathcal M/(bg^B)\to\infty$ for every fixed $B$. For their combined expanded graph, Lemma~\ref{retention} gives
\begin{equation}
 \mathbb E\mathcal E(D)\ge \mathcal M/10,\qquad
 \mathbb E|V(D)|=O(\mathcal M).
 \label{twos:eq:37}
\end{equation}

For all lists meeting the participating regions,
\begin{equation}
 \sum_v\mathbb E(Z_{F_v}-2s)_+=o(\mathcal M/s).
 \label{twos:eq:38}
\end{equation}

Indeed each region has at most $n$ internal lists by Lemma~\ref{regions}. By Lemma~\ref{overflow} their expected total overflow divided by $\mu_*/s$ is at most
\[
 C(L+1)\left(s^2g^{\epsilon-a}+s\,g^a t^{-\epsilon^2}\right)=o(1),
\]
since $s^2g^{\epsilon-a}\le g^{-4019\epsilon}$ by \eqref{twos:eq:1} and \eqref{twos:eq:6}. The $O(stb)$ shared lists cost at most $bg^{O(1)}=o(\mathcal M/s)$.

For small regions process the lists successively after selection, dropping whole selected sets meeting an overfull list until its load is at most $2s$. Loads can only decrease. By \eqref{twos:eq:38} the expected number of lost vertices is at most twice the expected total overflow, hence $o(\mathcal M/s)$. Abandon regions with original selected order above $T=t/s^2$. By \eqref{twos:eq:31} the additional expected loss per region is at most
\[
 \mathbb E|V(D_U)|^2/T
 \le g^2\mu_*^2/T=o(\mu_*/s)
\]
since $\mu_*=O(t^{1-10\epsilon})$. Maximum degree below $2s$ makes the expected edge loss $o(\mathcal M)$. By \eqref{twos:eq:37} some outcome leaves positive excess in one region. Its remaining vertices form an admissible deletion by Lemma~\ref{regions}, contradicting Lemma~\ref{fragile}.

For large regions start with no deletions and process all regions layer by layer. On selecting a representative immediately attempt to delete its entire set, testing all list capacities before connectivity. Keep rejected sets in $G$ but retain their preliminary selections in all subsequent sampling. Process the regions in a fixed order within each layer, testing a set before the next mark is exposed. The law of the combined preliminary graph is therefore unchanged. Let $Y$ be the final deleted set and restrict $D$ to the vertices actually deleted. Assign each capacity rejection to one violated list. If $h\ge1$ rejections are assigned to $F$, the first already accounts for at least $2s+1$ selected vertices there including its proposed set, and each later one adds a distinct selected vertex. Thus $Z_F\ge2s+h$ and \eqref{twos:eq:38} bounds the expected number of such rejections.

For cut rejections the initial probabilities are at most $2p$. In later layers Lemma~\ref{rounds} bounds the sum of trial probability bounds per representative by $t^{-100\epsilon}$, also valid initially. Before each trial the cut obstruction is known. Multiply its indicator by the mark indicator and take conditional expectations. Summing over trials and charging all trials of each ever-blocked set gives expected cut rejections at most
\[
 t^{-100\epsilon}\mathbb E C(Y)
 \le t^{-100\epsilon+o(1)}(tb+O(\mathcal M))=o(\mathcal M/s),
\]
by \eqref{twos:eq:2} and \eqref{twos:eq:37}, since $\mathcal M\ge cbt^{1-10\epsilon}/(L+1)$. Each rejection costs at most two vertices and fewer than $4s$ edges. Discarding vertices can only decrease the subtracted term $(s-1)|V(D)|$ in the excess. Thus the expected edge loss is again $o(\mathcal M)$. By \eqref{twos:eq:37} some outcome retains a bipartite subgraph of $G[Y]$ with positive excess. As $G-Y$ is $t$-connected this contradicts Lemma~\ref{fragile}, completing the proof.
\end{proof}

\section*{Declaration on the use of AI}
The authors used ChatGPT (OpenAI) to discuss proof strategies, examine mathematical arguments, and improve the exposition. The authors take full responsibility for the content of this manuscript.

\end{document}